\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[paperwidth=7in,paperheight=10in,left=.82in,right=.82in,top=.87in,bottom=.91in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{array,booktabs,enumitem,microtype,xcolor,fancyhdr}
\definecolor{deep}{RGB}{20,60,81}
\definecolor{teal}{RGB}{0,92,100}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=teal,urlcolor=teal,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={Arithmetic and universality in six-dimensional topology},pdfsubject={Spherical classes, simultaneous extension and undecidability}}
\allowdisplaybreaks[2]
\setlist{leftmargin=*,topsep=5pt,itemsep=2pt,parsep=2pt}
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\typesection}[2]{\clearpage\phantomsection
\addcontentsline{toc}{part}{#1. #2}
\noindent{\color{teal}\sffamily\bfseries PART #1}\par\smallskip
{\raggedright\color{deep}\LARGE\bfseries #2\par}
\medskip\hrule\medskip}
\begin{document}

\thispagestyle{empty}
\noindent{\small\sffamily\bfseries\color{teal} ALGEBRAIC TOPOLOGY\quad / \quad COMPUTABILITY}
\hfill{\small\sffamily 12 December 2026}\par
\vspace{1.1em}
{\raggedright\fontsize{24}{28}\selectfont\bfseries\color{deep}
Arithmetic and universality\\in six-dimensional topology\par}
\vspace{.65em}
{\noindent\large\itshape Spherical classes, simultaneous extensions and the limits of local tests\par}
\vspace{1em}
\noindent Contributed by David Ganz\par
\vspace{1.25em}
\hrule
\vspace{1em}
\noindent{\small\sffamily\bfseries\color{teal} ABSTRACT}\par\smallskip
\noindent
When is an embedded two-sphere a retract of a closed simply connected smooth manifold? We give an algorithm through dimension five. In dimension six we construct a single manifold on which the answer along an affine line of primitive homology classes is computably enumerable complete. On the negative instances every restriction degree except $1$ and $-1$ occurs. The inclusion splits after suspension and the identity extends after every proper localization.

The construction realizes arbitrary systems of homogeneous integral quadratics as projections of spherical classes. On any closed simply connected smooth six-manifold, an integral class $u$ of degree two is spherical precisely when $u^2=0$ and, in the spin case, $\langle p_1u,[M]\rangle$ is divisible by $48$. We classify simultaneous restriction spectra containing all vectors of sufficiently large common divisor. In particular every computably enumerable graph can describe joint extendability of pairs of individually retractable spheres.

We give consequences for geometric intersections, counting retractions, energy, positive maps and quantum measurements. A fixed simply connected open six-manifold exhibits a further change: every compact piece admits a retraction, but global existence is $\Sigma^1_1$-complete. Additional arithmetic consequences using recent preprints are stated with their hypotheses.

\vfill
{\footnotesize\noindent
\par
\smallskip
\noindent\textbf{Manuscript status.} AI-generated research manuscript. No human verification or formal certification of the complete proofs is claimed.\par}
\clearpage
\markboth{Contents}{}
\tableofcontents
\clearpage

\section{Introduction}\label{r:introduction}

Fix a manifold $M$ and move a two-sphere inside it. A map of $M$ to the two-sphere may have restriction degree two on the moving sphere, and a second map may have degree three. Can one subtract the first map from the second and obtain a retraction? After suspension there is a pinch map with which to perform the subtraction. Before suspension there need be no retraction at all. We will arrange that deciding when the subtraction can be realized in degree one is as hard as deciding whether a program halts.

The difficulty persists even when the sphere moves in a particularly simple way. There are two members $P,Q$ of an integral homology basis of one smooth closed simply connected six-manifold, and the input sphere represents
\[
                              P+tQ,\qquad t=0,1,2,\ldots .
\]
It is enough to specify $t$. For each fixed $h\ne\pm1$ one map realizes degree $h$ at \emph{every} parameter. Any map realizing degree one can do so at just one parameter. The set of those parameters where such a map exists is computably enumerable complete. This is Corollary~\ref{a:affineret}. Theorem~\ref{g:low} shows that six is the least dimension in this category where undecidability can occur, even if the lower-dimensional manifold itself is part of the input.

\subsection{The realization problem}

For an oriented list of two-spheres $A=(A_1,\ldots,A_d)$ in $M$ put
\[
 \mathcal D_M(A)=
 \{(\deg(f|_{A_1}),\ldots,\deg(f|_{A_d})): f:M\to S^2\}.
\]
A single map must produce the whole vector. The list can equally well be specified by its homology classes. Each spectrum contains zero, is closed under multiplication by integers and, on a compact smooth manifold, is computably enumerable. Theorem~\ref{a:tail} shows that these elementary conditions suffice when all vectors of sufficiently large common divisor are present.

In more detail, fix integers $d,B\ge1$. Take any computably enumerable set $S\subseteq\Z^d$ closed under all integer multiples, containing zero and all tuples with greatest common divisor greater than $B$. One manifold depending only on $d,B$ suffices for every such $S$. A choice of $d$ marks from an affine family realizes $S$ exactly. With $B=1$ one may therefore prescribe \emph{any} computably enumerable set of primitive vectors invariant under change of the common sign. Two different phenomena are already visible at $d=2$:
\begin{itemize}
\item One can prescribe a relation on all tuples $(1,n)$ at will. For example, add all axis vectors to the allowed multiples of $(1,n)$ for $n$ in a complete subset of the positive integers, together with all nonprimitive vectors. Both individual spectra are $\Z$ but the test on $(1,n)$ for positive $n$ remains undecidable.
\item Even if every vector is possible, a map to a wedge of two spheres inducing the identity matrix can fail to exist. In fact one can prescribe the least positive scalar multiple of that matrix that occurs. See Theorem~\ref{a:matrix} and Corollary~\ref{a:nosplit}.
\end{itemize}

A second problem fixes the desired degree and varies the subfamily of spheres on which that degree is required. Theorem~\ref{a:faces} realizes every computably enumerable simplicial complex of bounded dimension as the possible sets of degree-one evaluations of a common map. For a graph the condition on an edge is particularly simple. Each individual sphere is a retract. Two specified parametrizations extend to the same target simultaneously exactly when the corresponding vertices are adjacent. There is no retraction of a connected manifold onto a disconnected union in this assertion.

\subsection{Why the dimension is six}

In dimension four a simply connected closed manifold has a single top cohomology coordinate. The square of a degree-two class therefore gives a single integral quadratic equation. In dimension five all degree-two integral classes are spherical in the simply connected closed case. In dimension six the square takes values in a group dual to the original lattice. Its components are constrained by symmetry: up to a common factor they are derivatives of one cubic. That symmetry might seem to prevent arbitrary systems of equations.

The key is to introduce one extra coordinate $z_j$ for each desired quadratic $Q_j(x)$ and realize the cubic
\[
                      6\sum_j z_j Q_j(x)
\]
by the triple cup product. Differentiation in the new coordinates recovers the desired equations. Differentiation in the old coordinates imposes no further conditions when $z=0$. In Theorem~\ref{g:real} the manifold retains a map to a four-complex which realizes every solution on that slice. This last step is essential: square zero alone does not in general prove sphericality. It is the projection that makes the construction independent of a classification theorem for the entire cohomotopy set.

To illustrate, the homogeneous equation $x_1x_2=x_0x_3$ gives a closed manifold with a map to $S^2$ having first four degrees $(1,b,c,d)$ precisely when $bc=d$. Compare the relation $bc=0$ on the two factors of $S^2\times S^2$. Allowing the extra output degree makes multiplication available to a second equation, and thus to an arbitrarily long finite arithmetic circuit. A fixed universal circuit ultimately suffices. The issues left by this simple observation are integral divisibility, the behavior at $x_0=0$, and the geometric meaning of auxiliary coordinates. The proofs treat each of them explicitly.

\subsection{Testing classes and finding classes}

There is a clean answer for a \emph{given} integral degree-two class $u$ on any closed simply connected smooth six-manifold. Theorems~\ref{g:spin}, \ref{g:torsion} and~\ref{g:nonspin} give the following test:
\[
 \begin{array}{ll}
 \text{nonspin} & u^2=0,\\
 \text{spin} & u^2=0\quad\text{and}\quad
             \langle p_1(TM)u,[M]\rangle\in48\Z .
 \end{array}
\]
The square is taken integrally, including its torsion component. For a spin source the divisibility follows from the signature of a regular fiber. We give both a geometric proof of sufficiency on the torsion-free spin subclass and an argument using quaternionic bundles for the more general statement. The nonspin argument uses the Thom space of a normal bundle over a two-sphere to eliminate the last obstruction.

A retraction asks for \emph{some} class passing the test in a specified affine hyperplane. Theorem~\ref{g:direct} gives a decision procedure in small second Betti number under its cohomological input conventions. The undecidability construction takes place in a single larger finite lattice. The contrast persists on that lattice when one tests every prime separately. Proposition~\ref{a:localeq} gives the missing compatibility condition; Theorem~\ref{a:distance} shows that even arbitrarily close agreement over two suitable localizations need not imply exact agreement.

\subsection{Relation to previous work}

The Whitehead-product reduction of \v Cadek, Kr\v c\'al, Matou\v sek, Vok\v r\'inek and Wagner \cite{r:cadek} already gives undecidability for extension to $S^2$ on four-dimensional complexes. Manin \cite{r:manin} relates extension to rational homotopy and systems of bilinear equations. The fixed-pair results and localization examples of \cite{r:gan} are close antecedents. The new constraint considered here is to keep the ambient space a closed simply connected smooth manifold, with one embedded two-sphere as the only varying input in the basic problem. The four-dimensional result for complexes and the six-dimensional result for closed manifolds are consistent because the input categories differ.

Two classical inputs play separate roles. Diophantine representation \cite{a:mat,a:poonen} converts enumeration into equations. The classification and surgery results of Barden, Wall and \v Zubr \cite{g:barden,g:wall6,g:zhubr} control the possible manifolds and their markings. The existence proof for the particular universal six-manifolds uses explicit surgery over a space and does not appeal to uniqueness in the classification. The homotopy class of a map to the two-sphere may contain more information than its pullback in degree two. We keep track of this difference when counting maps.

\subsection{Guide to the consequences}

Parts I and II contain the closed-manifold theorems. For the shortest route to undecidability read Theorem~\ref{g:real} followed by the quadratic family in Theorem~\ref{a:single}. For the sharp dimension include Theorem~\ref{g:low}. The affine family uses the more general classification in Theorem~\ref{a:tail}. The geometric dual theorem converts prescribed degrees to exact intersection counts with framed four-manifolds having simply connected exteriors.

Part III compares search in cohomology with the size of a realizing map. It gives one manifold where polynomial-time canonization of a restriction degree is equivalent to $\mathsf P=\mathsf{NP}$, even with a realizing class already supplied. It also separates degree counts on the four-complex from counts of actual retractions of a six-manifold. The latter comparison involves both a change of the integral equations and an action of maps to $S^3$. Part IV puts the same equations into a single quadratic form with coefficients in a function field. Rank two permits a decision procedure; rank three already permits a complete set. Local point counts of the latter equation are independent of the input at every prime.

Part V treats energy and continuous selection. A pair of restrictions may have uniformly inexpensive individual extensions yet admit no computable energy bound for their common extension even on feasible inputs. Further sections determine exact losses for positive linear extensions, quantum states and games. They are applications of common restriction data; the analytic assertions do not assume a solution of the classification problem for arbitrary targets. Part VI treats the projective schemes defined by the cup equations and the change in the decision problem on one open manifold. Its open-manifold argument needs only the realization theorem, an arithmetic circuit and a normal form for infinite paths.

\subsection{Dependence on recent manuscripts}\label{r:status}

The dimension cutoff, realization and restriction theorems, the count comparison of Theorem~\ref{r:fullfib}, the function-field rank dichotomy and the open-manifold result do not use the recent number-theoretic preprints. The following inputs apply to the specified refinements.
\begin{itemize}
\item The distinct-output result in Theorem~\ref{r:span} uses the all-length soundness of the verifier construction in \cite{r:yu}. The representative-choice theorem and the bounded NP-completeness result on an affine line use only the classical binary quadratic problem.
\item The finite-count hardness conclusions in Corollaries~\ref{r:finite} and~\ref{r:finitehard} use a finite-fold hypothesis. A single-fold representation over the nonnegative integers \cite{r:singlefold} is sufficient. The conversion to all integers has its own multiplicity.
\item The paired tests on 3-full degrees use the effective estimate $(\mathrm A)$ in Lemma~\ref{r:heightabc}. The effective plane-curve calculation uses $(\mathrm V)$ in Section~\ref{r:proj}. These are separate applications of \cite{r:abc,r:vojta}.
\item The low-degree specializations of the rank theorem with several prime logarithms use the independence statements in Section~\ref{r:primes}. The odd zeta specialization of Theorem~\ref{r:torus} uses \cite{r:zeta}. Both arguments also have unconditional variants with different coefficients.
\item Corollaries~\ref{g:qs}, \ref{s:triple} and~\ref{r:nil} explicitly use results from prior manuscripts. The geometric comparisons in Sections~\ref{r:proj} and~\ref{r:joint} specify which implications depend on the earlier line and rational curve theorems.
\end{itemize}
These dependencies are stated so that each consequence can be read with its own hypotheses. The recent preprint claims are not independently established here.

\subsection{What is fixed in the decision problems}

A statement that a decision problem is complete refers to its specified finite inputs. Several of the reductions keep the same space throughout. The following distinctions are useful when comparing them.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}p{.34\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}@{}}
\toprule
Question & Input allowed to vary & Conclusion\\
\midrule
Extension, $\dim M\le5$ & Triangulated manifold, subcomplex and map & Decidable, Theorem~\ref{g:low}\\[4pt]
Retraction, $\dim M=6$ & One integer on an affine line of marks & c.e.-complete, Corollary~\ref{a:affineret}\\[4pt]
All degree tuples & One frame index, $d\ge2$ & $\Pi^0_2$-complete, Proposition~\ref{a:comparison}\\[4pt]
Bounded class & Mark index and binary height & NP-complete, Theorem~\ref{r:canonthm}\\[4pt]
Rank-three equation & Integer in an affine right side & c.e.-complete, Theorem~\ref{r:three}\\[4pt]
Retraction on an open manifold & One integer in the initial piece & $\Sigma^1_1$-complete, Theorem~\ref{r:openmain}\\
\bottomrule
\end{tabular}
\end{center}

In the last five rows the relevant manifold or form is fixed within each assertion. Different rows can use different manifolds. A homology input is effective on a fixed triangulation by Proposition~\ref{g:mark}. When bit complexity is at issue, replacing a vector by a subdivided triangulation is not part of the asserted time bound. Likewise, a question about one spherical class with every coordinate specified is different from a question about a restriction of that class to a smaller lattice.

\typesection{I}{Spherical classes on closed manifolds}
\section{From a prescribed map to an integral class}\label{g:setup}

Suppose that a map is given on a two-dimensional subcomplex of a
manifold. How much information is lost if one remembers only the
pullback of the orientation class of the two-sphere? On the subcomplex
this is a complete invariant. On the manifold, even describing the
\emph{image} of the invariant will take some work. This distinction
lets us use ordinary integer linear algebra to handle all boundary
conditions, even when finding a map is undecidable.

Write $\omega\in H^2(S^2)$ for the generator evaluating to $1$ on the
oriented sphere. Homology and cohomology without coefficients displayed
are integral. For a space $T$ put
\[
 \mathcal S(T)=\{g^*\omega\mid g:T\longrightarrow S^2\}
                   \ \subseteq\ H^2(T).
\]
We call its elements \emph{spherical classes}. The zero class belongs
to $\mathcal S(T)$, and postcomposition by self-maps of the sphere makes
the set closed under integer multiplication. It can fail to be closed
under addition. Indeed the two coordinate classes of $S^2\times S^2$
are spherical and the square of their sum is twice the orientation
class. Throughout, $u^2$ and $u^3$ denote cup powers.

\begin{lemma}[Restriction to a two-complex]\label{g:restriction}
Let $i:A\hookrightarrow T$ be a cofibration, with $A$ of the homotopy
type of a CW complex of dimension at most two. A map $f:A\to S^2$
extends to $T$ if and only if
\begin{equation}\label{g:restrict}
       i^*u=f^*\omega\qquad\text{for some }u\in\mathcal S(T).
\end{equation}
In particular, let $i_\nu:S^2\hookrightarrow T$ be parametrizations of
a finite disjoint family of oriented spheres whose union is cofibrantly
embedded. Put $b_\nu=(i_\nu)_*[S^2]$. The possible degree tuples of
restrictions of a single map $T\to S^2$ are exactly
\[
 \big\{(\langle u,b_\nu\rangle)_\nu \mid u\in\mathcal S(T)\big\}.
\]
Every choice of actual restrictions of these degrees can be made
simultaneously.
\end{lemma}

\begin{proof}
Use the model $\mathbb{CP}^{\infty}=K(\Z,2)$, with the convention that
the hyperplane class restricts to $\omega$ on the projective line. By
representability of cohomology and cellular approximation
\cite{g:hat}, the map
\[
       [A,S^2]\longrightarrow [A,\mathbb{CP}^{\infty}]
                        \simeq H^2(A)
\]
is bijective. In fact the two- and three-skeleta of projective space
are both the projective line. A map can be pushed into the former,
and a homotopy between cellular representatives can be pushed, relative
to its two ends, into the latter. The argument works component by
component, with unbased homotopy classes. Thus any representative of
$u$ in \eqref{g:restrict} has the correct restriction up to homotopy.
The homotopy extension property imposes $f$ itself. Necessity follows
by restriction. For the last assertion apply the same argument to a
disjoint union, where the evaluations are the integral coordinates in
degree two.
\end{proof}

For one sphere, identify the target with the given sphere by its
parametrization. The degree condition for a retraction is then exactly
$1$. For several spheres we ask for maps to one common $S^2$. In fact
a continuous retraction from a connected manifold onto a disconnected
union is impossible. This distinction matters when moving from one
to many marks.

\subsection{Presenting the integral data}

We use finite triangulations of smooth manifolds compatible with their
smooth structures. In the algorithmic assertions, smoothability of this
kind, closedness, the dimension bound and simple connectivity, when
specified, are promises. The data for the extension problem consist of
the triangulated pair and a simplicial description of the boundary map,
allowing subdivisions. We will also use input consisting of homology
coordinates in a fixed manifold. A homology coordinate prescribes a
condition on the extension even when one has no preferred representative.

A presentation for \eqref{g:restrict} without the sphericity condition
comes from the integral simplicial cochain complexes. Kernel bases,
images, torsion invariants and the maps induced on quotients can all be
computed by Smith normal form. In particular one can test consistency
and, when the test succeeds, compute the coset
\begin{equation}\label{g:coset}
             u_0+\ker\big(i^*:H^2(T)\longrightarrow H^2(A)\big).
\end{equation}
In a computation with presentation matrices this means solving the
linear equations for lifts of $u$ and for the coefficients of relations
in the target, then projecting the solution lattice. This procedure
uses the torsion information in $H^2(A)$, including the part contributed
by $H_1(A)$. Testing evaluations on two-cycles of an arbitrary $A$
alone could lose that information. Integral cup products of generators
can be computed on cocycles by fixing an ordering of vertices and using
the simplicial cup product.

There is a uniform enumeration of the positive instances on finite
pairs. Enumerate simplicial maps from iterated barycentric subdivisions
of $T$ to a fixed triangulation of $S^2$ and test
\eqref{g:restrict} by transporting the cohomology classes under
subdivision. Simplicial approximation supplies a representative of every
homotopy class. Thus, when the domain of the marking has dimension at
most two, one can enumerate without having to decide relative homotopy
on higher-dimensional attaching boundaries. In particular one can
find a representative map of any specified attainable degree tuple.
If actual boundary maps are required, the homotopy on the subcomplex
also admits a finite search by relative simplicial approximation on
its cylinder with collars of the given endpoints.

\begin{proposition}[Effective marks in high codimension]\label{g:mark}
Let $T$ be a fixed closed simply connected smooth manifold of dimension
at least five. Each finite list in $H_2(T)$ can be realized by disjoint
parametrized smooth two-spheres. In a fixed compatible triangulation one
can, from the list, compute a triangulated pair with disjoint oriented
piecewise linear sphere marks of these classes. The restriction degree
set is independent of these choices.
\end{proposition}

\begin{proof}
The Hurewicz isomorphism gives maps of spheres. Smooth approximation
and general position give embeddings, simultaneously disjoint,
since $2+2<\dim T$. This applies to repeated classes and the zero class.
Disjointly embedded smooth compact submanifolds have tubular
neighborhoods and give a cofibration. The analogous property for
subpolyhedra follows by subdivision. Independence now follows from
Lemma~\ref{g:restriction}.

Fix a geometric model of the finite target complex in the standard
simplex on its vertices. Enumerate triangulations of a disjoint union
of oriented two-spheres by testing links, orientability, connected
components and Euler characteristic. For each domain simplex choose a
containing target simplex for its image. Enumerate vertex positions
with real algebraic barycentric coordinates subject to those conditions,
mapping affinely on each simplex. Test injectivity on the entire domain
by testing that equal image points in any two simplices represent the
same domain point. For fixed vertex positions these are finite linear
tests in the barycentric variables. To get a common subdivision, extend
the affine equations and inequalities defining the finitely many image
simplices to the ambient affine space, subdivide every target simplex by
the resulting hyperplanes, and take the barycentric subdivision of the
resulting polytopal complex. Compute the homology classes using the
induced orientations and the subdivision isomorphism. Return the first
match, with searches ordered by total description length.

For termination apply piecewise linear general position to the
map of the disjoint union of spheres into the fixed triangulation
\cite[Theorem~4.3 and Corollary~4.4]{g:pl}. Since the source has
dimension two and the target is a PL manifold of dimension at least
five, the map is homotopic to a PL embedding. After subdivision it
is affine on each domain simplex in one target simplex. With these
finite combinatorics fixed, existence of vertex positions satisfying
containment and injectivity is a first-order statement over the reals
with rational coefficients. Injectivity is expressed by quantifying
over pairs of barycentric vectors. The real closed field of real
algebraic numbers therefore also contains such a choice. Straight
line interpolation inside the assigned target simplices is a homotopy
to the original map, so the homology classes agree. The interpolation
need not consist of embeddings.
\end{proof}

The proof gives an algorithm with a triangulation and homology
coordinates of a fixed smooth manifold among its finite constants. It
does not need a uniform procedure producing smooth triangulations from
arbitrary surgery instructions. Whenever the inputs below are homology
classes, the geometric conclusions refer to smooth representatives
as in the proposition. The effective output of the search itself is
piecewise linear.

\section{The algorithm in dimensions at most five}\label{g:lowsec}

\begin{theorem}\label{g:low}
There is a uniform decision algorithm for extending maps to $S^2$ from
a subcomplex of dimension at most two in a triangulated closed simply
connected smooth manifold of dimension at most five. In dimension five
the test is linear over the integers. Every failure in that dimension
is detected after postcomposition to a single $K(\Z/p^b,2)$ for an
effectively chosen prime $p$ and exponent $b\ge1$.
\end{theorem}

\subsection{The one quadratic equation in dimension four}

\begin{lemma}\label{g:four}
On a CW complex $T$ of dimension at most four,
\[
                \mathcal S(T)=\{u\in H^2(T)\mid u^2=0\}.
\]
\end{lemma}

\begin{proof}
Necessity comes from the target. For the converse let $L$ be the
complex line bundle with $c_1(L)=u$. A nowhere zero section of
$L\oplus L$ gives two sections of $L$ which generate it in every
fiber. Equivalently there is a quotient from the trivial complex
two-plane bundle onto $L$. The projective line of one-dimensional
quotients has universal quotient line of first Chern class $\omega$,
so its classifying map realizes $u$. Conversely this quotient pulls
back to such a pair of sections for a spherical class.

The sphere bundle of $L\oplus L$ has fiber $S^3$. The first
obstruction to a section is the Euler class of the underlying oriented
real four-plane bundle, equal to $c_2(L\oplus L)=u^2$
\cite{g:vb}. The coefficients are untwisted since the structure
group preserves orientation. No higher obstruction occurs on this
complex. This also gives the closed oriented four-manifold image
calculation of Kirby, Melvin and Teichner \cite[Theorem~2]{g:kmt}
after Poincar\'e duality.
\end{proof}

In dimensions below four the square vanishes identically. In dimension
four a closed simply connected manifold $T$ is oriented and connected,
so $H^4(T)\simeq\Z$. If the linear problem has solutions, take
generators $v_j$ of the kernel in \eqref{g:coset} and compute the
single equation
\[
     \left\langle
       \left(u_0+\sum_{j=1}^r t_jv_j\right)^2,[T]
     \right\rangle=0,\qquad t_j\in\Z.
\]
The decision procedure of Grunewald and Segal \cite{g:gs} for an
integral quadratic equation applies, including the possibility that
the equation is inhomogeneous. A constant or linear equation is
immediate. The formulation with the whole coset is important. A
condition of degree one is usually inhomogeneous even though
sphericity is a homogeneous condition.

In fact this part of the algorithm works on every finite complex
$T$ of dimension at most four with $\operatorname{rank}H^4(T)\le1$.
Take $d$ to be the exponent of the torsion of $H^4(T)$, with $d=1$
if the torsion vanishes. Fix a decomposition into a free part and a
torsion part and split all the parameters $t_j$ into residue classes
modulo $d$. The projection of the square to the torsion part is
constant on each such class, by bilinearity. Discard classes where
it is nonzero and substitute $t_j=r_j+ds_j$ on the others. At most
one integral quadratic equation survives on each class. This
formulation locates the use of duality in the four-dimensional bound.

\subsection{Why dimension five becomes linear}

Let $T$ now be a closed simply connected smooth five-manifold. Every
$u\in H^2(T)$ is spherical. Indeed, by Barden's classification
\cite{g:barden} one has a connected sum decomposition in which each
summand has finite $H_2$, or is one of the two oriented $S^3$-bundles
over $S^2$. The summands are simply connected. On a summand of the
first kind the universal coefficient theorem gives $H^2=0$. On a
bundle summand the projection induces an isomorphism on $\pi_2$ by
the homotopy sequence and hence on $H_2$ by Hurewicz. Thus pullback
of $\omega$ generates $H^2$, and each required multiple is obtained
by postcomposing with a sphere map of the appropriate degree. Pinch
the connected sum to the wedge of summands, use compatible
basepoints and take these maps on the respective components, using
constant maps on the summands with zero $H^2$. Mayer--Vietoris in
degree two gives the direct sum identification, proving the claim.

This argument deals with the possible higher obstruction to a section
of $L\oplus L$ in dimension five. Vanishing of $H^4(T)$ alone would
only settle the Euler obstruction. The algorithm requires no
decomposition as input. It tests exactly whether $f^*\omega$ belongs
to the image of $i^*$. Thus for one sphere the criterion is primitivity
of its class in the free quotient of $H_2(T)$, by which we mean that
a homomorphism to $\Z$ takes value $1$ on that class.

\subsection{Prime power certificates, including torsion}

For a negative instance put $c=f^*\omega$ and form the cokernel
$D=H^2(A)/i^*H^2(T)$. One can compute a prime power $p^a$ such
that the class of $c$ survives in $D/p^a D$. In a free coordinate
choose a prime not dividing a nonzero entry. In a nonzero torsion
coordinate project to a primary cyclic factor on which the entry is
nonzero and use its order. Let $p^s$ be the exponent of the
$p$-primary torsion of $H_2(T)$, taking $s=0$ if absent. We claim
that
\[
                       b=a+s
\]
suffices. Use the map $S^2\to K(\Z/p^b,2)$ classifying the reduction
of $\omega$. An extension of the composite gives a class in
$H^2(T;\Z/p^b)$ restricting to $c\bmod p^b$. Since $H_1(T)=0$,
this class is a homomorphism $H_2(T)\to\Z/p^b$. It kills torsion
at all other primes. Its values on $p$-primary torsion lie in
$p^a(\Z/p^b)$, since they are killed by $p^s$. Reducing to
$\Z/p^a$ therefore gives a homomorphism lifting to $\Z$ by choosing
lifts on the free quotient. Denote the corresponding integral class
by $u$. Then $c-i^*u$ reduces to zero modulo $p^a$. The coefficient
exact sequence puts it in $p^aH^2(A)$, contrary to the choice of
$p^a$. This finishes the proof of Theorem~\ref{g:low}.

The same proof shows joint sufficiency of the prime-local extension
tests in dimension five. If there were an extension to the localized
sphere at the detecting prime, pull back the degree-two generator with
coefficients in $\Z_{(p)}$ and reduce modulo $p^b$. This gives the
forbidden class. These statements concern extension of the localized
boundary map with the original source kept fixed.

\begin{example}[Loss of depth when lifting a class]\label{g:depth}
Let $T$ be a simply connected smooth five-manifold with
$H_2(T)=(\Z/p^s)^2$, $s\ge1$. Such spin examples occur among Barden's
summands. Mark a sphere representing the first coordinate generator,
as in Proposition~\ref{g:mark}, and give its boundary map degree
$p^{a-1}$ with $a\ge1$. Integral extension is impossible. At the
chosen prime $p$ the smallest detecting exponent is exactly $a+s$.
Indeed modulo $p^b$ a homomorphism taking the required value exists
precisely when $p^s p^{a-1}=0$ in $\Z/p^b$. This is equivalent to
$b\le s+a-1$. Here the boundary sphere has torsion-free cohomology.
The extra depth comes entirely from the ambient homology.
\end{example}

\subsection{A decidable problem without finite detection}

The transition from dimension four to five improves the local
criterion. In $T=S^2\times S^2$ take a connected oriented embedded
surface $A$ of class $3[S^2\times *]-2[*\times S^2]$. Start with
three positive horizontal and two negative vertical spheres and
smooth all six intersections respecting the orientations. Each
smoothing replaces the two disks by an oriented annulus in a ball,
retaining the homology class. The intersection graph is connected.
Prescribe a degree-one map $f:A\to S^2$. An extension would give
integers $x,y$ satisfying
\[
                   xy=0,\qquad 3x-2y=1.
\]
There is no such pair. Yet at each prime one of $3$ and $-2$ is
invertible. Project to the corresponding factor, then take the
reciprocal multiple of the localized generator. The restriction has
the required localized class. For maps from a two-complex to a
simply connected target $Y$ the classification by $H^2(A;\pi_2 Y)$
follows by passage to the second Postnikov stage, so the restriction
can be imposed exactly.

Even postcomposition by any $j:S^2\to Y$ for which the Whitehead
square of $\alpha=[j]$ has finite order cannot detect the failure.
Use the convention that the zero square has order one. Take its
order $N$, and choose $k$ so that
\[
 x=1+2k\equiv0\pmod{N_{\rm odd}},\qquad
 y=1+3k\equiv0\pmod{N/N_{\rm odd}},
\]
where $N_{\rm odd}$ is the odd part of $N$. The Chinese remainder
theorem applies. Then $3x-2y=1$ and $N\mid xy$. On the wedge of the
two factor spheres use $x\alpha,y\alpha$. The obstruction for the
product cell is $xy[\alpha,\alpha]=0$, so this gives a map on $T$.
Its restriction to $A$ has class $\alpha$ as desired. For a
non-simply-connected CW target, lift $j$ to the simply connected
cover of its component, perform the construction there, and compose
with the covering projection. This includes all CW targets with
finite homotopy groups. The example is about a marked surface.
The algorithm for a marked sphere in dimension four requires no
claim that this surface can be replaced by a sphere.

\section{Closed six-manifolds realizing integral quadratics}\label{g:realization}

We need control in both directions. The products in the cohomology
ring must prevent unwanted maps. At the same time there must be a
method of constructing maps on the full manifold from solutions of
the desired equations. To achieve this we retain a map to a
four-dimensional complex throughout the surgery.

\begin{theorem}[Realization with a projection]\label{g:real}
Let $Q_1,\dots,Q_m\in\Z[X_1,\dots,X_n]$ be homogeneous quadratic
forms, $n\ge1$, with arbitrary integral coefficients. There is a
closed smooth simply connected stably parallelizable six-manifold
$M$ with free homology and $H_3(M)=0$, and a basis
\[
              a_1,\ldots,a_n,\ y_1,\ldots,y_m
                 \quad\text{of }H^2(M),
\]
with the following properties. For
$u=\sum_i x_i a_i+\sum_j z_j y_j$ one has
\begin{align}
  \langle u^3,[M]\rangle&=6\sum_{j=1}^m z_j Q_j(x),
                                            \label{g:cubic}\\
  \langle u^2y_j,[M]\rangle&=2Q_j(x).        \label{g:square}
\end{align}
Write $V_Q(R)$ for the common zeros of the forms in $R^n$. Then
\begin{equation}\label{g:proj}
  V_Q(\Z)\times\{0\}\ \subseteq\ \mathcal S(M)\
               \subseteq\ V_Q(\Z)\times\Z^m .
\end{equation}
The maps realizing the left inclusion all factor through the same
map $\rho:M\to X$ to a simply connected complex of dimension at most
four, with one two-sphere per variable and one four-cell per equation.
On the homology basis dual to $a_i,y_j$, the map $\rho_*$ in degree
two is projection onto the first $n$ coordinates. The same inclusions
hold for a localization $R$ of $\Z$, replacing $\mathcal S(M)$ by
the pullbacks of the orientation generator of the $R$-localized
sphere with coefficients in $R$.
\end{theorem}

Here stable parallelizability means that adding a trivial real
bundle to the tangent bundle makes it trivial. In particular $M$ is
spin and $p_1(M)=0$. The two inclusions are often more useful than a
test on the full lattice. A prescription involving only the $x_i$
can be solved using any point of the arithmetic variety, without
choosing auxiliary cohomology coordinates. A criterion for arbitrary
coordinates will follow in Theorem~\ref{g:spin}.

\subsection{The attaching maps and their integral normalization}

Put $V=\bigvee_{i=1}^n S_i^2$, with inclusions $\iota_i$. Expand each
$Q_j$ as a list of signed monomials
\[
                Q_j(x)=\sum_{\lambda\in I_j}
                            \epsilon_\lambda x_{i_\lambda}x_{k_\lambda},
                \qquad \epsilon_\lambda\in\{-1,1\}.
\]
Indices and signs in this list refer to the chosen $j$. A coefficient
of large absolute value can be implemented by repetition. The list
is a convenient description for a fixed system and carries no
polynomial size assertion in the bit length of the coefficients.
Use the sign convention in which the product of two oriented
two-spheres is built from the wedge by attaching its oriented top
cell along the Whitehead product of the two inclusions. Set
\[
     w_j=\sum_{\lambda\in I_j}
          \epsilon_\lambda[\iota_{i_\lambda},\iota_{k_\lambda}]
          \in\pi_3(V),\qquad
     X=V\cup_{(w_j)}\coprod_{j=1}^m D^4_j .
\]
A square term uses both factors mapping to the same sphere.
Denote by $\bar a_i$ the classes on $X$ dual to its two-cells, and
by $e_j$ the cellular four-dimensional homology generators. All
cellular differentials in positive dimensions vanish.

For a pointed connected target $Y$ and $\alpha\in\pi_2(Y)$ put
$x_i\alpha$ on sphere $i$. Naturality and bilinearity of Whitehead
products give the attaching obstruction
\begin{equation}\label{g:whitehead}
                          Q_j(x)[\alpha,\alpha]\in\pi_3(Y)
\end{equation}
at cell $j$. Vanishing of all these classes is sufficient, since a
nullhomotopy at each attaching sphere supplies its disk. This
calculation also works for $x_i\in R$ when $\pi_2(Y)$ and $\pi_3(Y)$
are modules over the localization $R$. Clearing an invertible common
denominator on both arguments multiplies the product by the square
of that denominator. In particular this applies to localized spheres
\cite{a:hmr}.

We verify the integral factor in the cup-product formula geometrically.
For a nonempty list $I_j$ take the oriented connected sum
\[
                  Z_j=\mathop{\#}_{\lambda\in I_j}(S^2\times S^2).
\]
There is a map $q_j:Z_j\to X$ taking $[Z_j]$ to $e_j$. To see this,
start with one copy of the two-sphere wedge per summand and a single
common basepoint. The four-cell of the connected sum attaches by
the sum of the corresponding paired Whitehead products. One way to
obtain this description is to remove an open ball inside each top
cell for a binary connected sum. The two punctured top cells are
mapping cylinders for their attaching maps. Gluing their free sphere
ends with reversed boundary orientation gives a double mapping
cylinder. Collapse a joining basepoint arc, a contractible
subcomplex, to identify the basepoints. The remaining cell has
attaching map given by the pinch onto the two attaching spheres,
with the two signs agreeing in the chosen orientations. Iteration
gives the stated description up to homotopy.

Map the two spheres for $\lambda$ to spheres $i_\lambda,k_\lambda$ by
degrees $\epsilon_\lambda,1$, respectively. The resulting attaching
map is homotopic to $w_j$. Insert this homotopy on a collar of the disk
and map the rest by the characteristic map of $D^4_j$ with relative
degree one. This proves the assertion about $q_j$. For an empty
list simply take $Z_j=S^4$ mapping onto the trivially attached
four-cell. The hyperbolic pairing on each product summand, with zero
cross terms between summands, now gives
\begin{equation}\label{g:cupX}
  \left\langle \left(\sum_i x_i\bar a_i\right)^2,e_j\right\rangle
           =\sum_{\lambda\in I_j}2\epsilon_\lambda
                         x_{i_\lambda}x_{k_\lambda}=2Q_j(x).
\end{equation}
In particular a diagonal term contributes twice a square. If one
replaced a Whitehead square by a generator of $\pi_3(S^2)$, this
normalization would change.

\subsection{A surgery lemma that preserves the chosen maps}

We isolate the precise use of surgery. The lemma also applies to
manifolds that are spin without having a chosen stable framing. This
extra generality will be used for the first Pontryagin class.

\begin{lemma}\label{g:kill}
Let $P$ be an oriented smooth closed simply connected spin six-manifold
with $H_2(P)$ free. Let $B$ be a simply connected CW complex with free
$H_2(B)$ and let $F_0:P\to B$ be onto on $H_2$. There is a compact
spin bordism $W$ from $P$ to a simply connected $M$ and a map
$W\to B$ extending $F_0$, whose restriction $F:M\to B$ induces an
isomorphism on $H_2$. The third Betti number is unchanged,
$H_3(M)$ is free, and a stable framing on $P$, when available, can
be extended stably over the trace. For $\theta\in H^6(B)$ and
$\xi\in H^2(B)$ one has
\begin{align*}
       \langle F^*\theta,[M]\rangle
         &=\langle F_0^*\theta,[P]\rangle,\\
       \langle p_1(M)F^*\xi,[M]\rangle
         &=\langle p_1(P)F_0^*\xi,[P]\rangle .
\end{align*}
\end{lemma}

\begin{proof}
Take an integral basis of $\ker(F_0)_*$ in dimension two. This is a
direct summand, since the quotient is free. Realize the basis by
disjoint smoothly embedded spheres by Hurewicz and general position.
Each composite to $B$ is nullhomotopic by the Hurewicz isomorphism
for $B$. Each sphere has trivial normal bundle. Indeed this is an
oriented four-plane bundle over $S^2$ with zero second
Stiefel--Whitney class, by the Whitney formula and stable
triviality of $TS^2$. The group $\pi_1(\mathrm{SO}(4))=\Z/2$
classifies the clutching maps and $w_2$ detects the nonzero element,
as seen already by adding a trivial two-plane to the real bundle of
a line of first Chern number one.

On $P\times[0,1]$ attach disjoint three-handles $D^3\times D^4$
along $S^2\times D^4$ in the outgoing boundary using chosen
framings, and round corners. The attaching region retracts to the
core sphere, so the nullhomotopy of its image in $B$ extends the
map across each handle. More explicitly one may first contract the
normal disks in a collar and then use the nullhomotopy on $D^3$.
Let $W$ be this trace, $M$ its outgoing boundary. Relative to $P$
there is one three-cell per handle. Therefore the map
$H_3(W,P)\to H_2(P)$ has the chosen basis as its columns, and
$H_2(W)$ is the quotient by the kernel. From $M$ the same handles
have index four, since interchanging the core and cocore changes
index $3$ to $7-3$. Consequently $H_2(M)\to H_2(W)$ is an
isomorphism. Both inclusions induce isomorphisms on fundamental
groups, since both relative cell structures start above dimension
two. This gives simple connectivity and the required map on $H_2$.

The class $w_2(W)$ restricts to zero on $P$ and
$H^2(W,P;\Z/2)=0$. This gives a spin trace, with the prescribed
spin structure on the simply connected incoming boundary. For a
stable framing the extension obstruction at each three-handle is
in $\pi_2(\mathrm{SO})=0$, after adjoining the interval direction
to the incoming stable frame. Restriction to the outgoing boundary
therefore gives a stable framing as well.

If there are $k$ handles, $b_2$ drops by $k$. Each replacement
$S^2\times D^4\rightsquigarrow D^3\times S^3$ lowers the Euler
characteristic by two. Since for these closed simply connected
six-manifolds $\chi=2+2b_2-b_3$, the third Betti number is unchanged.
By duality $H_3(M)\simeq H^3(M)$, which is torsion-free by universal
coefficients and freeness of $H_2(M)$. Finally both characteristic
numbers in the statement are restrictions of degree-six classes on
$W$, using $TW|_{\partial W}\simeq T\partial W\oplus\R$. Their
evaluations agree since the boundary orientation gives $[M]-[P]$.
\end{proof}

\subsection{The product summands and the proof of realization}

\begin{proof}[Proof of Theorem~\ref{g:real}]
Set $B=X\times(\mathbb{CP}^{\infty})^m$ and write $\bar y_j$ for the
hyperplane class of its $j$th projective factor. Pullbacks to $B$
of the classes $\bar a_i$ keep their names. Take the connected sum
\[
       P=\left(\mathop{\#}_{j=1}^m (Z_j\times S^2)\right)
                  \ \#\ \left(\mathop{\#}_{i=1}^n (S^2\times S^4)\right)
\]
with empty families omitted. The manifolds $Z_j$ are stably
parallelizable. Indeed spheres are stably parallelizable, as are
products of such manifolds. Stable framings extend over the
one-handles joining distinct oriented components in the connected
sum trace. The two end frames can be joined since the stable special
orthogonal group is path connected. Thus $P$ is stably parallelizable
as well. It has free homology, is simply connected, and has zero
third Betti number by the product formula and Mayer--Vietoris.

Pinch to the wedge of the summands to define $F_0:P\to B$. On
$Z_j\times S^2$ use $q_j$ on the first factor into $X$ and the
projective line inclusion on the second factor into projective
slot $j$. All other slots are constant. On copy $i$ of $S^2\times S^4$
use the projection onto $S^2$ followed by the inclusion of sphere
$i$ in $X$, leaving all projective slots constant. We choose based
representatives. In dimension two this is onto in homology. The
last $n$ summands supply the $X$ coordinates, and the product
spheres in the first $m$ supply the projective coordinates.

Apply Lemma~\ref{g:kill} and put $a_i=F^*\bar a_i$,
$y_j=F^*\bar y_j$. These form a basis by the universal coefficient
theorem. The lemma and duality give all the asserted homology and
stable tangent properties. We can evaluate cup products on the
incoming connected sum, where the pinch sends its fundamental class
to the sum of those of the summands. In the summand $Z_j\times S^2$
the pullback of the degree-two expression for $u$ is
\[
          \operatorname{pr}_1^* q_j^*
                     \left(\sum_i x_i\bar a_i\right)
                   +z_j\operatorname{pr}_2^*\omega .
\]
Its cube has only the term with exactly two classes from $Z_j$ and
one from $S^2$. The term with three from $Z_j$ vanishes by dimension,
and any term with two from $S^2$ vanishes as well. The evaluation is
$3z_j\cdot 2Q_j(x)$ by \eqref{g:cupX}. On each $S^2\times S^4$ all
degree-two pullbacks come from the one sphere and even their squares
vanish. This proves \eqref{g:cubic}, with no term depending on $x$
alone. Pairing the square with $y_j$ directly gives
\eqref{g:square}.

For a spherical class, $u^2=0$. Equation~\eqref{g:square} gives all
the equations $Q_j(x)=0$ since $\Z$ has no two-torsion. Conversely
put $x_i$ times the identity class on the $i$th sphere of $X$.
Equation~\eqref{g:whitehead} gives a map $X\to S^2$ realizing
$\sum_i x_i\bar a_i$ when the equations hold. Precompose with
$\rho=\operatorname{pr}_X F$. Its pullback is the class with
coordinates $(x,0)$. The assertion about $\rho_*$ follows by
duality of the integral bases. For localized coefficients the same
argument works because multiplication by two remains injective,
the localized sphere has zero fourth cohomology over $R$, and
\eqref{g:whitehead} holds over $R$. This proves both inclusions.
\end{proof}

\subsection{A small calculation and a useful distinction}

Take $Q=X_1X_2-X_3^2$. The resulting $H^2$ has rank four, and the
cubic is $6z(x_1x_2-x_3^2)$. Degrees on the first three dual spheres
are the integral points of the quadratic cone. Fixing degree one
on the first gives precisely $(1,t^2,t)$ on the three marks. The
fourth degree is determined in this slice. Indeed differentiating the
cubic with respect to $x_2$ gives $6zx_1=3\langle u^2a_2,[M]\rangle$.
Thus $z=0$ whenever $x_1=1$ and $u$ is spherical. The fourth degree
is unrestricted when $x=0$, as will also follow from the next
section. One can see this case directly here by replacing the
projective factor for $y_1$ by $S^2$ in the initial construction.
Extension over the trace uses only $\pi_2$ of the auxiliary target.

For a general list of quadratics, write $J_Q(x)$ for the $m$ by $n$
matrix of their formal first derivatives. The same differentiation
and Poincar\'e duality give
\begin{equation}\label{g:gradient}
        u^2=0
      \quad\Longleftrightarrow\quad
        Q(x)=0,\qquad J_Q(x)^{\mathsf T}z=0 .
\end{equation}
In detail, pairing $u^2$ against every $a_i$ gives twice the respective
entry of $J_Q(x)^{\mathsf T}z$, and the remaining pairings are
\eqref{g:square}. As $H^4(M)$ is free, these tests lose no torsion
information. Consequently the auxiliary coordinates can record
relations between the gradients. The elementary realization argument
by itself is deliberately silent about sufficiency of these tests
away from $z=0$.

\section{Which classes are spherical in dimension six?}\label{g:criterion}

There is a second condition on a spherical class which is invisible
to its square. A regular fiber has trivial normal bundle and inherits
a spin structure from a spin source. The divisibility of the
signature of a smooth spin four-manifold constrains the value of
the first Pontryagin class. We prove that these two conditions
suffice under the torsion-free hypotheses of the smooth classification
in dimension six.

\begin{theorem}[Spherical classes on spin six-manifolds]\label{g:spin}
Let $M$ be a closed smooth simply connected spin six-manifold with
torsion-free integral homology. For $u\in H^2(M)$ write
\[
                   p(u)=\langle p_1(TM)u,[M]\rangle.
\]
Then
\begin{equation}\label{g:criterion-eq}
           u\in\mathcal S(M)
          \quad\Longleftrightarrow\quad
           u^2=0\quad\text{and}\quad p(u)\equiv0\pmod{48}.
\end{equation}
No primitivity condition on $u$ is required.
\end{theorem}

In particular the projection construction has an exact description
even with markings that involve all auxiliary coordinates. Combining
\eqref{g:gradient} with $p_1(TM)=0$ gives
\[
 \mathcal S(M)=
   \{(x,z)\in\Z^n\oplus\Z^m\mid Q(x)=0,\ J_Q(x)^{\mathsf T}z=0\}.
\]
The stronger statement uses the smooth classification. All results
that need only \eqref{g:proj} are independent of that classification.

\subsection{Necessity and the smooth classification input}

A spherical class has zero square. Approximate a representing map
smoothly and use a regular value to get a compact oriented
four-manifold $F$ dual to $u$, with a trivialized oriented normal
plane bundle \cite{g:mil}. It may be empty or disconnected. The
identity $TM|_F\simeq TF\oplus\R^2$ gives $w_2(F)=0$ and
\[
      p(u)=\langle p_1(TF),[F]\rangle=3\,\operatorname{sign}(F).
\]
The last equality is the signature theorem. By the spin divisibility
theorem of Rokhlin each component has signature divisible by $16$,
giving divisibility by $48$ \cite{g:spinref}.

Here are the precise classification facts we use in the reverse
direction. Write $H=H^2(M)$ and
$\mu(v,w,t)=\langle vwt,[M]\rangle$. By Wall's smooth
classification \cite[Theorems~1 and~5]{g:wall6}, in this category
$M$ splits as a connected sum of a manifold with $b_3=0$ and
$b_3(M)/2$ copies of $S^3\times S^3$. The data on $H$ do not
change. The data for a manifold with $b_3=0$ are a finite rank
free lattice $H$, a symmetric integral trilinear form $\mu$ on it
and an integral linear form $p$ satisfying
\begin{align}
  \mu(v,v,w)&\equiv\mu(v,w,w)\pmod2,\label{g:parity}\\
  p(v)&\equiv 4\mu(v,v,v)\pmod{24}.\label{g:wallcong}
\end{align}
These conditions for all $v,w$ suffice for existence. In particular
they pass to the restriction of the data to any direct summand.

We will need the \emph{marked} form of uniqueness. When $b_3=0$
an identification of the two degree-two lattices carrying all these
data is realized by an orientation-preserving diffeomorphism. For
precision, this follows from \v Zubr \cite[Theorems~3 and~5]{g:zhubr}
as follows. Identify both second homology groups with the same free
group $G$ by the dual markings. The two maps to $K(G,2)$ inducing
the markings give classes in
$\Omega_6^{\mathrm{Spin}}(K(G,2))$. By his Theorem~5 these are
detected by the pushed-forward Poincar\'e dual of $p_1$ divided by
four and the image of the fundamental class in $H_6(K(G,2))$.
The first invariant is determined by $p$ since $G$ is free.
The second is determined by the triple evaluations since
$K(G,2)$ is a product of infinite complex projective spaces and
the monomials of length three give an integral basis in degree six.
Thus the bordism classes coincide. The marked uniqueness in his
Theorem~3 realizes the specified homology identification, hence its
dual on cohomology. This argument uses differential classification
only. In particular we do not require homotopy invariance of the
whole Pontryagin functional modulo $48$.

\subsection{Constructing a map for a primitive class}

Assume first that $b_3(M)=0$ and $v$ is primitive with $v^2=0$ and
$48\mid p(v)$. Choose an integral splitting $H=\Z v\oplus L$,
with basis $w_1,\ldots,w_r$ of $L$. Put
\[
                   C_{ij}=\mu(v,w_i,w_j).
\]
All products with two occurrences of $v$ vanish. In particular
$C_{ii}$ is even by \eqref{g:parity}. We construct a second manifold
with these marked data and a map to $S^2$ pulling back $\omega$ to
the class corresponding to $v$. Our target during surgery is
\[
                B=S^2\times(\mathbb{CP}^{\infty})^r.
\]
Write $V,W_i$ for the distinguished degree-two classes on $B$, in
that order. Below, a specification of pullbacks of the $W_i$ suffices
to specify the projective maps up to homotopy. Every prescription for
$V$ will use an actual map to $S^2$.

Start with a smooth simply connected spin manifold $P_L$ realizing
$(L,\mu|_L,p|_L)$ with $b_3=0$, supplied by the existence assertion.
For $L=0$ take $S^6$. Map it constantly to the first factor, using the
chosen basis on the remaining factors. It supplies all triple products
with no $v$ and all values $p(w_i)$. Add $S^2\times S^4$ with first
projection and constant remaining maps. This supplies surjectivity
onto the first $H_2$ direction and contributes no characteristic
numbers, since it is stably parallelizable and the pullback of $V$
squares to zero.

To obtain a positive unit contribution to $C_{ij}$ for $i<j$, use
$(S^2)^3$ with projections having classes $a,b,c$ in order, so that
$\langle abc,[(S^2)^3]\rangle=1$. Pull back $V,W_i,W_j$ to
$a,b,c$ respectively and all remaining classes to zero. This
contributes just the required mixed product and its permutations.
For a contribution of two to $C_{ii}$ use the same manifold with
$V$ pulling back to $a$, $W_i$ to $b+c$, and the rest zero. The
only nonzero triple evaluation up to symmetry is
$\langle a(b+c)^2,[(S^2)^3]\rangle=2$. All these products of
spheres have zero $p_1$. Repeat the summands as required and reverse
orientation for negative contributions. This realizes the whole
matrix $C$ without changing the complementary data.

Finally take a smooth quartic surface $K$ in $\mathbb{CP}^3$.
It is simply connected by the Lefschetz hyperplane theorem, and
has free homology by duality and universal coefficients. For the
hyperplane class $h$ on $K$ the normal sequence gives
\[
             c(TK)=\frac{(1+h)^4}{1+4h}
                    =1+6h^2,\qquad \langle h^2,[K]\rangle=4.
\]
In particular $K$ is spin and its first Pontryagin number is
$\langle c_1^2-2c_2,[K]\rangle=-48$. Each $S^2\times K$ mapping
by first projection with constant projective coordinates contributes
$-48$ to the first Pontryagin functional on $V$ and contributes
nothing to the cubic. Use $|p(v)|/48$ such summands with the requisite
orientation.

Pinch the connected sum of these manifolds to the wedge to obtain
a map $F_0:P\to B$. Contributions to the Pontryagin functional add
as stated, since the trace joining the summands by one-handles is
a bordism over $B$. Every summand is simply connected and spin with
free homology and $b_3=0$, so $P$ is as well. The map on $H_2$ is
onto by the first two summands. Lemma~\ref{g:kill} gives a manifold
$M'$ and a map $F:M'\to B$ identifying the degree-two lattices.
Both $\mu$ and $p$ now agree with the data of $M$ under
$F^*V\mapsto v$, $F^*W_i\mapsto w_i$. Marked uniqueness supplies
a diffeomorphism $M\to M'$ inducing this identification. Compose
it with $F$ and projection to $S^2$. This realizes $v$.

When $b_3(M)>0$, transport the class under the connected sum
decomposition above. Degree-two classes, their degree-four products
and the Pontryagin functional all come from the summand with $b_3=0$.
Primitivity is preserved. A map realizing the class there pulls back
by the degree-one pinch to a map on $M$. This removes the hypothesis
on $b_3$.

\subsection{Even multiples and the top obstruction}

\begin{lemma}\label{g:double}
If $T$ is a closed simply connected smooth six-manifold and
$v\in H^2(T)$ satisfies $v^2=0$, then $2v$ is spherical.
\end{lemma}

\begin{proof}
For the line bundle of Chern class $v$ take the section problem
for its doubled bundle as in Lemma~\ref{g:four}. Its primary
obstruction vanishes. A section over the four-skeleton has the next
obstruction in $H^5(T;\pi_4(S^3))=0$ by duality and simple
connectivity. Thus, making the allowed change on four-cells, one has
a section over the five-skeleton and hence a map of that skeleton
to $S^2$ realizing $v$ there.

We claim that a degree-two map $d:S^2\to S^2$ kills $\pi_5(S^2)$.
The Hopf fibration $\eta:S^3\to S^2$ induces an isomorphism on
$\pi_i$ for $i\ge3$. The class $d\eta$ is represented by
$\eta$ precomposed with a degree-four self-map of $S^3$, since the
Hopf invariant scales by the square of the postcomposition degree
and by the first power of the precomposition degree. A degree-four
self-map of the group $S^3$ is homotopic to its fourth power map,
as the latter acts by four on $\pi_3(S^3)$. It acts by four on
$\pi_5(S^3)=\Z/2$ as well, since pointwise multiplication induces
the group law on homotopy groups \cite[Chapter~4]{g:hat}. This
proves the claim. Postcomposition by $d$ kills the attaching class of
every six-cell, giving the required extension. Restriction to the
five-skeleton is an isomorphism in degree two.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{g:spin}]
The zero class is realized by a constant map. Write a nonzero $u$
satisfying \eqref{g:criterion-eq} as $kv$ with $v$ primitive and
$k>0$. Since $H^4(M)$ is torsion-free, $v^2=0$. If $k$ is even,
use Lemma~\ref{g:double} and postcompose by degree $k/2$. If $k$
is odd, \eqref{g:wallcong} gives $24\mid p(v)$. The condition
$48\mid kp(v)$ now implies $48\mid p(v)$, so the primitive case and
postcomposition by degree $k$ finish the proof.
\end{proof}

\begin{example}[A rank-one obstruction]\label{g:rankone}
Take $H=\Z v$, $\mu=0$, $p(v)=24$. These data satisfy
\eqref{g:parity} and \eqref{g:wallcong}, so they occur for a
simply connected smooth spin six-manifold with free homology and
$b_3=0$. Every class has zero square but the spherical classes
are exactly $2\Z v$. The sphere dual to $v$ is primitive and
admits restrictions of every even degree and no odd degree.
With $p=0$ the same cohomology ring is realized by $S^2\times S^4$,
where the projection has degree one on the first factor. This gives
a direct reason to retain the characteristic number when applying
the theorem beyond the stably parallelizable examples.
\end{example}

\subsection{A second proof that permits torsion}

The criterion admits an independent verification by spin $K$-theory.
This proof gives an extension to manifolds outside the smooth
classification used above. It is useful, for example, when working
with a specified class and one cannot divide the equation $u^2=0$
by the square of its content because $H^4$ has torsion.

\begin{theorem}\label{g:torsion}
Let $M$ be a connected closed smooth spin six-manifold satisfying
$H_1(M;\Z/2)=0$. For every integral class $u$ of degree two,
\eqref{g:criterion-eq} holds. In particular the integral homology of
a simply connected spin source may have torsion.
\end{theorem}

\begin{proof}
The regular fiber argument for necessity used neither simple
connectivity nor torsion-freeness. For sufficiency choose $L$ with
$c_1(L)=u$ and form the quaternionic line
$E=L\otimes_{\C}\mathbb H$. Its underlying complex bundle is
$L\oplus\overline L$, with $c_2(E)=-u^2$. A nonzero section everywhere
is equivalent to a trivialization of the quaternionic line.
Conjugating the second component gives a pair of sections of $L$
without common zeros and conversely. By the quotient construction
of Lemma~\ref{g:four}, the desired sphericality is equivalent to
quaternionic triviality.

It suffices to kill
\[
          \delta=[E]-[\mathbb H]\quad\text{in }KSp^0(M),
\]
the Grothendieck group of quaternionic bundles. Indeed, stabilization
of quaternionic lines is injective on this six-dimensional complex.
The homotopy fiber of $B\mathrm{Sp}(k)\to B\mathrm{Sp}(k+1)$ is
$S^{4k+3}$, from the transitive action on the unit sphere. Starting
with $k=1$, every such fiber is at least six-connected, giving
existence and uniqueness up to homotopy of lifts on a six-complex.

Suppose $u^2=0$. In the unit sphere bundle of $E$ the first section
obstruction is the Euler class $-u^2$. The next lies in
$H^5(M;\Z/2)=0$ by duality. There is no twisting, since the structure
group is connected. As a result $E$ has a section on the
five-skeleton and $\delta$ restricts to zero there. We explain
carefully how to detect a class in this last filtration group.

Embed $M$ in $\R^{6+8s}$ for $s$ sufficiently large. Its oriented
normal bundle $\nu$ has a spin structure. Let
$U\in\widetilde{KO}^0(\operatorname{Th}(\nu))$ be the real spin
Thom class in this rank divisible by eight, and $cU$ its
complexification. We use the spin Thom class and Bott periodicity
of Atiyah, Bott and Shapiro \cite{g:abs}. In rank $8s$ the real
half-spinor construction complexifies to the ordinary complex
spin Thom class. In particular the two classes restrict on a fiber
to the real and complex Bott generators with compatible choices
of sign. Use the Thom collapse of the ambient sphere to define
\[
 \begin{aligned}
       I_{\mathbb H}:KSp^0(M)&\longrightarrow
           \widetilde{KSp}^0(S^{6+8s})\simeq\Z/2,\\
       I_{\C}:K^0(M)&\longrightarrow
           \widetilde K^0(S^{6+8s})\simeq\Z .
 \end{aligned}
\]
In each case pull the class back over the normal bundle, multiply by
$U$ or $cU$ respectively, and pull back along collapse. We use the
$KO$-module structure on $KSp$ by tensoring with real bundles.
In particular the real Bott generator in degree $8s$ acts
invertibly on $KSp$ \cite[Proposition~2.1]{g:ksp}. The coefficient
$\widetilde{KSp}^0(S^6)=\Z/2$ can also be seen from
$\pi_5(\mathrm{Sp}(1))=\pi_5(S^3)$ and the stabilization just used.

The map $I_{\mathbb H}$ is injective on the subgroup of classes
vanishing on the five-skeleton. By the exact sequence of the pair
every such class comes from the reduced group of a wedge of
six-spheres, one per top simplex, using a smooth triangulation.
All the contributions can be supported inside one chosen open
coordinate ball. Indeed the collapse onto each of these
six-spheres can be followed by a degree-one collapse to a smaller
ball in its interior. Maps $M\to S^6$ are classified by their
degrees by cellular obstruction theory. With coherent orientations
all these collapse maps are homotopic to collapse onto the chosen
ball. Thus a single copy of $\widetilde{KSp}^0(S^6)$ surjects
onto the subgroup in question. On a class supported in that ball
the normal bundle is trivial, and the composite with
$I_{\mathbb H}$ is exterior multiplication by the real Bott
generator, followed by pullback under a degree-one collapse of
$S^{6+8s}$. This is an isomorphism, proving the claimed detection.

Let $q$ denote quaternionification, the additive operation
$V\mapsto V\otimes_{\C}\mathbb H$ on complex bundles. For a real
bundle $W$ one has $q(V\otimes_{\C} cW)=q(V)\otimes_{\R}W$.
This identity also holds for relative classes by applying it to
bundles with their given isomorphisms off the support. Naturality
under collapse therefore gives
\[
                 I_{\mathbb H}(\delta)=q\big(I_{\C}([L]-1)\big).
\]
Since the target group has order two, it is enough that the
integer on the right before applying $q$ be even. In particular we
do not need a choice of generator for quaternionification on
coefficients.

To compute this integer use the Chern character of the spin Thom
class. With ordinary cohomology Thom class $U_H$ it is
$U_H\widehat A(\nu)^{-1}$. Indeed for formal oriented two-plane
roots $x_j$ the character of the half-spinor difference is
$\prod_j(e^{x_j/2}-e^{-x_j/2})$. Dividing by the Euler product
$\prod_j x_j$ gives the factor multiplying $U_H$. This computation
takes place universally in the rational splitting ring, where the
Euler product is a non-zero-divisor, before pulling back to $M$.
As $TM\oplus\nu$ is trivial, this factor is $\widehat A(TM)$.
The top Chern character of a complex Bott generator of an even
sphere evaluates to one with the compatible orientation, by the
external product construction from $S^2$. Thom collapse therefore
gives, up to an irrelevant common sign,
\[
 \begin{aligned}
 I_{\C}([L]-1)
 &=\left\langle(e^u-1)\widehat A(TM),[M]\right\rangle\\
 &=\frac{\langle u^3,[M]\rangle}{6}-\frac{p(u)}{24}
   =-\frac{p(u)}{24}.
 \end{aligned}
\]
The hypothesis makes this even. Hence $I_{\mathbb H}(\delta)=0$,
so $\delta=0$ by detection on the last filtration group, and $E$
is trivial.
\end{proof}

The coefficient hypothesis in Theorem~\ref{g:torsion} is used at
one specific step, the existence of a section on the five-skeleton.
The argument makes no assertion that a potentially nonzero secondary
obstruction is detected by the final integer. It also keeps the
condition $u^2=0$ integral. Rational vanishing would not suffice to
obtain a section over the four-skeleton.

\subsection{The nonspin case}

The same top-cell calculation has a different outcome when the
second Stiefel--Whitney class can be evaluated nontrivially on a
sphere. In this case a small neighborhood of that sphere already
annihilates the possible last obstruction.

\begin{theorem}\label{g:nonspin}
Let $M$ be a closed smooth simply connected nonspin six-manifold.
For arbitrary integral homology,
\[
                       \mathcal S(M)=\{u\in H^2(M):u^2=0\}.
\]
\end{theorem}

\begin{proof}
Suppose $u^2=0$. As in the preceding proof the quaternionic bundle
$L\otimes_{\C}\mathbb H$ is trivial on the five-skeleton. Its
stable difference class is pulled back from
$\widetilde{KSp}^0(S^6)$ by a degree-one map. This conclusion used
only the section over that skeleton and the homotopy classification
of maps to $S^6$ by degree. We show that pullback by a degree-one
map vanishes in the present case.

Since $H_1(M)=0$, the universal coefficient theorem identifies
$w_2(TM)$ with a nonzero homomorphism $H_2(M)\to\Z/2$.
Represent a class of value one by an embedded two-sphere. Its
oriented normal four-plane bundle $\xi$ has $w_2(\xi)\ne0$, so
by clutching it is the underlying real bundle of a degree-one complex
line plus a trivial two-plane. The Thom space of the line is
$\mathbb{CP}^2$ pointed at one point. Indeed projection away from
that point identifies its complement with the total space of the
dual tautological line over the projective line. Thus
\[
              \operatorname{Th}(\xi)\simeq
              \Sigma^2\mathbb{CP}^2=S^4\cup_{\eta_4}D^6,
\]
where $\eta_j:S^{j+1}\to S^j$ is the $(j-2)$-fold suspension of
the Hopf map. Collapse the exterior of the sphere's normal tube to
map $M$ to this Thom space, then collapse the bottom $S^4$ to map
to $S^6$. This composite has degree one with a choice of orientation,
by the integral Thom isomorphism for the normal bundle.

In the cofiber sequence
\[
 S^5\xrightarrow{\eta_4} S^4\longrightarrow
 \operatorname{Th}(\xi)\longrightarrow S^6
                    \xrightarrow{\eta_5} S^5,
\]
precomposition by $\eta_5$ maps
$\widetilde{KSp}^0(S^5)$ onto $\widetilde{KSp}^0(S^6)$.
To see this explicitly, clutching over a suspension identifies the
map with precomposition by $\eta_4$ on
$\pi_4(\mathrm{Sp}(1))\to\pi_5(\mathrm{Sp}(1))$, using stability
in both degrees. The generator $\eta_3$ of $\pi_4(S^3)$ goes to
$\eta_3\eta_4$, the generator of $\pi_5(S^3)$
\cite{g:nei}. Exactness now implies that the pullback from $S^6$
to the Thom space is zero. The stable class vanishes on $M$, and
the cancellation argument of Theorem~\ref{g:torsion} gives
triviality of the quaternionic line, as desired. Necessity is
immediate.
\end{proof}

Thus for \emph{every} closed smooth simply connected six-manifold,
an integral class can be tested using its square and, in the spin
case alone, the Pontryagin number modulo $48$. This is a pointwise
test on classes. Quantification over a whole affine family of them
will account for the undecidability.

\subsection{Local classes and the prime two}

Let $R$ be a localization of $\Z$ inside $\Q$ and use
$\mathcal S_R(T)$ for the pullbacks of the distinguished class on
the $R$-localized sphere. For a finite complex $T$ one has
\begin{equation}\label{g:denom}
 \mathcal S_R(T)=
     \{d^{-1}v\mid v\in\mathcal S(T),\
                          d\in\Z_{>0}\cap R^\times\}
            \subseteq H^2(T;R).
\end{equation}
Here fractions mean images of classes under the coefficient map,
followed by division in the coefficient module.

To prove this, take a mapping telescope of two-spheres using positive
degrees $d_j$ that are units in $R$, with every inverted prime
appearing infinitely often in the successive products. If no primes
are inverted, take degree one throughout. A degree $d_j$ map induces
multiplication by $d_j$ on $\pi_2$ and by $d_j^2$ on each
$\pi_i$ for $i\ge3$, by the Hopf fibration argument in
Lemma~\ref{g:double}. Homotopy groups of the telescope are direct
limits by compactness of spheres and of homotopies. They are therefore
the localized groups and the inclusion of the initial sphere induces
localization. The simply connected localization theorem
\cite{a:hmr} identifies this model up to homotopy. On the sphere in
stage $j$ the generator restricts to $\omega$ divided by the product
of the preceding degrees. A map from a finite complex has bounded
height in the telescope and can be pushed to a single stage. Conversely
any chosen denominator divides some such product and the residual
integer factor is realized by postcomposition. This proves
\eqref{g:denom}.

\begin{corollary}\label{g:locspin}
On a closed smooth simply connected six-manifold $M$ one has
\[
 \mathcal S_R(M)=
      \{u\in H^2(M;R)\mid u^2=0,\ p(u)\in48R\}
\]
in the spin case, omitting the Pontryagin condition in the nonspin
case. Here $p$ is extended linearly. In particular the extra
divisibility condition on square-zero classes is automatic if $2$
is invertible in $R$. For an integral prescription $f:A\to S^2$
as in Lemma~\ref{g:restriction} with $A$ finite, integral extension
is equivalent to existence, at every prime, of extensions to the
prime-local spheres whose degree-two classes have a common rational
image.
\end{corollary}

\begin{proof}
Necessity follows from \eqref{g:denom} and the integral criterion.
For sufficiency clear the coordinates of $u$ and, in the spin case,
the scalar $p(u)/48$ by one positive integer unit in $R$. The square
of the resulting integral class vanishes after localization. Thus it
is killed integrally by some further positive integer unit in $R$.
Multiply the class by this unit too. Its square now vanishes
integrally and any required Pontryagin evaluation is divisible by
$48$. Apply Theorems~\ref{g:torsion} and~\ref{g:nonspin} and
\eqref{g:denom}. If two is a unit, clearing the coordinates,
killing the square as above, and doubling works without a Pontryagin
test by Lemma~\ref{g:double}.

For compatible extensions, $H^2(M)$ is free by simple connectivity.
The common rational class lies in the intersection of its prime-local
lattices, which is the integral lattice. Its square vanishes at every
prime and hence integrally, including its torsion component. In the
spin case the Pontryagin value belongs to
$\bigcap_p48\Z_{(p)}=48\Z$. The boundary restriction agrees with
$f^*\omega$ after each localization. For a finite complex $A$ the
map from $H^2(A)$ to the product of its prime localizations is
injective, including on torsion. Thus the restriction agrees
integrally. Apply the integral criterion and
Lemma~\ref{g:restriction}. An integral extension supplies compatible
classes by localization.
\end{proof}

This result concerns compatibility in degree two. It imposes no
agreement on choices of nullhomotopies of attaching maps. For the
projected examples even fewer coordinates need to be compared, as
shown in Proposition~\ref{a:localeq}.

\section{A small-rank decision procedure in dimension six}\label{g:small}

The criterion has an algorithmic consequence for manifolds with few
remaining degree-two parameters. Here $M$ can be any closed simply
connected smooth six-manifold. We supply the spin status and, in
the spin case, the integral Pontryagin functional in cohomology
coordinates identified with those of its triangulation. In particular
the functional can be supplied as zero under a stable parallelizability
promise. We make no complexity assertion about recovering smooth
information from a bare simplicial complex.

First impose the linear restrictions \eqref{g:restrict} and, in
the spin case, the congruence $p(u)\equiv0\bmod 48$. If these are
consistent, split the resulting coset into residue classes of its
parameters modulo the torsion exponent of $H^4(M)$, taking one as
exponent in the torsion-free case. Choose a splitting of $H^4(M)$
into free and torsion parts. As in dimension four the projection
of the square to the torsion part is constant on each residue class.
Discard those where this projection is nonzero. Write each remaining
coset as
\[
      u(t)=u_0+\sum_{\nu=1}^r t_\nu v_\nu,\qquad t\in\Z^r,
\]
using an integral basis of the translation lattice. The congruences
add only finite index, so $r=\operatorname{rank}\ker i^*$. Let
$e_1,\ldots,e_b$ be an integral basis of $H^2(M)$, $b=b_2(M)$.
By Theorems~\ref{g:torsion} and~\ref{g:nonspin}, and duality on the
free quotients, the remaining equations are exactly

\begin{equation}\label{g:restricted}
       q_j(t)=\mu(u(t),u(t),e_j)=0
                \quad(1\le j\le b).
\end{equation}
The equations have degree at most two and their coefficients are
computed by cup products. This reduction alone permits the following
use of earlier arithmetic work.

\begin{corollary}[Using the three-variable theorem]\label{g:qs}
With the decision result of \cite[Theorem~3.1]{g:frontier} for
simultaneous integral quadratics in three variables as input, the
extension problem above is decidable for $r\le3$. In particular this
applies to a single sphere in manifolds in this class with $b_2\le4$.
\end{corollary}

\begin{proof}
Apply the cited result to \eqref{g:restricted}, adjoining unused
variables as necessary. For a single sphere of infinite order the
linear evaluation has rank one. A sphere of torsion class cannot be
a retract. For the general extension problem on a torsion class the
answer is immediate from its degree.
\end{proof}

There is also a direct proof covering the single-sphere conclusion
and more. It uses the fact that our equations are partial derivatives
of a single cubic before imposing the affine constraints. We include
it to separate this application from the external three-variable
theorem.

\begin{lemma}\label{g:secants}
Let $P$ be a nonzero polynomial of degree at most three in three
variables over $\Q$. Its affine singular zero set
\[
            P=\partial_1P=\partial_2P=\partial_3P=0
\]
over $\overline{\Q}$ is contained in a finite union of affine planes.
One can effectively find finitely many rational affine planes covering
all its rational points.
\end{lemma}

\begin{proof}
Each line joining two distinct singular zeros is contained in $P=0$,
since both endpoints give double zeros of a polynomial of degree at
most three. We show that the secants of any irreducible component
$C$ of the singular zero set which is contained in no affine plane
would be dense in affine three-space.

Work over the algebraic closure. Take a smooth point $x$ of $C$
and a nonzero tangent vector $v$ there. Consider projection from the
line $x+\overline{\Q}v$ to the pencil of planes through that line.
In coordinates with this line as first axis the projection is
$y\mapsto[y_2:y_3]$. It is nonconstant on $C$ by nonplanarity.
Over a field of characteristic zero the differential of a nonconstant
rational function is nonzero at a general smooth point. Indeed the
function extends to a transcendence basis, and the derivation taking
it to one and the other basis elements to zero extends over the
separable algebraic extension of function fields. Hence at some
smooth $y$ off the line there is a tangent vector $w$ with
$v,y-x,w$ linearly independent. The map
\[
  (x',y',s)\longmapsto(1-s)x'+sy'
        \quad\text{on } C\times C\times\mathbb A^1
\]
has surjective differential at $(x,y,1/2)$. After embedding the
coefficient field in $\C$, its image contains a complex open set by
the submersion theorem. The polynomial obtained by composing with
$P$ vanishes identically on the domain by the secant calculation,
so $P$ would vanish identically. This contradiction proves planarity
of each component. There are finitely many components.

For effectiveness enumerate finite lists of nonconstant affine linear
forms over the algebraic numbers. The condition that their product
vanish on the singular zero set is decidable by the Nullstellensatz,
for example by adjoining an inverse of the product and testing
whether the resulting ideal contains one. This terminates on a
covering list by the preceding argument. Expand the coefficients of
each form in a rational basis of its number field. At rational points
vanishing implies vanishing of every coefficient form in this
expansion. Taking one with nonzero linear part gives a rational plane
for each member of the list.
\end{proof}

\begin{theorem}[Direct tests in small rank]\label{g:direct}
Under the input conventions of this section there is an algorithm
for $r\le2$. When $r=3$ it also works if, on each surviving coset, either
\begin{enumerate}
\item the restriction $P(t)=\mu(u(t),u(t),u(t))$ is a nonzero
polynomial, or
\item the rational span of $u_0,v_1,v_2,v_3$ has codimension at most
one in $H^2(M;\Q)$.
\end{enumerate}
In particular, retraction onto a marked sphere is decidable for
$b_2(M)\le4$, independently of the three-variable decision result.
\end{theorem}

\begin{proof}
For at most two variables, discard zero equations and settle constant
conditions. In one variable test the finitely many roots of a
remaining nonzero polynomial. In two variables factor one nonconstant
equation over $\Q$. On a factor dividing every other equation it
suffices to solve that one linear or quadratic equation over $\Z$
by linear algebra or \cite{g:gs}. If some remaining equation is
coprime to the factor, their common affine zero set is finite.
For instance, the common geometric factors of two rational
polynomials are stable under conjugation, so any shared geometric
component would give a common rational factor. In the finite case
eliminate to nonzero univariate equations for the coordinates,
list the integral roots and check the original system. The unit
ideal gives the empty case.

For $r=3$, all common zeros of \eqref{g:restricted} satisfy $P=0$
and $\partial_\nu P=3\mu(u(t),u(t),v_\nu)=0$. If $P$ is nonzero,
use Lemma~\ref{g:secants}. After clearing denominators, solve each
plane equation by Smith normal form. The resulting integral lattices
have at most two parameters, reducing to the preceding procedure.

If $P$ vanishes identically, so do its partial derivatives.
Consequently the pairings of $u(t)^2$ with $v_1,v_2,v_3$ vanish
identically, and pairing with $u_0$ gives zero by subtracting the
linear combination of those pairings from $P(t)$. If the indicated
span has codimension at most one, there is at most one more pairing
to test, using a rational complement and clearing denominators.
This gives one quadratic equation in the remaining parameters,
decidable by \cite{g:gs}.

For a marked sphere of infinite order, retraction fixes its degree to
one. Thus $r=b_2(M)-1$ when the linear conditions are consistent,
and the particular solution lies outside the rational translation
space. A torsion class fails the degree condition. The last assertion
follows.
\end{proof}

For example, if $b_2=5$ and two independent evaluations are
prescribed with at least one nonzero value, then $r=3$ and the span
has dimension four. The direct algorithm applies even if the cubic
vanishes on that entire span. In larger codimension the exceptional
case has a concrete meaning. In Theorem~\ref{g:real}, imposing zero
on all the auxiliary coordinates annihilates the cubic on the
remaining space, but the derivatives in the omitted directions
recover \emph{all} the quadratics. Thus restricting the cubic and
then taking just its derivatives along the parameter directions
could discard the full problem.

\typesection{II}{Which degrees occur together?}
\section{Prescribing degrees on a fixed list of spheres}
\label{a:prescribing}

A map to a two-sphere produces an integer on each oriented two-cycle.
One can ask how many relations among these integers the topology of the
source can impose. We first fix the degree on one cycle to be one. Under
this normalization, computable enumerability gives a complete answer.
Removing the normalization introduces an arithmetic constraint. We will
obtain another complete answer for sets that contain all sufficiently
divisible vectors, where divisibility is measured by the greatest common
divisor of the coordinates.

\subsection{Restriction spectra}

With the orientation convention of Section~\ref{g:setup}, for an ordered list
$A=(A_1,\ldots,A_d)$ of integral two-dimensional homology classes of a
space $M$, write
\[
 \begin{split}
 D_A(f)&=\big(\langle f^*\omega,A_i\rangle\big)_{i=1}^d,\\
 \mathcal D_M(A)&=\{D_A(f):f\colon M\longrightarrow S^2\}.
 \end{split}
\]
We call $\mathcal D_M(A)$ the \emph{restriction spectrum}. On embedded
representatives of the classes it records the degrees of a single map.
On disjoint smooth or subpolyhedral spheres, Lemma~\ref{g:restriction}
identifies membership of $h$ in this spectrum with extendability
of any prescribed list of maps of degrees $h_i$ to the same target
sphere. We call a list a \emph{frame} if it extends to an
integral basis of the free homology group under consideration.

For finite triangulated $M$ with specified cycles the spectrum is
computably enumerable, abbreviated c.e. Enumerate simplicial maps on
successive subdivisions to a fixed triangulated sphere and compute the
pairings by integer arithmetic. Simplicial approximation accounts for
every possible vector. The same conclusion holds for fixed compact
smooth $M$ and fixed classes, since one may fix a smooth triangulation
and finite cycle representatives once and for all. The constant map
realizes $0$. Postcomposition by a self-map of the sphere of degree
$m$ shows that
\begin{equation}\label{a:scaling}
 h\in\mathcal D_M(A)\quad\Longrightarrow\quad
 mh\in\mathcal D_M(A)\qquad(m\in\Z).
\end{equation}
The example of $S^2\times S^2$ in Section~\ref{g:setup} shows
that addition of degree vectors can fail.

In this part, the six-manifolds we construct are smooth, closed,
simply connected and stably parallelizable, with free $H_2$ and
$H_3=0$. We use the following interpretation of
Theorem~\ref{g:real}. Given finitely many homogeneous integral quadratic
equations in variables $x_1,\ldots,x_n$, take the first $n$ members of
the homology basis dual to the indicated cohomology basis. Their
restriction spectrum is exactly the set of integral solutions. A row
of integers operating on $x$ denotes the corresponding homology class.
No row in this part uses the additional cohomology coordinates of the
realization. The projection onto the first block is essential. A
description of every spherical class with nonzero additional
coordinates would require more information.

\subsection{From an enumeration to equations}

We take $\N=\{0,1,\ldots\}$. The
Davis--Putnam--Robinson--Matiyasevich theorem, in the form over $\Z$
of \cite[Theorem~6.4]{a:poonen}, following \cite{a:mat}, gives an
integral polynomial $P$ for each c.e.\ subset $R\subseteq\Z^r$, with
\begin{equation}\label{a:dprm}
 x\in R\quad\Longleftrightarrow\quad
 (\exists\,v\in\Z^s)\ P(x,v)=0 .
\end{equation}
Parameters that are required to be nonnegative can be included in
$R$ with that condition. In particular, for a fixed arity one may
take $R$ to be the collection of pairs of a program index with a tuple
printed by the program. This is a single c.e.\ relation, as one sees
by running all programs for successively longer finite times. Its
polynomial requires no change when the program index changes.

Here are the details of the passage to homogeneous quadratic equations.
For each input and each auxiliary variable in \eqref{a:dprm}, use an
integer coordinate. Evaluate $P$ by a finite sequence of operations,
adding a fresh output coordinate at each step. Introduce one more
variable $a$. A constant, an affine operation, and a product are
expressed respectively by
\[
 a(w-ca)=0,\qquad
 a\bigg(w-ca-\sum_i c_i u_i\bigg)=0,\qquad
 aw=u_1u_2 .
\]
The $c,c_i$ are integer constants. Impose $aw_{\rm out}=0$ at the
final output unless we explicitly keep that output for another test.
Zero equations can be deleted. The construction is homogeneous,
including when a gate uses the same input twice. At $a=1$ it evaluates
the original polynomial exactly. At $a\ne0$ dividing every coordinate
by $a$ gives an evaluation over $\Q$. The distinction between integral
and rational evaluations will matter when $a$ is allowed to vary.

\begin{theorem}[Normalized spectra]\label{a:normalized}
For any $r\ge1$, the sets of the form
\[
 \{x\in\Z^r:(1,x)\in\mathcal D_M(A_0,A_1,\ldots,A_r)\}
\]
are exactly the c.e.\ subsets of $\Z^r$, already for the six-manifolds
above and frames of disjoint embedded spheres. Moreover, for each $r$
one manifold and one frame of $r+2$ spheres suffice if one specifies
two degrees, $1$ and $e$. As $e$ ranges over $\N$, the spectra in the
other $r$ coordinates then enumerate all c.e.\ subsets of $\Z^r$.
\end{theorem}

\begin{proof}
The specified slice of a c.e.\ set is c.e. Conversely apply
Theorem~\ref{g:real} to the circuit just given, and take the dual
classes of the distinct coordinates $a,x_1,\ldots,x_r$. Each solution
with $a=1$ supplies integral witnesses for \eqref{a:dprm}. Every
witness gives the outputs of all gates and thus a map with the
specified degrees. For the universal version use the c.e.\ relation
of program indices and printed tuples, with a separate input for the
index. The choice of a frame and of disjoint sphere representatives is
made once, using the realization and general position.
\end{proof}

A particular case gives a prescription for partial functions. For a
partial computable function $F\colon\N^u\rightharpoonup\Z^v$, take
$R$ to be its graph. Prescribe the degrees $(1,t_1,\ldots,t_u)$ on
the first $u+1$ spheres. A simultaneous extension exists exactly
when $F(t)$ is defined, and then \emph{every} extension has degrees
$F(t)$ on the remaining $v$ spheres. This records outputs even when
the witnesses of \eqref{a:dprm} have large multiplicities. There is
no uniqueness assertion about the extensions themselves.

\begin{example}[A product table]\label{a:table}
The normalized relation $z=xy$ requires a single quadratic
$az-xy=0$. Its full four-coordinate restriction spectrum is precisely
the set of singular integral matrices
\[
 \begin{pmatrix}a&x\\y&z\end{pmatrix}.
\]
In particular the slice $a=1$ gives the entire integer multiplication
table, including both signs. For a list of products one can reuse any
of the three input coordinates, including $a$, without changing the
interpretation. Identifying the same homology class in two equations
requires the same degree in both. With a separate choice of map for
each equation this implication would fail.
\end{example}

A bound on the prescribed degrees alone cannot in general control the
remaining coordinates by a computable function. For example, fix the
universal frame for one output coordinate. Suppose that a total
computable function of $(e,t)$ bounded the absolute values of the
first-block coordinates of \emph{some} solution whenever $(1,e,t)$
belongs to the restriction spectrum. A finite search in the resulting
box tests all the quadratic equations and the three specified degrees.
This would decide membership for every c.e.\ subset of $\N$, including
the halting set. This argument uses only the first-block projections
and does not require a procedure recognizing spherical classes in all
of $H^2$.

\section{A classification with unrestricted large divisors}
\label{a:divclassification}

For $h\in\Z^d$ write $g(h)=\gcd(|h_1|,\ldots,|h_d|)$, setting
$g(0)=0$. We will prescribe the spectrum on the infinitely many
vectors with $1\le g(h)\le B$ for a fixed integer $B\ge1$. There is
no bound on the sizes of their coordinates. A point of the argument
is that an integer can be forced to divide arbitrarily large circuit
witnesses using a number of equations depending on $B$ and the
circuit alone.

\begin{theorem}[Restriction spectra with all large divisors]
\label{a:tail}
Fix $d,B\ge1$. Suppose $S\subseteq\Z^d$ contains $0$ and every $h$
with $g(h)>B$. Then the following are equivalent.
\begin{enumerate}
\item $S$ is c.e.\ and closed under multiplication by every integer.
\item $S$ is the restriction spectrum of a list of $d$ classes on a
compact smooth manifold.
\item $S$ is the restriction spectrum of a frame of $d$ disjoint
embedded two-spheres on a closed simply connected stably parallelizable
six-manifold with free $H_2$ and $H_3=0$.
\end{enumerate}
One such manifold $M_{d,B}$ suffices. It has frames
$A(e)=(A_1(e),\ldots,A_d(e))$ depending affinely on $e\in\N$.
Their spectra give exactly the sets in the theorem. The frames at $e$
and $e+1$ together extend to a basis. For every fixed $f\colon M_{d,B}
\to S^2$ there is at most one $e$ with
\[
 1\le g\big(D_{A(e)}(f)\big)\le B .
\]
For each $h$ with $g(h)>B$, one map realizes $h$ at all $e$.
\end{theorem}

We give two elementary constructions before the proof. The first
controls common denominators. The second supplies all degrees with
large common divisors, including those in directions which are absent
from the prescribed part.

\subsection{Divisibility from a short chain of powers}

\begin{lemma}\label{a:power}
Let $U$ be a finite list of coordinates and $a$ a distinct coordinate.
Choose $L\ge1$ with $D=2^L>1+\lfloor\log_2 B\rfloor$. For each
$u\in U$ add the equations
\begin{equation}\label{a:guard}
 u_0=u,\qquad a u_j=u_{j-1}^2\quad(1\le j\le L),
\end{equation}
where $u_0$ is notation and the other $u_j$ are fresh coordinates.
They have the following effects on integral solutions.
\begin{enumerate}
\item If $a=0$, all $u\in U$ vanish.
\item If $a\ne0$ and a vector $h$ of integral linear combinations of
$U$ satisfies $1\le g(h)\le B$, then $a$ divides every $u\in U$.
\item Any assignment with $a=1$ extends to these equations.
\end{enumerate}
\end{lemma}

\begin{proof}
The first equation with $j=1$ proves the assertion at zero. At one
take successive squares. For $a\ne0$, iteration gives
$u^D=a^{D-1}u_L$. Let $p$ divide $a$, let $v=v_p(a)>0$, and set
$m=v_p(g(h))$. We use the convention $v_p(0)=+\infty$. Then
\[
 v_p(u)\ge (1-1/D)v\quad(u\in U),\qquad
 m\ge (1-1/D)v .
\]
The last inequality follows since every coordinate of $h$ is a
linear combination with integral coefficients. As
$m\le\lfloor\log_2 B\rfloor<D-1$, we have
\[
 v\le \frac{mD}{D-1}=m+\frac{m}{D-1}<m+1 .
\]
Thus $v\le m<D$. Rounding the first inequality up now gives
$v_p(u)\ge v$. This holds at every prime dividing $a$.
\end{proof}

The length of the chain is of order $\log\log(B+2)$ as $B$ grows.
Its use on the existential witnesses is important. Even when the
visible coordinates can be divided by $a$, a rational witness for the
normalized polynomial does not in general yield an integral one. The
extra coordinates $u_j$ need no further tests, as they are absent
from the original circuit.

\subsection{Vectors with large common divisor}

Let $J=\{B+1,\ldots,2B+1\}$. Use vector coordinates
$y_j\in\Z^d$ for $j\in J$ and abbreviate
\[
 H=\sum_{j\in J}j y_j .
\]
Impose the homogeneous quadratic equations
\begin{align}
 H_i y_{j,l}-H_l y_{j,i}&=0
   &&(j\in J,\ 1\le i<l\le d),\label{a:collinear}\\
 H_i y_{j,i}&=\sum_{\nu=1}^4 v_{j,i,\nu}^2
   &&(j\in J,\ 1\le i\le d).\label{a:pos}
\end{align}
Here and below all such abbreviations for integral linear forms are
substituted directly into the quadratics.

\begin{lemma}\label{a:large}
The possible values of $H$ in
\eqref{a:collinear}--\eqref{a:pos} are $0$ and exactly the vectors
with $g(H)>B$. For each integer $q>B$ there is an assignment of
all coordinates by integral linear forms in a vector $T$ of $d$
variables such that $H=qT$ and the equations hold as polynomial
identities.
\end{lemma}

\begin{proof}
For $H\ne0$, write $H=g w$ with $g=g(H)$ and $w$ primitive. The
minor equations imply $y_j=c_j w$ with $c_j$ rational. An integral
functional taking $w$ to $1$ shows $c_j\in\Z$. Taking any $i$ with
$w_i\ne0$, the left side of \eqref{a:pos} equals $g c_j w_i^2$, so
$c_j\ge0$. It follows that $g=\sum_{j\in J} j c_j>B$. In dimension
one the minor equations are empty and the same reasoning applies.

Every integer $q>B$ is a nonnegative combination $\sum_{j\in J}j c_j$.
For $q\in J$ this is immediate. For $q\ge 2B+2$ subtract $B+1$ and
argue by induction. Fix such coefficients. By Lagrange's four-square
theorem choose integers $b_{j,\nu}$ with
$\sum_\nu b_{j,\nu}^2=q c_j$. Set
\[
 y_{j,i}=c_j T_i,\qquad v_{j,i,\nu}=b_{j,\nu}T_i .
\]
Now $H=qT$ and all the identities hold coefficient by coefficient.
Taking $q=g$ and $T=w$ realizes the desired nonzero vector. The
zero assignment gives $H=0$.
\end{proof}

The coordinatewise squares in \eqref{a:pos} have a second purpose.
For mere nonnegativity one could impose a single four-square
condition on the dot product $H\cdot y_j$. Using separate squares
gives a linear assignment for all inputs at once. We will use its
polynomial identities to construct maps to a wedge of spheres.

\subsection{A fixed manifold and an affine family of frames}

\begin{proof}[Proof of Theorem~\ref{a:tail}]
The implications from (3) to (2) and from (2) to (1) follow from
the definition and \eqref{a:scaling}. For the converse, let $W_e^{(d)}$
be a universal enumeration of c.e.\ subsets of $\Z^d$ and put
\[
 \mathcal U=\{(E,x): E\in\N,\ x\in W_E^{(d)},\
                             1\le g(x)\le B\}.
\]
Use the homogeneous quadratic circuit for $\mathcal U$ in
Section~\ref{a:prescribing}, with distinguished coordinate $a$ and
input coordinates $E,x_1,\ldots,x_d$. Include the final zero test.
Add coordinates $b_i$ satisfying
\[
 a b_i=E x_i\qquad(1\le i\le d).
\]
Use Lemma~\ref{a:power} on the list consisting of $E$, the $x_i$,
the $b_i$, all witnesses, and all gate coordinates of the original
circuit. Independently include
\eqref{a:collinear}--\eqref{a:pos}, together with
\[
 a y_{j,i}=0\qquad(j\in J,\ 1\le i\le d).
\]
Finally introduce $z_i$ with $z_i^2=0$ for $1\le i\le d$.
These coordinates vanish on all integral solutions. They will give
independent directions to the homology classes, whose definition
uses the full coordinate lattice.

Apply Theorem~\ref{g:real} to this fixed system. For $C=B+2$ take as
marks the $d$ linear rows
\begin{equation}\label{a:affine}
 A_i(e)\colon\qquad
 (1+Ce)x_i-C b_i+H_i+e z_i,\qquad 1\le i\le d .
\end{equation}
In the dual coordinates for $x_i,z_i$, the two columns of classes
at $e$ and $e+1$ have determinant
\[
 \det\begin{pmatrix}1+Ce&1+C(e+1)\\ e&e+1\end{pmatrix}=1 .
\]
The minors for the different $i$ occupy disjoint pairs of rows.
Hence the two frames together span a primitive summand of rank $2d$.
The formulas give embedded sphere classes, and any finite list of
the spheres can be taken disjoint.

Consider an integral solution and the vector $h$ of values of
\eqref{a:affine}. At $a=0$ all $x_i,b_i$ vanish, so $h=H$. All large
divisor vectors occur in this way at once for every $e$, by putting
the entire circuit and power chains equal to zero. At $a\ne0$ all
$y_{j,i}$ vanish. Suppose that $1\le g(h)\le B$. Then the $z_i$ also
vanish and $h$ consists of integer combinations of the guarded
coordinates. By Lemma~\ref{a:power} the circuit, including the
witnesses and the $b_i$, can be divided by $a$ over the integers.
Consequently
\[
 (E/a,x/a)\in\mathcal U,\qquad
 h=\big(1+C(e-E/a)\big)x .
\]
If $e-E/a$ is a nonzero integer, the absolute value of the factor
is at least $C-1=B+1$. The assumption on $g(h)$ rules this out.
Thus $e=E/a$, a value uniquely determined by the solution, and
$h=x$ is the integer multiple $a$ of a member of $W_e^{(d)}$.

Conversely, for $(e,x)\in\mathcal U$ use $a=1$, $E=e$ and any
integral witnesses, $b_i=e x_i$ and the indicated successive squares.
Put the variables in \eqref{a:collinear}--\eqref{a:pos} and all $z_i$
equal to zero. The marked values are $x$. Integer multiples are
realized by postcomposition. We have proved the exact formula
\begin{equation}\label{a:exactprofile}
 \mathcal D_{M_{d,B}}(A(e))
   =\{0\}\ \cup\ \{h:g(h)>B\}\
       \cup\!\!\bigcup_{x:(e,x)\in\mathcal U}\!\!\Z x .
\end{equation}
If $W_e^{(d)}=S$ in (1), this is precisely $S$. The uniqueness
statement for a fixed map follows by applying the calculation to its
one projected cohomology vector, which is independent of $e$.
\end{proof}

\begin{corollary}[Primitive tuples]\label{a:primitive}
On a fixed six-manifold with frames of length $d$ one can realize
every sign-invariant c.e.\ set of primitive tuples as exactly the
primitive part of a restriction spectrum, while admitting every
nonprimitive tuple. The frames can be taken as in
\eqref{a:affine} with $B=1$.
\end{corollary}

\begin{proof}
Adjoin zero and the vectors with $g(h)>1$. The resulting set is
closed under integer multiples, since the only multiples of a
primitive vector which are still primitive are its two signs.
\end{proof}

\begin{example}[Separating divisibility levels]\label{a:levels}
For $d=2$, $B=3$, let $P_1,P_2,P_3$ be arbitrary c.e.\ sets of
nonnegative integers with $P_1\subseteq P_2\cap P_3$. Prescribe
membership of $(j,jt)$ for $j=1,2,3$ by $t\in P_j$, allow their
negatives, and allow zero and every vector of gcd at least four.
Exclude every other vector. The only implications among these three
specified levels imposed by integer multiples are the two stated
inclusions. The theorem realizes all three tests on a single frame.
For instance the degree tests at $2$ and $3$ can be independently
undecidable even with no primitive tuple anywhere in the spectrum.
\end{example}

\begin{remark}
The hypothesis on $g(h)$ in Theorem~\ref{a:tail} applies in every
rational direction. A statement about large Euclidean norm would
give no freedom on the unbounded primitive vectors. We do not infer
a classification of spectra with arbitrarily large missing common
divisors from the theorem.
\end{remark}

\section{Wedge maps and the compatibility of local extensions}
\label{a:wedges}

To realize a vector of degrees in the preceding theorem, one
chooses a single target sphere. A stronger conclusion is possible
on the part of the spectrum supplied by
Lemma~\ref{a:large}. In that construction the coefficients of the
formal variables $T_i$ can be interpreted as independent maps to
different summands of a wedge. This gives uniform lifts of large
multiples of the identity matrix. The difference between such lifts
and an actual retraction will survive all the separate local tests
below.

\subsection{Linear families of solutions}

Let $Q_1,\ldots,Q_m$ be the forms used in
Theorem~\ref{g:real}, in $n$ variables. Denote the associated
four-complex by $X$, and let $\rho\colon M\to X$ be the supplied map.
A list of marks in the first block has a row matrix $L$ of size
$d\times n$. Let $V_d=\bigvee_{i=1}^d S^2$ and let
$\iota_i\colon S^2\to V_d$ denote its inclusions. Choose a based map
$j_L\colon V_d\to M$ representing the rows. Paths to the basepoint
cause no ambiguity since $M$ is simply connected. Its composite
with $\rho$ on summand $i$ represents the combination with row $L_i$
of the $n$ spheres in $X$, by the degree-two Hurewicz isomorphism.

\begin{lemma}[Substitution into attaching maps]\label{a:subs}
Let $U$ be an integral $n\times d$ matrix and
$T=(T_1,\ldots,T_d)^{\mathsf T}$ a column of indeterminates.
Suppose all coefficients of all $Q_l(UT)$ are divisible by $N\ge1$.
Let $\alpha_1,\ldots,\alpha_d\in\pi_2(Y)$ have
$N[\alpha_i,\alpha_j]=0$ for every $i,j$, including $i=j$. There is
a map $f\colon M\to Y$ whose composite with $j_L$ represents on the
$i$th sphere the class
\[
 \sum_{j=1}^d (LU)_{ij}\alpha_j .
\]
If $Q_l(UT)=0$ as polynomials, the assertion holds for arbitrary
$\alpha_i$.
\end{lemma}

\begin{proof}
Use $\sum_j U_{ij}\alpha_j$ on sphere $i$ of the wedge in $X$. By
naturality and bilinearity, substituting these classes into a signed
Whitehead product expands exactly as substitution into the
corresponding quadratic monomial. The products on $\pi_2$ are
symmetric, so the coefficients of the monomials $T_iT_j$ for $i<j$
give the coefficients of $[\alpha_i,\alpha_j]$ after collecting both
orders. The coefficient of $T_i^2$ multiplies $[\alpha_i,\alpha_i]$
itself. No division by two occurs. Hence every attaching class dies.
Extend over the four-cells and precompose with $\rho$. The Hurewicz
description of $\rho j_L$ gives the formula.
\end{proof}

It is the coefficient identity which permits substitution in the
presence of $2$-torsion. We will derive it directly from integral
linear assignments, including when the comparison sought involves
only one finite modulus.

\begin{theorem}[Uniform wedge lifts]\label{a:wedge}
For $M_{d,B}$ and $A(e)$ of Theorem~\ref{a:tail}, put
$j_e=j_{A(e)}$, using the matrix of \eqref{a:affine}.
\begin{enumerate}
\item For each $q>B$ there is one map $F_q\colon M_{d,B}\to V_d$
whose composite with every $j_e$ is homotopic to the map with
restrictions $q\iota_i$.
\item There is a single homotopy left inverse for all the suspended
maps $\Sigma j_e$. The inverse here means a map
$\Sigma M_{d,B}\to\Sigma V_d$.
\item Let $Y$ be path connected. Suppose a list of sphere maps has
classes $\alpha_i$ in $\pi_2(Y)$, after choosing paths, with all
$[\alpha_i,\alpha_j]$ of finite order. Then one map $M_{d,B}\to Y$
has those classes along each $j_e$. In particular, on the disjoint
spheres of any one frame the prescribed maps extend exactly.
\end{enumerate}
\end{theorem}

\begin{proof}
Use the linear assignment from Lemma~\ref{a:large} with the circuit,
power chains, $a$ and $z_i$ all zero. Its matrix $U_q$ satisfies
$Q_l(U_q T)=0$ as polynomials and $A(e)U_q=q I_d$ for every $e$.
Take $Y=V_d$ and $\alpha_i=\iota_i$ in Lemma~\ref{a:subs}.
The map on $X$ is independent of $e$. This proves (1).

For (2) pinch the suspension of $M_{d,B}$ to two copies. Apply
$\Sigma F_{q+1}$ to the first and $\Sigma F_q$ with the suspension
coordinate reversed to the second, then fold. Naturality of the
pinch map reduces the assertion on each summand of $\Sigma V_d$ to
$(q+1)\Sigma\iota_i-q\Sigma\iota_i=\Sigma\iota_i$ in
$\pi_3(\Sigma V_d)$. The homotopies combine on the wedge.

For (3), take a positive common annihilator $N$ of the finitely
many products and choose $q>B$ congruent to $1$ modulo $N$.
To correct the prescribed degrees independently of $e$, define
a matrix $R$ by the two rows per index
\[
 (RT)_{x_i}=T_i,\qquad (RT)_{z_i}=-C T_i ,
\]
and put every other row zero. Then $A(e)R=I_d$ for all $e$ by
\eqref{a:affine}. The matrix $U=U_q-(q-1)R$ satisfies
$A(e)U=I_d$ and $U\equiv U_q\bmod N$. The coefficients of
$Q_l(UT)$ are therefore multiples of $N$. Lemma~\ref{a:subs}
applies to these $\alpha_i$ and gives the required map independently
of $e$. For a chosen disjoint frame the resulting restrictions are
freely homotopic to the prescribed maps, hence can be adjusted by
homotopy extension.
\end{proof}

In particular every path connected $Y$ with torsion $\pi_3(Y)$
passes the last test, without finiteness of $\pi_2(Y)$. The weaker
condition on the specified products includes further targets. The
proof distinguishes the degrees in $\pi_2$ from the obstructions
in $\pi_3$. Multiplying a chosen $\alpha_i$ by $q\equiv1\bmod N$
need not leave it unchanged. The correction by $R$ is what restores
the prescribed $\pi_2$ classes exactly. The wedge assertion is a
based homotopy statement. It does not give a retraction of a
connected manifold onto a disconnected union.

\subsection{Local spectra and a sufficient compatibility test}

For $\Z\subseteq R\subseteq\Q$ we write $S^2_R$ for the
sphere localized by inverting exactly the primes that are units in $R$. Thus
$\Z_{(p)}$ denotes the ring of fractions with denominator prime to
$p$, and $\Z[1/p]$ inverts $p$. The facts about localization of
simply connected spaces used here are that
$\pi_i(S^2_R)=\pi_i(S^2)\otimes R$ for $i\ge 2$ and localization is an
$R$-homology equivalence \cite[Chapter~II]{a:hmr}. We take
$\omega_R\in H^2(S^2_R;R)$ pulling back to $\omega$ over $R$.
In particular $\omega_R^2=0$ and evaluation on $\pi_2(S^2_R)$ is
the identification with $R$. We denote by $\mathcal D_{M,R}(L)$
the resulting spectrum in $R^d$.

\begin{proposition}[Projected local solutions]\label{a:localeq}
For the realization of any system $Q$ as above and any matrix $L$ of
first-block rows,
\begin{equation}\label{a:localset}
 \mathcal D_{M,R}(L)=
 \{Lx:x\in R^n,\ Q_l(x)=0\ (1\le l\le m)\}.
\end{equation}
For integral prescribed degrees $h$, a necessary and sufficient
condition for simultaneous integral extension is the following.
Choose a nonempty collection of such rings $R_\nu$ with
$\bigcap_\nu R_\nu=\Z$. There must be extensions of degrees $h$ over
all $R_\nu$ whose pulled-back generators have the same rational
\emph{first-block projection}. The other coordinates need not be
compared.
\end{proposition}

\begin{proof}
Extend the integral cohomology basis by scalars to $R$. The
pullback of $\omega_R$ has square zero. Its pairings after squaring
with the extra basis elements of Theorem~\ref{g:real} are $2Q_l(x)$
on the first coordinates $x$. Since $R\subseteq\Q$, this forces
$Q_l(x)=0$. For the reverse inclusion use on the $i$th sphere of $X$
the element $x_i$ of $\pi_2(S^2_R)$. The attaching obstructions
vanish by the same computation as for integral coefficients.
Bilinearity over $R$ follows by clearing denominators, since all
the inverted primes act bijectively on $\pi_3(S^2_R)$. The
restrictions of the resulting map from $M$ have degrees $Lx$.

An integral extension gives the specified local ones by
postcomposition. Conversely a common rational first block $x$
belongs to every $R_\nu^n$, hence to $\Z^n$. The equations $Lx=h$
and $Q_l(x)=0$ hold rationally and therefore integrally. Use
\eqref{a:localset} for $R=\Z$, followed by homotopy extension on
the spheres.
\end{proof}

For $M_{d,B}$ and any $R\supsetneq\Z$ the spectrum in
\eqref{a:localset} is $R^d$ for every $A(e)$. Choose a prime
invertible in $R$ and a power $q$ of it exceeding $B$. Such a
prime exists by Bezout's identity applied to a reduced nonintegral
fraction in $R$. The assignment $U_q(h/q)$ gives degree vector $h$
for every $h\in R^d$, simultaneously for all $e$. Alternatively
one can postcompose $F_q$ with the classes $h_i/q$ in the localized
sphere. At $R=\Z$ the answer is \eqref{a:exactprofile}.

\begin{corollary}[Two denominators suffice]\label{a:two}
Fix relatively prime integers $r,s>1$. In the classification of
Theorem~\ref{a:tail} each integral degree vector is realized
separately over $\Z[1/r]$ and $\Z[1/s]$. Determining whether some
two such realizations have equal projected rational classes is
c.e.-complete as the frame index varies, already for the fixed vector
$(1,0,\ldots,0)$. The same holds for the family of all prime-local
rings $\Z_{(p)}$.
\end{corollary}

\begin{proof}
Both intersections of rings are $\Z$. By
Proposition~\ref{a:localeq} the decision set is c.e. To reduce the
halting problem, produce an enumeration program that prints the
vector $(1,0,\ldots,0)$ only if a given computation halts and
prints nothing else. By \eqref{a:exactprofile} the vector occurs
integrally precisely in the halting case.
\end{proof}

There is a useful distinction between these statements and finite
congruence compatibility. In fact, for a fixed integral $h$ there
are coherent solutions to $Q(x)=0$, $A(e)x=h$ modulo \emph{all}
positive integers, with the same solutions working at every $e$.
Choose two relatively prime $q,q'>B$. At each prime $p$ use
$U_q(h/q)$ if $p\nmid q$, and $U_{q'}(h/q')$ otherwise.
These vectors can be reduced at every power of the respective prime.
The Chinese remainder theorem gives compatible vectors at all
moduli. These congruence classes need not be induced by a single
rational vector. A common rational solution integral at every
prime would already be integral, which by the corollary is the
undecidable condition.

\begin{example}[Two incompatible charts]\label{a:twoexample}
For $d=B=1$ take an index printing nothing. In the construction
$H=2y_2+3y_3$. One rational assignment has $y_2=1/2,y_3=0$ and
another has $y_2=0,y_3=1/3$, both with $H=1$. In the first use the
four squares $(1/2)^2+(1/2)^2+0+0$ for $H y_2$, and in the second
use three copies of $(1/3)^2$ and one zero for $H y_3$. All other
variables vanish. These assignments work on the two respective
rings. The obstruction to integral degree one is stronger than the
observation that these particular assignments differ. Formula
\eqref{a:exactprofile} rules out every choice of a common first
block.
\end{example}

\subsection{Arbitrarily close projected classes over two rings}

The compatibility condition in Proposition~\ref{a:localeq} requires
equality inside a rational vector space. It is natural to ask whether
the two sets being compared are separated by some positive distance
whenever exact agreement is impossible. Even for two fixed rings
with intersection $\Z$, this distance can be zero in every instance.

\begin{theorem}[Approximate agreement]\label{a:distance}
For $M_{d,B}$ there are two relatively prime integers $r,s>1$
depending only on $B$ with the following property. For every
$h\in\Z^d$ and every $\epsilon>0$ there are maps to the spheres localized over
$\Z[1/r]$ and $\Z[1/s]$ realizing the degree vector $h$ at every
$A(e)$ whose
pulled-back rational cohomology classes differ by less than
$\epsilon$ in a fixed norm on $H^2(M_{d,B};\R)$. They may be chosen
with the additional cohomology coordinates zero. For $h=(1,0,\ldots,0)$ the set of indices $e$ for which two maps realizing $h$ at the single frame $A(e)$ can have identical rational pullbacks is c.e.-complete.
\end{theorem}

\begin{proof}
Put $l=B+1$, $m=B+2$. In particular $l,m\in J$. Use the real
ellipsoid
\[
 \mathcal E=\{(U,V)\in\R^4\times\R^4:
                  l\|U\|^2+m\|V\|^2=1\}.
\]
For any point of this ellipsoid with coordinates in a subring $R$
of $\Q$, make an assignment
\[
 \begin{aligned}
 y_{l,i}&=h_i\|U\|^2, & v_{l,i,\nu}&=h_i U_\nu,\\
 y_{m,i}&=h_i\|V\|^2, & v_{m,i,\nu}&=h_i V_\nu .
 \end{aligned}
\]
Set all remaining coordinates to zero. Then $H=h$ and
\eqref{a:collinear}--\eqref{a:pos} hold over $R$. This is a
continuous polynomial prescription in the real coordinates
of $\mathcal E$. As in the proof of Proposition~\ref{a:localeq},
maps constructed through $X$ realize precisely these coordinates
with the additional block zero.

We show that both rings have dense sets of points in $\mathcal E$.
For a positive integer $t$ put $n_t=l+mt^2$. There is a point
over $\Z[1/n_t]$, since if $W\in\Z^4$ satisfies
$\|W\|^2=n_t$, we may take $U=W/n_t$ and $V=tW/n_t$.
For any one coordinate of $U$ and one of $V$, use the transformation
on this pair given by
\[
 \frac{1}{n_t}
 \begin{pmatrix}
 l-mt^2&-2mt\\
 2lt&l-mt^2
 \end{pmatrix}.
\]
In the scaled coordinates $\sqrt l\,U,\sqrt m\,V$ it becomes a
plane rotation. Its entries before scaling belong to $\Z[1/n_t]$
and the same holds for its inverse. Choose
\[
 r=n_1=2l+1,\qquad s=n_r=l+m r^2 .
\]
Then $\gcd(r,s)=\gcd(r,l)=1$. For $t=1$ the trace of the plane
rotation is $-2/(2l+1)$, and for $t=r$ it lies strictly between
$-2$ and $-1$ since $mr^2>3l$. Neither trace is an integer.
A rotation of finite order would have trace an algebraic integer,
being the sum of two roots of unity. A rational algebraic integer is
an integer. Thus for each choice of $t$ the rotation has infinite
order and its powers are dense in the circle. Indeed, an infinite
subgroup of the circle has elements of arbitrarily small positive
angle by partitioning the circle into short arcs and taking
differences. Multiples of such angles approximate every angle.

For each of the two rings, in the scaled coordinates the closure
of the group generated by these transformations therefore contains
all rotations in each plane joining a $U$-axis to a $V$-axis.
Conjugating by a quarter turn in a plane of this kind gives
rotations also in planes within each block. These coordinate
rotations act transitively on the unit sphere, since successive
rotations can eliminate all but the first coordinate. The orbit of
the indicated point over the ring is consequently dense in
$\mathcal E$. The argument uses the original coordinates to
ensure denominators and the scaled coordinates only to prove
density over $\R$.

Approximate any one real point of $\mathcal E$ from each ring
and use continuity of the polynomial prescription. This gives the
desired arbitrarily small difference. Exact agreement for the
specified frame is equivalent to integral extension by
Proposition~\ref{a:localeq}. In the positive case one can localize
the same integral map on both rings, and the final assertion
follows from Corollary~\ref{a:two}.
\end{proof}

The solutions approximating one another above all belong to the
part of the equations with $a=0$. Their existence has no dependence
on the computation encoded by the frame. For an integral degree
vector of gcd one there is no integral solution on that part at all.
Thus even when an integral extension exists, the approximations
just constructed need not approach it.

\subsection{Exact restriction matrices for maps to a wedge}

One might expect the possibility of prescribing all integral degree
vectors to imply that $j_e$ has a homotopy left inverse. Such an
inverse would allow all the vectors to be realized by composing a
\emph{single} map to a wedge with maps of that wedge to $S^2$. This
implication fails in the manifolds above. In fact their entire matrix
problem has a simple description.

For $f\colon M_{d,B}\to V_k$ let $P_f$ be the $d\times k$ matrix
whose $(i,j)$ entry is the degree on $A_i(e)$ after collapsing all
summands of $V_k$ except the $j$th. This specifies the homotopy class
of $f j_e$ by Hurewicz. The content of an integral matrix is the
nonnegative gcd of its entries. Matrix ranks are taken over $\Q$.

\begin{theorem}[Restriction matrices]\label{a:matrix}
Fix $e$ and $k\ge1$. An integral $d\times k$ matrix $P$ occurs
as $P_f$ exactly in the following cases.
\begin{enumerate}
\item $P=0$.
\item $P$ has rank one and a generator of the cyclic group
$P\Z^k$ belongs to $\mathcal D_{M_{d,B}}(A(e))$.
\item $P$ has rank at least two and its content exceeds $B$.
\end{enumerate}
In the third case a single $f$ works at all $e$.
\end{theorem}

\begin{proof}
For the zero matrix take the constant map. In rank one, write
$P=v w^{\mathsf T}$ where $v$ is a generator of the image lattice
and $w\in\Z^k$ is primitive. Given a map realizing $v$, compose with
a representative of $w$ in $\pi_2(V_k)$. Conversely there is a
column $T\in\Z^k$ with $P T=v$. Postcomposing $f$ with a map
$V_k\to S^2$ of degree list $T$ realizes $v$. If the content is
$q>B$ then $P/q$ is an integral matrix of a map $V_d\to V_k$.
Precompose with $F_q$ from Theorem~\ref{a:wedge}. This proves
all sufficiency assertions.

For the remaining necessity, suppose $P=P_f$ has rank at least
two. Postcompose $f$ with maps $V_k\to S^2$ of all integral degree
lists $T$. The projected cohomology coordinates of these composites
are integral linear forms in $T$, since the pullback through $f$ is
linear. They satisfy all defining quadratic equations as polynomial
identities. Indeed, each equation holds at all $T\in\Z^k$, so is
zero by repeated univariate interpolation. Their readings in
\eqref{a:affine} are exactly $P T$. We view the coordinates as
elements of $\Q[T_1,\ldots,T_k]$.

If the form $a$ is nonzero, each of $x_i,b_i$ is a rational multiple
of $a$. To see this, the first equation $a u_1=u^2$ in its chain
implies that the square of the linear form $u$ vanishes on the
hyperplane $a=0$. Then $u$ vanishes there and is proportional to
$a$. Also, $a y_{j,i}=0$ forces all $y_{j,i}=0$, and the $z_i$
vanish identically. Thus all components of $P T$ are multiples of
one form, contrary to the rank assumption.

It follows that $a=0$ identically. The power equations force all
$x_i,b_i=0$, so $P T=H$. Choose two linearly independent components
$H_i,H_l$. For every $j$, the identity
$H_i y_{j,l}=H_l y_{j,i}$ implies $y_{j,i}=c_j H_i$ with
$c_j\in\Q$. Indeed one can set $H_i=0$, where $H_l$ is not
identically zero, and use that a polynomial ring on a hyperplane
is an integral domain. The other minor identities now give
$y_j=c_j H$ in every component. Equation~\eqref{a:pos} at any real
input with $H_i\ne0$ implies $c_j\ge0$.

Let $q$ be the content of $P$. The entries of $c_j P$ are integral,
so $q c_j$ is integral by Bezout's identity. From $H=\sum_j j y_j$
and $H\ne0$ we get
\[
 q=\sum_{j\in J}j(qc_j).
\]
All summands are nonnegative integers and at least one is positive,
so $q>B$.
\end{proof}

\begin{corollary}[All scalar prescriptions without a wedge splitting]
\label{a:nosplit}
For $d\ge2$ there is a frame with $\mathcal D_M(A)=\Z^d$ for
which the least positive $q$ admitting a map $M\to V_d$ of
restriction matrix $q I_d$ is $B+1$, for any prescribed $B\ge1$.
Nevertheless the wedge map splits after one suspension, and admits
a homotopy left inverse after every proper localization.
\end{corollary}

\begin{proof}
Use an index enumerating $\Z^d$. The matrix theorem applies to
$q I_d$ since its rank is at least two. The suspended splitting is
Theorem~\ref{a:wedge}. For a proper localization choose $q>B$
invertible there and follow $F_q$ by the map to the localized wedge
having the localized inclusions divided by $q$ on $\pi_2$. The
result restricts along $j_e$ to the localization map of the wedge
up to homotopy. The universal property of localization gives the
assertion for the localized domain.
\end{proof}

The rank condition has a geometric explanation in this proof.
A rank-one image only asks for a line of integral multiples of a
single solution. Two independent columns would give an entire
linear family in the quadratic zero set, including all sums of
solutions from that family. The divisibility equations allow
the first possibility with arbitrary enumerable data while
restricting the second to the part constructed by
\eqref{a:collinear}--\eqref{a:pos}.

\subsection{Comparing full spectra}

The computation required to compare two frames can be greater
than the computation required to test a fixed tuple. For clarity
we use the following terminology. A set is $\Pi^0_2$ if membership
of $n$ is expressible as $\forall t\,\exists s\,R(n,t,s)$ with a
decidable relation $R$ on natural numbers. A set is $\Sigma^0_2$
if its complement is $\Pi^0_2$. Completeness here and below is for
computable many-one reductions, so a single computed instance must
encode the original question.

\begin{proposition}\label{a:comparison}
Fix $d\ge2$, $B\ge1$ and the manifold of Theorem~\ref{a:tail}.
The following tests on its affine family of frames are
$\Pi^0_2$-complete.
\begin{enumerate}
\item Does a given frame have full restriction spectrum $\Z^d$?
\item Is the spectrum at one index contained in the spectrum at
a second index?
\item Are the spectra at two indices equal?
\end{enumerate}
The test whether a given spectrum contains only finitely many
primitive vectors is $\Sigma^0_2$-complete.
\end{proposition}

\begin{proof}
Use the uniform enumeration in \eqref{a:exactprofile}. Fullness
means every tuple appears by some stage. Containment means that
each tuple printed at a given stage of the first enumeration appears
by some stage of the second. Equality is two containments. These
are $\Pi^0_2$ conditions, since finitely many universal or existential
variables of the same kind can be coded together. Finiteness of
the primitive part says that there is a coordinate bound beyond
which no primitive tuple is ever printed. This is $\Sigma^0_2$.

Given $\forall t\,\exists s\,R(n,t,s)$, use the primitive vectors
$u_t=(1,t,0,\ldots,0)$ for $t\in\N$. Make a program which prints
all vectors other than the pairs $\pm u_t$, and prints those pairs
when the corresponding witness $s$ is found. The tests on tuples
outside these pairs are decidable, and all searches can be run in
parallel by finite stages. A primitive tuple can be obtained by
integer scaling only from itself or its negative. Therefore
\eqref{a:exactprofile} gives full spectrum exactly for the stated
universal-existential condition. The other two lower bounds follow
by using a fixed full spectrum as the first argument.

For the finiteness statement start with
$\exists t\,\forall s\,R(n,t,s)$. At stage $m$ find the least
$t\le m$ for which $R(n,t,s)$ holds for every $s\le m$, putting
$t=m+1$ if no such value exists. Print $u_t$. If a true witness
exists, the chosen value eventually stabilizes at the least one,
since all smaller candidates are eventually refuted. Otherwise
it tends to infinity, since each finite initial segment is eventually
refuted. The primitive part of the resulting spectrum consists
exactly of the printed vectors and their negatives. In both
reductions the enumeration program is obtained effectively by
inserting $n$ into a fixed program.
\end{proof}

All the frames compared here have the same local spectra and the
same possible restriction matrices of rank at least two. Thus
those two kinds of information, taken even in their entirety,
do not settle containment of the integral scalar spectra.

\section{One marked sphere and two prescribed parameters}
\label{a:one}

There are two useful ways to put a computation into a sphere
retraction. The case $d=B=1$ of Theorem~\ref{a:tail} gives an
affine line of primitive classes, with one index for an enumeration
program. A second construction keeps the program and its input as
separate integral coordinates. It also provides the auxiliary
variables needed to impose a geometric duality condition later.
We record both forms of the retraction test.

\subsection{An affine line}

\begin{corollary}\label{a:affineret}
There are two members $P,Q$ of a homology basis of a fixed
six-manifold as above such that retraction onto a sphere of class
$P+eQ$, $e\in\N$, is c.e.-complete. For each $h\in\Z$ other than
$1,-1$, there is one map to $S^2$ taking the value $h$ on all
these classes. No single map takes value one on two different
members of the line. The same nonexistence holds if either sign of
unit degree is permitted separately at the two indices.
\end{corollary}

\begin{proof}
The degree possibilities at $e$ are all integers except possibly
$\pm1$. Degree one occurs exactly if the $e$th program enumerates
$1$ or $-1$. This condition is c.e.-complete by the program
construction of Corollary~\ref{a:two}. The frame at zero and that
at one extend together to a basis. Subtracting the first from the
second gives the required $Q$. Apply the uniform and uniqueness
assertions of Theorem~\ref{a:tail}. A degree-one restriction to a
marked sphere is homotopic to its identification with the target,
so the homotopy extension property yields a retraction. A degree
minus one can be changed to degree one by a reflection.
\end{proof}

In dimension five every primitive class of the free quotient in
the setting of Theorem~\ref{g:low} gives a retraction. On the
six-manifold of the corollary the marks can already be made the
first two coordinates $(1,e)$ in a fixed basis. Thus questions
about divisibility in $H_2$ alone cannot distinguish the two cases.
More precisely, the automorphism group of the free abelian group
acts transitively on the indicated primitive vectors, whereas a
self-homotopy equivalence preserves their degree spectra.

\subsection{A quadratic family}

Let $W_e$ now enumerate the c.e.\ subsets of $\N$. Choose a
polynomial $P(E,T,Z)$ as in \eqref{a:dprm} such that
\[
 (\exists Z\in\Z^s)\ P(e,t,Z)=0
 \quad\Longleftrightarrow\quad
 e,t\in\N\ \text{and}\ t\in W_e .
\]
When the left-hand side is evaluated at signed integers this formula
means the relation on the right is false outside $\N^2$.

\begin{theorem}[One moving sphere]\label{a:single}
There is a fixed closed simply connected stably parallelizable
six-manifold $M$ with free $H_2$ and $H_3=0$ and primitive homology
classes $A_{e,t}$, quadratic in $(e,t)$, with
\begin{equation}\label{a:singleset}
 \mathcal D_M(A_{e,t})=
 \begin{cases}
 \Z & \text{if }t\in W_e,\\
 \Z\setminus\{-1,1\}&\text{if }t\notin W_e .
 \end{cases}
\end{equation}
Represent a class by any oriented embedded two-sphere. The identity
extends to a retraction exactly in the first case. In both cases
the following assertions hold.
\begin{enumerate}
\item The suspended inclusion has a homotopy left inverse.
\item The identity extends after localizing its target at any proper
localization of $\Z$.
\item Any map from the sphere in a class $\alpha\in\pi_2(Y)$ with
$[\alpha,\alpha]$ of finite order extends over $M$.
\end{enumerate}
Integral retraction is equivalent to the existence of prime-local
extensions with a common rational first block as in
Proposition~\ref{a:localeq}.
\end{theorem}

\begin{proof}
Take the homogeneous circuit with homogenizing variable $a$, inputs
$b,c,Z$, and output $v$ for $P(b,c,Z)$. Retain this output, omitting
the final zero condition. With new scalar variables $r,\ell,d$ and
two lists $u,w$ of four variables each, impose
\begin{equation}\label{a:singleeq}
 \begin{aligned}
 ar&=b^2+c^2, & a\ell&=r^2,\\
 ad&=2\|u\|^2+3\|w\|^2-a^2, & dv&=0 .
 \end{aligned}
\end{equation}
Here $\|u\|^2=\sum_i u_i^2$ and likewise for $w$.
Apply Theorem~\ref{g:real} once to this fixed system. Use the
homology class $A_{e,t}$ with degree functional
\begin{equation}\label{a:lambda}
 \lambda_{e,t}=(1+e^2+t^2)a-2eb-2tc+r .
\end{equation}
Its coefficient of $r$ is one, proving primitivity. The first
equation of \eqref{a:singleeq} gives the identity
\begin{equation}\label{a:identity}
 a\lambda_{e,t}=a^2+(b-ea)^2+(c-ta)^2 .
\end{equation}
For $\lambda_{e,t}=1$ an integer $a$ satisfies $a\ge a^2$, hence
is zero or one. At zero the right hand side forces $b=c=0$, and
$a\ell=r^2$ gives $r=0$, which is incompatible with degree one.
At one we must have $b=e$ and $c=t$. The integer
$2\|u\|^2+3\|w\|^2$ cannot equal one. Hence $d\ne0$, the output
$v$ vanishes, and the circuit supplies an integral witness for
$t\in W_e$.

Given a witness use $a=1$, $b=e$, $c=t$, $r=e^2+t^2$ and
$\ell=r^2$. Evaluate the circuit on that witness, and set
$d=-1$, $u=w=0$. These coordinates give degree one. The
identification with retraction follows as in
Corollary~\ref{a:affineret}.

To obtain a degree $h$ with $|h|\ge2$, first use the same circuit
evaluation with \emph{arbitrary} integral inputs $Z$ and no demand
on $v$. Scale all its coordinates and $a,b,c,r,\ell$ by $h$.
The relevant homogeneous equations persist. Write
$h^2=2A+3B'$ with $A,B'\ge0$ integers, taking $B'=0$ for even $h$
and $B'=1$ for odd $h$. Express $A,B'$ as sums of four squares in
$u,w$ respectively. Now $d=0$ satisfies the remaining two
equations even for $v\ne0$. Formula~\eqref{a:lambda} gives degree
$h$. The constant map gives degree zero and reflection exchanges
the two unit degrees. This proves \eqref{a:singleset}.

The suspended maps of degrees three and two on the marked sphere
can be subtracted using the pinch construction of
Theorem~\ref{a:wedge}. To obtain a local extension, divide the
first-block solution for $h=p$ by any prime $p$ inverted in the
coefficient ring. Equation~\eqref{a:localset} gives the extension.
The compatibility assertion also follows from
Proposition~\ref{a:localeq}. Finally let $N$ be the order of
$[\alpha,\alpha]$, including $N=1$ when this product is zero.
Take the integral solution of degree $1+N$ and subtract $N$ from
the coordinate $r$ alone. The new coordinates satisfy all equations
modulo $N$, and the degree reading is one over $\Z$. As a
one-column matrix they meet the hypotheses of
Lemma~\ref{a:subs}. Use $\alpha$ on its one target column. This
gives the desired class on the marked sphere, which suffices by
homotopy extension.
\end{proof}

For any fixed $e$ for which $W_e$ is c.e.-complete, a reduction
outputs the integer vector of \eqref{a:lambda} on input $t$.
Proposition~\ref{g:mark} gives an alternative input by a marked
subpolyhedron. The ambient manifold is fixed in both models. For an
arbitrary integral homology class the positive retraction instances
are enumerable by computing the degree against each simplicial map
as in Section~\ref{a:prescribing}. Together with
Theorem~\ref{g:low} this proves the sharp dimension assertion for
retraction onto a marked sphere in closed simply connected smooth
manifolds.

\begin{corollary}[Fixed spheres with varying degrees]\label{a:triple}
On the same $M$, take a fixed frame of three embedded spheres dual to
the coordinates $a,b,c$. Prescribed maps to $S^2$ of degrees
$(1,e,t)$ extend simultaneously exactly for $t\in W_e$. Every
multiple $h(1,e,t)$ with $h\ne\pm1$ extends, as does the tuple after
every proper localization. The variant with a fixed pair and degrees
$(1,t)$ has a c.e.-complete example.
\end{corollary}

\begin{proof}
Setting $a=1$, $b=e$, $c=t$ immediately gives $d\ne0$ in
\eqref{a:singleeq}. The witness and scaling constructions in the
proof of Theorem~\ref{a:single} have the required degrees on the
three spheres. For the fixed pair specialize $e$ in the polynomial
to an index of a complete set, use $c$ for the remaining input,
and retain the equations for $ad$ and $dv$ only, in addition to
the circuit. The identical argument on the two dual spheres of
$a,c$ applies.
\end{proof}

The two versions ask for different sorts of data. In
Corollary~\ref{a:triple} one can fix the subspace permanently and
vary only the boundary maps. In Theorem~\ref{a:single} the map to
extend is always an identification and all data lie in the
homology class. The sum of squares in \eqref{a:identity} is the
mechanism transferring a list of three prescribed degrees into
one restriction equation.

\section{Which spheres admit a common extension?}
\label{a:common}

A family of individually retractable spheres can have nontrivial
relations under simultaneous extension. We will realize arbitrary
c.e.\ combinatorics of bounded dimension in this way. The bound on
dimension here is a bound on the number of marks which can be
served by the same map. The ambient manifold again has dimension
six.

Let $k\ge1$ and let $\mathcal K$ be a family of finite subsets of
$\N$ containing the empty set, closed under taking subsets and
satisfying $|F|\le k$ for each $F\in\mathcal K$. Such a family is
a simplicial complex allowing unused labels. It is c.e.\ if a
program prints exactly its faces, encoded by finite increasing
lists. A computable family of homology classes on a fixed compact
smooth manifold always gives a c.e.\ family of finite sets on which
degree one is simultaneously attainable. Indeed one can enumerate
maps and finite sets, checking the degrees for each pair. This gives
a necessary condition even if all individual retractions are given.

\begin{theorem}[Realization of finite compatibility patterns]
\label{a:faces}
For every such c.e.\ $\mathcal K$ there are a fixed six-manifold
as in Theorem~\ref{a:single} and primitive classes $A_t$,
$t\in\N$, with the following properties.
\begin{enumerate}
\item As $f$ runs over maps to $S^2$, the sets
\[
 D(f)=\{t:\langle f^*\omega,A_t\rangle=1\}
\]
are exactly the faces of $\mathcal K$. Whenever $D(f)$ is nonempty,
the full degree sequence is
\begin{equation}\label{a:fullsequence}
 \langle f^*\omega,A_t\rangle
   =1+3\prod_{v\in D(f)}(t-v).
\end{equation}
\item For each $h\in\Z\setminus\{-1,1\}$ there is a single map of
degree $h$ on every $A_t$.
\item The classes $A_t$ are given by an integer-valued polynomial
of degree $k$. Every $k+1$ consecutive classes form a basis of the
same primitive rank-$(k+1)$ direct summand.
\end{enumerate}
For any finite list of distinct labels take disjoint embedded
representatives. Prescribed maps of degree one to a common sphere
extend simultaneously if and only if the list is a face. No common
map can have degree one at one mark and minus one at another.
\end{theorem}

\begin{proof}
For $F\in\mathcal K$ form the polynomial
\[
 P_F(T)=\prod_{v\in F}(T-v),\qquad P_\varnothing(T)=1.
\]
Use its coefficient vector $(x_0,\ldots,x_k)$ padded with zeros
through degree $k$. These vectors constitute a c.e.\ subset of
$\Z^{k+1}$, since the coefficient computation is effective.
Apply the homogeneous circuit of Section~\ref{a:prescribing} to this
relation with homogenizing variable $a$. Include its final zero
test. With new coordinates $\ell_j,s,U,V,z_j$ impose
\begin{equation}\label{a:faceeq}
 \begin{aligned}
 a\ell_j&=x_j^2 &&(0\le j\le k),\\
 as&=0,\qquad s^2=2\|U\|^2+3\|V\|^2,
    && U,V\in\Z^4,\\
 z_j^2&=0 &&(1\le j\le k).
 \end{aligned}
\end{equation}
Use Theorem~\ref{g:real}, and let the homology class $A_t$ have
degree functional
\begin{equation}\label{a:facefunctional}
 L_t=a+s+3\sum_{j=0}^k x_j t^j+
                      \sum_{j=1}^k z_j\binom{t}{j}.
\end{equation}
The $z_j$ are coordinates of the quadratic system, independent of
the extra cohomology coordinates in the geometric realization.

At $a=0$ all $x_j$ vanish, and every degree equals $s$. The
available $s$ are exactly the integers other than $1,-1$. For
$|s|\ge2$, use $s^2=2A+3B'$ and two applications of the
four-square theorem as before, with every circuit coordinate zero.
Use the zero solution for $s=0$. This proves assertion (2).

If $a\ne0$ then $s=0$. Every prime dividing $a$ divides all
$x_j$ by \eqref{a:faceeq}. Since $z_j=0$ as well, any such prime
divides every $L_t$. Thus $L_t=1$ anywhere forces $a=\pm1$.
Reduction modulo three gives $a=1$. The circuit now produces the
coefficient vector of a face $F$, and $L_t=1+3P_F(t)$ for all
$t$. Its unit level set is precisely $F$. Conversely each face
supplies witnesses and an assignment with $a=1$, $\ell_j=x_j^2$
and $s,U,V,z$ all zero. These solutions produce the required maps.
All maps without a degree-one restriction yield the empty face.
The same congruence modulo three excludes opposite unit signs on
a single map. Reflection gives degree sequences with level $-1$
from those with level $1$.

For the lattice assertion use the expansion
\[
 A_t=\sum_{j=0}^k\binom{t}{j}C_j,\qquad
 C_j=\sum_{i=0}^j(-1)^{j-i}\binom ji A_i .
\]
It follows by the finite difference identity for integer-valued
polynomials, or by checking equality at $0,\ldots,k$ and
interpolating. In the rows dual to $a,z_1,\ldots,z_k$ the
columns $C_j$ form the identity matrix. Hence the $C_j$ span a
primitive summand. On $t,t+1,\ldots,t+k$ the binomial evaluation
matrix is unimodular. Indeed its rows of successive forward
differences at $t$ are triangular with diagonal entries one by
Pascal's identity, and the row transformation is integral with
determinant one. This proves (3).

By Proposition~\ref{g:mark} any finite list can be represented
disjointly and effectively. A simultaneous extension has the given
list contained in $D(f)$, hence the list is a face by downward
closure. For a face choose the map having exactly that unit level
set and adjust on the disjoint spheres by homotopy extension.
\end{proof}

\subsection{How small can the family of classes be?}

Two lower bounds help distinguish the complexity of the homology
classes from that of the equations. The first holds even for degree
tests on arbitrary spaces. The second uses discreteness of the
integral homology lattice, and allows completely arbitrary
dependence of a class on its label.

\begin{proposition}\label{a:optimal}
Suppose the possible sets $D(f)$ are all finite of size at most
$k$, and some set has size $k$. Then a polynomial sequence of classes
in rational homology giving those tests must have degree at least
$k$. If \emph{every} $k$-element set occurs, and $H_2$ is finitely
generated, the classes span at least $k+1$ rational dimensions,
without assuming polynomial dependence. Both bounds are sharp.
\end{proposition}

\begin{proof}
For a degree less than $k$, the polynomial
$t\mapsto\langle f^*\omega,A_t\rangle-1$ vanishing at $k$ distinct
labels would vanish identically. This is incompatible with
finiteness of $D(f)$.

For the other assertion, pass to the free quotient of $H_2$ inside
its rational vector space. Suppose the span of the marks has
dimension at most $k$. All marks are nonzero, and they are pairwise
distinct. Indeed, to separate two labels take a $k$-element set
containing one and omitting the other. The affine span cannot have
dimension less than $k$, since an affine basis of at most $k$ marks
could be included in a face of size $k$. A linear degree functional
equal to one on the basis would equal one throughout the affine
span. Thus the linear span has dimension exactly $k$.

Choose marks $v_1,\ldots,v_k$ forming a rational linear basis of the
span. For each other mark $w=\sum_j m_j v_j$, take for each $i$
a degree functional with value one at $w$ and at all $v_j$ except
$v_i$. Its value $r_i(w)$ at $v_i$ is an integer other than one.
For fixed $i$ no two other marks can have the same $r_i$. Indeed,
the functionals would then agree on the basis, so either would take
value one on both other marks and on the $k-1$ remaining basis
marks. Along any sequence of distinct other marks, therefore,
$|r_i(w)|$ tends to infinity for every $i$.

Evaluating these functionals at $w$, we get
\[
 m_i(r_i(w)-1)=1-\sum_j m_j=:b,\qquad
 b\left(1+\sum_i\frac{1}{r_i(w)-1}\right)=1 .
\]
Thus $b$ tends to one, and all $m_i$ tend to zero. This contradicts
discreteness of the free integral lattice, as all the marks are
nonzero. Sharpness in both statements follows from
Theorem~\ref{a:faces} applied to all subsets of size at most $k$.
\end{proof}

\subsection{Graph and higher compatibility}

\begin{corollary}[Individually retractable spheres]\label{a:graph}
Every c.e.\ simple graph on $\N$ occurs as the graph of pairs of
marks admitting simultaneous degree one, on a six-manifold on
which every single marked sphere is a retract. The classes are
quadratic in the vertex label. One fixed such example contains
each c.e.\ simple graph as an induced subgraph on a computable
set of labels. The pair test is c.e.-complete on this example and
no three distinct labels admit simultaneous degree one.
\end{corollary}

\begin{proof}
Use all singletons and the prescribed edges in
Theorem~\ref{a:faces} with $k=2$. For the universal version encode
vertices by pairs $(e,t)$ using a computable bijection with $\N$.
Use every singleton and include an edge inside block $e$ if the
$e$th program prints its pair of distinct labels in either order.
Put no edges between blocks. A program printing the edge $\{0,1\}$
only upon halting of a given computation gives the reduction.
\end{proof}

In the universal graph the classes are quadratic in the encoded
label. One may choose the encoding $2^e(2t+1)-1$, which is affine
in $t$ on each block, so each induced family still has polynomial
degree at most two. The same encoding works for general $k$.
In block $e$ put the downward closure of all the sets of size at
most $k$ printed by the $e$th program. Discard malformed outputs.
Adjoin the empty set, and allow no nonempty face crossing blocks.
One application of Theorem~\ref{a:faces} now realizes every c.e.\
complex with that bound on face size as an induced family on the
same manifold, with polynomial dependence of degree $k$ on the
parameter within each block. The lattice assertion about consecutive
labels concerns the original global indexing.

\begin{corollary}[Joint extension beyond any fixed number of tests]
\label{a:higher}
For each $k\ge2$ there is one fixed family as above on which
arbitrary prescribed degree-one maps extend simultaneously on
every list of fewer than $k$ distinct spheres. On lists of size
$k$ this is a c.e.-complete decision problem. Every list of size
$k$ passes all the following tests.
\begin{enumerate}
\item Simultaneous extension after any common degree other than
$1,-1$ is prescribed.
\item Simultaneous extension of the degree-one maps after any
proper localization of the target.
\item Simultaneous extension after composing the degree-one maps
with a common map representing a class of finite-order Whitehead
square.
\item A single map on the suspended manifold restricting to
degree one on the suspensions of all the marks.
\end{enumerate}
\end{corollary}

\begin{proof}
Include all subsets of size less than $k$ and, for each $n$ in a
fixed c.e.-complete set, the block of $k$ consecutive labels starting
at $kn$. Take no other faces. Assertion (1) is part of
Theorem~\ref{a:faces}. For (2) use the common solution for an
inverted prime divided by that prime. For (3), if the order is
$N$, take the solution with $s=1+N$, $a=0$ and all circuit
coordinates zero. Change $s$ to one. Every degree is now one and
every equation still holds modulo $N$. Apply
Lemma~\ref{a:subs} with a single input class, computing on each
mark by \eqref{a:facefunctional}. The resulting restrictions admit
the required homotopies on any finite disjoint representatives.
For (4) use the difference on suspensions of the two common maps
of degrees three and two. These degree statements refer to
suspensions of individual based representatives in the common
ambient suspension.
\end{proof}

For example, at $k=3$ the common degree-one problem can be
undecidable for triples even though the pair graph is complete.
The witness to a positive triple need not be any of the maps
chosen for its pairs. The full degree sequences impose a further
constraint on possible witnesses. If a common map has degree one
on $k$ marks, its degree on every remaining mark is given by
\eqref{a:fullsequence}, since the unit level set is then determined.
In particular there are no free degree choices left on the other
labels, even though the same manifold admits a uniform map of
every fixed nonunit degree.

\section{Framed four-manifolds as common geometric duals}\label{g:dualsec}

The integers read off by a map to $S^2$ are signed intersection
numbers with a regular fiber. The reverse question is more
restrictive if the fiber must have a specified smooth type, connected
complement with trivial fundamental group, and no cancelling pairs
of intersections with the marks. We give a way to impose all three
conditions at once. The essential extra datum is one more sphere
on which the map has degree one.

\begin{theorem}[Simultaneous geometric realization]\label{g:dual}
Let $M$ be a closed simply connected smooth stably parallelizable
six-manifold. In $M$ fix an ordered disjoint family
$B,A_1,\ldots,A_l$ of smoothly embedded oriented two-spheres.
For $h\in\Z^l$ the following are equivalent.
\begin{enumerate}
\item $(1,h)\in\mathcal D_M(B,A_1,\ldots,A_l)$, using the homology
classes of the spheres.
\item There is a closed normally framed smooth four-dimensional
submanifold transverse to the list, of signed intersection numbers
$(1,h)$ in that order.
\item For every sufficiently large $g$ there is such a submanifold
$F$ diffeomorphic to $\#_g(S^2\times S^2)$, with
$\pi_1(M\setminus F)=0$. It meets $B$ in one positive point and
each $A_i$ in precisely $|h_i|$ points.
\end{enumerate}
The orientation of the normal framing and the ambient orientation
determine the orientation of $F$. In the second assertion the
submanifold need not be connected. The threshold in the last
assertion may depend on the entire input.
\end{theorem}

\subsection{Prescribing intersections before surgery}

Collapse a framed tube of a submanifold as in the second assertion to
$D^2/\partial D^2=S^2$, sending the rest of $M$ to the basepoint.
On transverse spheres this Pontryagin construction \cite{g:mil} has
degrees given by the signed intersection numbers. Indeed the center
value has a local degree equal to the sign of the normal projection at
each intersection. This proves the second assertion implies the first.
The third implies the second immediately.

Assume the first assertion. Choose a map realizing the degree tuple.
For every nonzero prescribed degree $d$ take the power map of
degree $|d|$ in the projective line coordinate, conjugating for
negative $d$. For degree zero take a constant map. A common point
$y$ away from the two possible branch values and the constant images
is regular and has exactly the desired numbers of preimages. Arrange
these restrictions by Lemma~\ref{g:restriction}. The map may be taken
equal to the chosen restrictions composed with tube projections on
smaller tubular neighborhoods. Indeed one can precompose with a
self-map of $M$ collapsing the inner normal disks radially to their
centers and agreeing with the identity near the outside of the
tubes. Use relative smooth approximation and transversality to $y$,
fixed on still smaller neighborhoods. The regular inverse image
$F$ is closed and inherits an ordered normal frame from $T_yS^2$.
All marked intersections have the prescribed signs and counts.

\subsection{Framed modifications in the complement of the marks}

Here are details of the two embedded surgeries on $F$ we use. They
also explain why the exterior condition can be retained. Choose a
metric making the normal frame orthonormal and giving product
coordinates near the attaching loci. Write the normal vectors as
$n_1,n_2$. We use disks $D^k$ for $k=1,2$, with boundary embedded in
$F$ off all marked intersections. Require the disks to miss the
marked spheres, to meet $F$ only on their boundaries, and to start
with a collar in the $n_1$ direction. We will construct these disks
as needed.

For either value of $k$, extend $n_2$ to a unit normal of $D^k$. The
normal bundle is trivial over the disk and the extension is possible
since $\pi_{k-1}(S^{5-k})=0$, using path connectedness for $k=1$.
The section can be kept constant in the collar coordinates there.
The perpendicular $(5-k)$-plane bundle inside the normal bundle of
the disk restricts on the boundary to the normal of $\partial D^k$
in $F$. Trivialize it over the disk, taking a product trivialization
near the boundary. This determines the framing for surgery on the
attaching sphere in $F$. Tubular neighborhoods, chosen relative to
the collar, thicken the disk in these directions to a five-dimensional
handle
\[
             D^k\times D^{5-k}
             \quad\text{with attaching face}\quad
             S^{k-1}\times D^{5-k}\subset F .
\]
Taking the thickness small makes the handle disjoint from the
marked spheres and its interior disjoint from $F$, first in the
product collar and then on the remaining compact set. The extended
second normal provides a normal of this handle, using tubular
coordinates for the disk.

Replace the attaching face by $D^k\times S^{4-k}$ and round the
corner. The normal frame extends over the replacement. In the
two-dimensional cross section of the corner use $t$ for distance
into the collar along $n_1$ and $r$ for radius in the thickening
directions. Before rounding, the retained sheet has $t=0$,
$r\ge\epsilon$, and the new sheet has $r=\epsilon$, $t\ge0$.
Along a rounded quadrant the normal pointing into increasing $t$
on the old sheet rotates to the increasing radial normal on the
new sheet. The second normal stays transverse to this entire picture.
This gives a frame agreeing with the old one away from the
modification. For an arc the two ends use inward collars separately,
so no prior matching of tangent frames at the ends is required.

For $k=1$ choose a smooth embedded arc between distinct components of
$F$, with the specified small end collars. Its interior can be kept
off $F$ and the marks by general position, using $1+4<6$. The
modification joins the two components. Repeat until $F$ is connected.
Its complement is path connected by the same dimension inequality.
Every based loop in the complement bounds a disk in $M$. Make that
disk transverse to $F$ relative to its boundary and remove small
open disks about the intersections. This expresses the loop in the
complement group as a product of conjugates of meridians and their
inverses. Since $F$ is connected, the meridians are conjugate up to
orientation. The punctured sphere $B$, with one little open disk
about its unique intersection removed, provides a nullhomotopy of a
meridian. Its boundary is homotopic in the punctured normal tube to
a normal circle by transversality at that intersection. Hence
$\pi_1(M\setminus F)=0$. The proof remains valid after any
modification keeping $F$ connected and its intersection with $B$
unchanged.

For $k=2$ represent a generator of $\pi_1(F)$ up to conjugation by
an embedded circle avoiding all marked points. Push it off normally
in direction $n_1$. Since the complement is simply connected, this
push-off bounds a disk in the complement. Adjoin the push-off
annulus to give the required collar. More explicitly, take the
annulus through a slightly larger push-off radius, fill the outer
circle in the open complement, and smooth the resulting disk map
relative to a smaller initial collar. One may make its interior
disjoint from the fixed collar away from their common seam, remove
all self-intersections, and avoid the marked spheres by relative
general position, since $2+2<6$. During this perturbation one retains
disjointness from $F$ off the collar by compactness there and the
product description near the boundary. This produces the required
embedded two-disk. The handle just described replaces
$S^1\times D^3$ by $D^2\times S^2$.

Deleting the attaching circle from $F$ does not change its fundamental
group. Paths and two-dimensional homotopies can be made disjoint from
a circle in a four-manifold. The deleted-circle complement retracts
onto the complement of the open attaching tube. Van Kampen then shows
that the replacement kills exactly the normal closure of this
generator. The manifold remains connected and the meridian argument
still applies. A compact smooth manifold has finitely generated
fundamental group. Taking successively the images of its generators
under these quotient maps therefore results in a simply connected
$F$ with simply connected exterior.

\subsection{Prescribing the stable smooth type}

The tangent bundle of $F$ is stably trivial since its normal bundle
is framed and $M$ is stably parallelizable. In particular $F$ is
spin and its signature is zero. Its integral intersection form is
even by the Wu formula and unimodular by simple connectivity and
duality. If the rank is positive, the signature gives equal positive
and negative indices. Classification of indefinite unimodular forms
now identifies its form with the orthogonal sum of $b_2(F)/2$
hyperbolic planes. For rank zero use the empty sum.

By Wall's stable diffeomorphism result \cite{g:wall4}, smooth closed
simply connected four-manifolds with isometric intersection forms
are diffeomorphic after sufficiently many stabilizations by
$S^2\times S^2$. The comparison manifold here is the connected sum
of $b_2(F)/2$ standard products, taking $S^4$ in rank zero. For
clarity, this application uses both the passage from an isometry to
an $h$-cobordism and the passage from an $h$-cobordism to a stable
diffeomorphism. It only specifies the stabilized smooth type.

Each stabilization is available inside $M$. In a ball off $F$ and
all the marks place the product of two small round two-spheres
in $\R^3\times\R^3$ with radial normal frames. Join it to $F$ by
the arc construction. This is the ordinary smooth connected sum,
using small disk charts at the attaching points and a product tube.
The framing, marked intersections and trivial complement group
survive. After enough repetitions the asserted diffeomorphism type
is reached, and further repetitions give all larger $g$. This
completes the proof of Theorem~\ref{g:dual}.

\subsection{A fixed common dual problem}

One consequence of Theorem~\ref{g:dual} is immediate from
Theorem~\ref{a:normalized}. Normalized degree tuples there can be
read as the integral intersection tuples of connected framed
representatives of stabilized standard type with simply connected
exteriors. Thus one may prescribe computably enumerable sets using
only the geometric intersection problem. We next keep the specific
manifold and marks of Theorem~\ref{a:single}, without adding any
variable. We construct one additional sphere that works
simultaneously for every possible degree on every mark.

\begin{corollary}\label{g:common}
In the construction of Theorem~\ref{a:single} there is a fixed
oriented embedded two-sphere $B$. For each marked sphere $A_{e,t}$
choose a representative disjoint from $B$. Consider framed smooth
$F$ as in the third assertion of Theorem~\ref{g:dual}, allowing
arbitrary $g\ge1$, with one positive point on $B$. The attainable
signed intersections with $A_{e,t}$ are all integers if $t\in W_e$,
and all integers except $1,-1$ otherwise. Every attainable value
$h$ occurs with precisely $|h|$ geometric intersections. The least
strictly positive geometric count is respectively one and two.
\end{corollary}

\begin{proof}
Use the coordinates of \eqref{a:singleeq}. Take for $B$ the homology
class with evaluation
\[
                         \beta=-d+u_1+w_1 .
\]
Hurewicz and general position give a smooth embedded representative
and allow the varying sphere to avoid it. The coefficients in the
$r,d$ columns of the two functionals $\lambda_{e,t},\beta$ give a
unimodular minor. Thus the two classes always span a primitive
rank-two summand. We check that every allowed degree $h$ on the
varying mark is possible with $\beta=1$. This extra requirement
cannot be obtained merely by changing orientation when $h$ changes
sign.

For $h=0$ take all coordinates zero except $d=-1$. If $t\in W_e$,
use the circuit solution at $a=1$ from Theorem~\ref{a:single} with
output $v=0$. Take $d=-1$, $u=w=0$ for degree one. For degree minus
one negate the circuit coordinates including $a,b,c,r,\ell$ and
retain $d=-1$. Take $u_2=1$ and the other square coordinates zero.
Now $ad=1=2-1$ and $\beta=1$.

For $|h|\ge2$ scale the circuit evaluated at arbitrary witnesses by
$h$ as in that theorem, so $a=h$, and put $d=0$. We must solve
\[
                 2\|u\|^2+3\|w\|^2=h^2,\qquad u_1+w_1=1 .
\]
The following choices leave a sum of three squares for
$u_2,u_3,u_4$. Recall that a positive integer is such a sum exactly
when it is not of the form $4^a(8b+7)$, $a,b\ge0$
\cite[Theorem~5.1]{g:fan}.
\begin{itemize}
\item If $h=2k$ with $k$ odd, take $u_1=1$, $w=0$.
The required sum is $2k^2-1\equiv1\bmod 8$.
\item If $h=2k$ with $k$ even, take $u_1=0$, $w=(1,1,0,0)$.
The sum is $2k^2-3\equiv5\bmod 8$, positive since $|k|\ge2$.
\item If $h$ is odd, take $u_1=0$ and put $s=(h^2-3)/2$.
The residues of $h^2$ modulo $16$ show that $s$ is $3$ or $7$
modulo eight. In the first case take $w=(1,0,0,0)$ with sum $s$.
In the second take $w=(1,2,0,0)$ with sum $s-6\equiv1\bmod 8$,
positive since $s\ge7$.
\end{itemize}
Each case gives $\beta=1$. Theorem~\ref{g:real} supplies the maps
and Theorem~\ref{g:dual} realizes the intersections. Conversely a
framed witness gives a map by collapse, so every forbidden value
remains forbidden. A transverse geometric count of one forces the
signed count to be $1$ or $-1$, while two positive points are always
possible. This proves the assertion about the minimum, even if one
drops the type and complement conditions but keeps the normal
framing.
\end{proof}

In particular, for input $(e,t)$ the existence of a common positive
geometric dual in this class is computably enumerable complete.
The assertion is about the given effective family. No algorithm to
recognize a diffeomorphism type from an arbitrary triangulated
four-manifold is needed for the upper bound.

\typesection{III}{Finiteness, complexity and geometric bounds}
\section{Finite searches and the size of a realizing map}\label{r:bounds}

The cutoffs above concern unrestricted maps. How much geometry must one allow to witness a positive answer? We give two finite searches. One uses integral cohomology and the other a metric on the domain. On the manifolds of Theorem~\ref{g:real} we can compare them in both directions.

\subsection{Height and area}

Give a connected finite simplicial complex $K$ its piecewise Euclidean length metric, with standard simplices. Use the unit sphere in $\R^3$ as target. We use Euclidean distance in the target for Lipschitz constants. Spherical distance gives the same constant on a length space, by taking lengths of paths. Let $b_1,\ldots,b_m$ be homology classes represented by integral two-cycles, and $d_1,\ldots,d_m$ prescribed integers. The constraints on $f:K\to S^2$ are
\[
       \langle f^*\omega,b_j\rangle=d_j,\qquad 1\le j\le m,
\]
where $\omega$ evaluates to $1$ on the oriented fundamental class. The cycles may be dependent. For disjoint sphere representatives this is extension up to homotopy on the representatives. Homotopy extension gives the same existence problem for prescribed maps, without giving a cost estimate for replacing the homotopy by equality.

Choose cycles $D_i$ representing a basis modulo torsion and set
\[
 H(f)=\max_i |\langle f^*\omega,D_i\rangle|,\qquad
 L(f)=\operatorname{Lip}(f).
\]
The empty maximum is zero. Write $H_*,L_*$ for the two infima over all maps with the prescribed evaluations. An empty infimum is $+\infty$. Simplicial approximation preserves homotopy classes, so a finite $H_*$ is attained by a Lipschitz map. A finite $L_*$ is attained by compactness and the fact that uniformly close sphere maps are homotopic.

\begin{lemma}\label{r:areabound}
A computable positive constant $C_K$, depending on the cycles and metric, satisfies $H(f)\le C_K L(f)^2$ for every Lipschitz $f$.
\end{lemma}
\begin{proof}
Represent each $D_i$ by a simplicial chain. Subdivide each triangle into $n^2$ similar triangles, interpolate $f$ linearly at their vertices and normalize. When $n$ is large compared with $L(f)$, the unnormalized images have norm at least $1/2$. The derivative on each small triangle is bounded by a fixed computable shape constant times $L(f)$ by expressing a unit tangent vector in the basis of the two edge vectors. Normalization costs a factor at most two. This map on the two-skeleton is uniformly close to $f$ and hence has the same evaluations. Integrating normalized area for the piecewise smooth representative computes the evaluations by the degree formula. Each triangle contributes at most its area times the squared derivative bound divided by $4\pi$. Sum with the absolute chain coefficients and take the largest bound over the cycles. On a coordinate simplex the matrix of two edges of a small triangle has least singular value $1/n$, while the image differences have operator norm at most $2L(f)/n$. The derivative bound after normalization is $4L(f)$. The original area is $\sqrt{3}/2$, so one may take $C_K=1+2\sum_i\|D_i\|_1$, using absolute coefficient sums. This includes free rank zero.
\end{proof}

For the realization of $Q_1,\ldots,Q_r$ in Theorem~\ref{g:real} take the basis dual to the displayed cohomology basis. Suppose the constraints involve only the first block. With $B$ their matrix we have the exact formula
\begin{equation}\label{r:height}
 H_*=\min\{\|x\|_\infty:x\in\Z^n,\ Q(x)=0,\ Bx=d\}.
\end{equation}
Every spherical class projects to a solution and every solution occurs with zero complementary coordinates. Thus $H_*\le H$ is decidable by a finite search even at $H=0$. The minima can be tabulated simultaneously for all right sides reached in a box.

\begin{proposition}\label{r:comparison}
For each fixed triangulated realization with specified cycles there is a total computable nondecreasing function $U:\N\to\N$ such that on all positive instances
\[
          (H_*/C_K)^{1/2}\le L_*\le U(H_*).
\]
The same $U$ serves all integral matrices $B$ and right sides $d$ on the first block.
\end{proposition}
\begin{proof}
For a given $H$, enumerate the solutions of $Q=0$ of height at most $H$ before imposing $B$. For each search for a simplicial map from iterated subdivisions to a fixed triangulated polyhedral sphere realizing the specified first block and zero second block. Compute evaluations by simplicial homology using subdivision chains. Use radial projection of the boundary of a regular octahedron to identify the target with $S^2$. Theorem~\ref{g:real} and simplicial approximation guarantee termination. On each simplex bound the operator norm of the affine map and multiply by a bound for radial projection on an octahedron face. Passing to path lengths proves the global bound. Round up and take the maximum over solutions and box sizes through $H$. Lemma~\ref{r:areabound} gives the other inequality.
\end{proof}

There is no total computable bound on $H_*$ as a function of the input on positive instances of the family of Theorem~\ref{a:single}. Otherwise~\eqref{r:height} would decide a complete set. The area estimate rules out a computable bound for $L_*$ on the same positive instances. This statement permits the cost of the test for any given height to be arbitrarily high.

\subsection{A metric decision procedure with a gap}

\begin{theorem}\label{r:gap}
For the finite metric complexes and integral evaluations above, given positive rationals $A<B$, a terminating procedure either supplies a map of Lipschitz constant less than $B$ with the prescribed evaluations or proves that none of constant at most $A$ exists. In the overlap either conclusion is permitted. The procedure is uniform in the finite input.
\end{theorem}

We prove the approximation step separately. Direct linear interpolation can cost a factor depending on simplex shape even on arbitrarily fine regular subdivisions. To accommodate a narrow gap, we first arrange compatibility of smooth approximations on faces.

\begin{lemma}\label{r:smooth}
Every $L$-Lipschitz map from a finite standard simplicial complex to $S^2$ is uniformly approximable, for every $\epsilon>0$, by normalized rational piecewise polynomial maps of Lipschitz constant less than $L+\epsilon$. The polynomials may be taken on the original simplices.
\end{lemma}
\begin{proof}
Use the coordinate simplex in $\R^v$ for $v$ vertices. A constant map is immediate. For $L>0$ and small $\eta>0$ first precompose with maps whose product of length expansion factors is at most $1+\eta$. We arrange that about each point of every open face the new map factors locally through orthogonal projection onto the span of that face. Here and below spans of faces for projections are affine.

Start at the vertices. In each incident simplex replace the radius $r$ about the vertex by a piecewise linear function which is zero for $r\le\delta$, equals $r$ for $r\ge R$ and is linear between these values. Use disjoint neighborhoods and take $\delta/R$ small. Radial expansion is at most $R/(R-\delta)$ and tangential lengths shrink.

Treat the remaining faces in increasing dimension. On a face $\sigma$, away from its boundary, write $x=u+v'$ with $u$ the projection onto the span of $\sigma$ and $v'$ normal. In each incident simplex, over a compact interior region of $\sigma$, apply the same radial change to $v'$, interpolating with the identity by a cutoff $\chi(u)$ between zero and one supported in that region. The derivative bound is
\[
             R/(R-\delta)+\delta\operatorname{Lip}(\chi).
\]
Indeed the two diagonal blocks have norms at most the first term, and the cross term is bounded by the maximum displacement times the Lipschitz constant of the cutoff. The construction stays in each simplex by convexity and agrees on common faces. Take $R$ small enough that tubes over the compact regions for distinct faces of this dimension are disjoint and miss all nonincident simplices.

Choose $\chi=1$ except in a thin collar of the boundary. In this collar the preceding map already factors locally through projection to a proper subface. Indeed cover the compact boundary by finitely many such neighborhoods, with smaller neighborhoods still covering it. Take them inside the open stars of the subfaces in use. The collar lies in the smaller neighborhoods and $R$ can be chosen below their buffer to the larger ones. The new displacement is perpendicular to $\sigma$, so the projection to that subface is unchanged. In particular near a point of $\sigma$ in the collar the new map factors through projection to $\sigma$ as well. Every modification has support away from the preceding skeleton. Precompose the existing map by the modification at each step. Finitely many stages suffice, and the product of expansion factors can be made smaller than $1+\eta$, with arbitrarily small total displacement.

Write $g$ for the result. On the plane of each simplex extend $g$ by nearest point projection to the simplex, a contraction in the weak sense. Smooth by convolution with the marginal on that plane's direction space of a single smooth radial probability density supported on a small ball in $\R^v$. Near a point of an open face $\tau$, nearest point projection in an incident simplex preserves the component along the directions of $\tau$: only facets containing $\tau$ can be active in a sufficiently small neighborhood. Thus the extension there is simply $g$ applied to projection to $\tau$. The marginals on the directions of $\tau$ agree. By compactness of each common face and finiteness of the complex one small radius makes the smoothings agree on all faces. The resulting Euclidean maps approximate $g$ uniformly, with derivative bound $(1+\eta)L$.

To approximate these smooth restrictions $g'$ by compatible polynomials use the Bernstein formula
\[
 P_n g'(x)=\mathbb E g'\left(n^{-1}\sum_{r=1}^n X_r\right),
 \qquad \Pr(X_r=e_i)=x_i,
\]
with independent vertex samples. On a face only its own vertices occur. Variance gives uniform convergence. In direction $e_i-e_j$ the derivative is the average of
\[
 n\big(g'((S+e_i)/n)-g'((S+e_j)/n)\big)
\]
where $S$ is the sum of $n-1$ independent samples. Integrate the derivative along that segment and use uniform continuity and the variance estimate to obtain uniform derivative convergence on the closed simplex. A finite basis of directions suffices. Perturb the grid values to rational triples consistently on all faces. For fixed $n$ the change in the polynomial and its first derivatives can be made arbitrarily small. Finally normalize. The factor in the derivative estimate is at most the reciprocal of the minimum norm before normalization, arbitrarily close to one. Choosing the losses in the order indicated proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:gap}]
Run two searches in alternation. First enumerate the piecewise polynomials of Lemma~\ref{r:smooth}. Check nonvanishing, face agreement and the strict derivative bound $B$ after normalization on each closed simplex by real quantifier elimination. Strict bounds give a strict global bound by compactness and the length metric. Evaluations are computable: subdivide until each closed vertex star is carried into an open star of the octahedral triangulation, checking containment by real quantifier elimination using radial identification. Uniform continuity gives termination. Choose the corresponding simplicial approximation and compute its evaluations. Output the first successful map. If a map at $A$ exists, the lemma and homotopy of uniformly close maps ensure success.

For the second search use finer rational subdivisions with mesh $\rho\to0$. At their vertices introduce unknown unit vectors, with chordal distances at most $A$ times the Euclidean distances for every pair in a common \emph{original} simplex. Interpolate linearly on the small simplices and normalize. When $A\rho<1/4$ this is well-defined. Impose the evaluations on this interpolant. This is a finite semialgebraic test. Indeed, every point of a small simplex maps within $2A\rho$ of each vertex image. Take $4A\rho$ smaller than a Lebesgue number of the open star cover of the target, obtainable by real quantifier elimination. Use a finite disjunction over choices of containing stars for the closed vertex stars, requiring the homology test on the corresponding simplicial maps. An $A$-Lipschitz map supplies vertex values passing all these tests because its interpolant is uniformly close.

If every test succeeds, choose interpolants along a sequence of meshes tending to zero. On each original simplex
\[
   |f_\rho(x)-f_\rho(y)|\le A|x-y|+6A\rho
\]
by passing to nearby vertices. Diagonal extraction on a countable dense set in each simplex and this estimate give a subsequence converging uniformly on the entire complex. Its limit agrees on faces and has Lipschitz constant at most $A$. Uniform closeness preserves the evaluations. Thus nonexistence at $A$ is eventually certified by an infeasible test, as required.
\end{proof}

On a promised positive instance the search computes $L_*$ to any prescribed additive accuracy. Find an initial upper bound by simplicial enumeration. At the two trisection points of the current interval apply Theorem~\ref{r:gap} and keep the appropriate two thirds. For identically zero evaluations the constant map suffices. The procedure cannot be extended to distinguish infinity from a finite answer on the unrestricted family.

\subsection{Uniform windows on one arithmetic ray}

The area estimate supplies a useful quantitative version of the failure of local tests. Take the first-block marking of Theorem~\ref{a:single} and a bound $A$ on Lipschitz constant. By Lemma~\ref{r:areabound} only finitely many vectors can occur. In the coordinates of that construction a degree-one solution forces $a=1$, $b=e$, $c=t$, and $r=e^2+t^2$. Consequently
\[
               e^2+t^2\le C_K A^2.
\]
At a fixed metric budget even the parameter search is finite. Within the resulting disk, applying Theorem~\ref{r:gap} with common bounds $A<B$ gives two lists. The accepted list has certificates at $B$, and the rejected list has no solutions at $A$. The same statement holds for any finite number of constraints and any finite sample of markings. It is important here that the input is a homology prescription. A rapidly oscillating choice of parametrization of an embedded sphere can have arbitrarily large Lipschitz cost of its own.

There is a second useful computation. If $H$ is prescribed, the complete finite set of successful parameters of height at most $H$ is obtained by testing the vectors in~\eqref{r:height}. The first-block vectors in that box give the complete list of possible common rational first blocks of families of extensions at all prime-local rings, by Proposition~\ref{a:localeq}. This lists common vectors without enumerating the maps. In contrast, a test that allows independent local vectors with no common height or compatibility has no discriminatory power on this family. This accounts for the different roles of finite search and localization.

\section{Counting extensions over the four-complex}\label{r:count}

The projection in Theorem~\ref{g:real} preserves the solutions of the integral equations. Some further information is available before passing to the manifold. Here we distinguish three quantities:
\begin{enumerate}
\item the number of possible tuples on specified spheres,
\item the number of possible full vectors on the two-skeleton,
\item the number of maps up to homotopy relative to the specified spheres.
\end{enumerate}
The second number can be larger than the first by an unbounded factor. For the complexes below the third is a known multiple of the second. We use this distinction to obtain a complexity transition with a small change in which degrees are measured.

\subsection{A uniform relative multiplicity}

Take a wedge $W$ of $n+1$ two-spheres, with inclusions $\iota_i$ indexed from zero. Let $A$ be the initial sphere. For integral homogeneous quadratics $Q_j=\sum_{i\le k}c_{jik}x_ix_k$, $1\le j\le r$, attach four-cells along
\[
         2\beta_j,\qquad
         \beta_j=\sum_{i\le k}c_{jik}[\iota_i,\iota_k].
\]
Denote this complex by $X(2Q)$. Doubling means precomposition by a fixed based degree-two map of the attaching sphere. A map to $S^2$ is fixed to be the identity on $A$. Thus $x_0=1$. Additional sphere maps on other wedge summands may be fixed as well, respecting the common basepoint. All restrictions discussed in this section are based at that point.

\begin{proposition}\label{r:factor}
For every full degree vector satisfying the prescriptions there are exactly $2^r$ homotopy classes of extensions relative to the prescribed wedge if $Q_j(x)=0$ for all $j$, and none otherwise.
\end{proposition}
\begin{proof}
The attaching obstructions are $2Q_j(x)[\iota,\iota]$ for the identity class $\iota$ on $S^2$. The Whitehead square has infinite order, so the only issue is to count choices of nullhomotopies. We use the classical computation $\pi_4(S^2)=\Z/2$ (the Hopf fibration identifies it with $\pi_4(S^3)$, see \cite{g:hat}).

Write $B$ for the space of maps on the wedge with the given degrees and exactly the required restrictions. It is a product of components of based mapping spaces and is path connected. When $Q(x)=0$ the map
\[
 B\longrightarrow C=\prod_{j=1}^r\operatorname{Map}_*(S^3,S^2)_0
\]
given by composition with the attaching maps takes values in the null components. An extension is a point of $B$ with a path from its image to the constant maps in $C$. This model uses reduced cones: in ordinary cones collapse the radial segments at the basepoints. This operation is a homotopy equivalence relative to the wedge. Indeed the union of those segments and the wedge retracts onto the wedge by contracting a finite tree, and this deformation extends by the cofibration property, keeping the tree within itself. At the endpoint the deformation factors through the quotient. Passing the deformation to the quotient gives the other homotopy.

Choose one $b\in B$ and one path from its image to the constant maps. Every component of the extension space then has a representative obtained by appending a loop in $C$ to this path, since paths in $B$ allow transport to $b$. Two loops give the same component precisely when their difference lies in the transported image of $\pi_1(B,b)$. This follows by tracing the boundary of a square of paths in a homotopy of extensions, and conversely filling the square when the boundary is null. Here $\pi_1 C=(\Z/2)^r$.

Composition with the unscaled $\beta_j$ already takes values in $C$. It is followed by precomposition with degree two on every $S^3$. At the constant maps the latter induces multiplication by two on $\pi_4(S^2)$ by adjunction, since suspension preserves the degree. At any other basepoint in those components it has zero effect on fundamental groups as well, by transport along paths. Hence the image to be divided out is zero. This proves the formula even when the prescribed wedge is all of $W$.
\end{proof}

On passing to the associated six-manifold the count of possible first blocks is still exact. Counting homotopy classes of maps on that manifold by the same factor would require controlling changes under precomposition and additional extensions. We make no such identification.

\subsection{An intrinsic distinction between finite and bounded}

Suppose a polynomial $P(t,w)$ represents an undecidable set of nonnegative $t$, with $w$ a tuple of nonnegative integers, and has only finitely many such witnesses for each $t$. This is an explicit extra hypothesis. The stronger single-fold representation in \cite{r:singlefold} would suffice. Ordinary Diophantine representation alone does not give this finiteness.

For each $i$ enforce
\[
             \sum_{\nu=1}^4 w_{i\nu}^2=2w_i+1 .
\]
These equations force $w_i\ge0$. By Jacobi's formula \cite{r:jacobi}, the number of ordered, signed choices is $8\sigma_1(2w_i+1)$, where $\sigma_1$ sums the positive divisors. Use fresh variables at the outputs of an acyclic arithmetic circuit, with one equation per gate, and homogenize with $x_0$. Retain a degree coordinate $s$ and evaluate $P(s,w)$. Prescribe $x_0=1$ and $s=t$ on two fixed summands. The full degree count is
\begin{equation}\label{r:sum}
     F(t)=\sum_{\substack{w\in\N^m\\P(t,w)=0}}
             \prod_i 8\sigma_1(2w_i+1).
\end{equation}
Each circuit has a unique internal evaluation and all the listed choices are independent. Every $w_i$ in every witness is bounded by $F(t)$ since a positive integer divides itself. Thus $F$ has finite values but no computable upper bound: a bound would give a finite box deciding membership. The same holds for the relative count $2^rF(t)$. Both assertions refer to a single complex. On its single associated six-manifold the first-block count is $F(t)$. The empty count is allowed in each statement.

We now arrange solutions at all proper localizations while preserving the integral count $F(t)$ of full degree vectors. The relative homotopy count becomes $2^{r'}F(t)$ for the new cell count $r'$ after introducing and quadratizing the extra equations. Introduce the polynomial $q(z)=(2z-1)(3z-1)$, impose $zq(z)=0$, and multiply every original terminal residual, including those imposing nonnegativity, by $q(z)$ before imposing its vanishing. Keep $s$ as a prescribed input and all gate computations as exact equalities. Over $\Z$ the new variable must be zero and the original residuals must vanish. Over $\Z[1/2]$ or $\Z[1/3]$ take $z=1/2$ or $1/3$, respectively. These two sections give solutions over every prime-local ring $\Z_{(p)}$ and, by the Chinese remainder theorem, modulo every integer. For a general proper localization inverting neither 2 nor 3 these two particular sections need not suffice. To obtain the assertion for \emph{all} proper localizations use the following replacement:
\[
       z^2=2\sum_{i=1}^4 u_i^2+3\sum_{i=1}^4 v_i^2,
       \qquad z(z-1)=0 .
\]
Multiply the residuals by $1-z$. Integrally $z=1$ is impossible and $z=0$ forces all eight coordinates zero. When a prime $p$ is inverted, write $p^2=2U+3V$ with $U,V$ nonnegative, represent them by four squares each, divide the eight entries by $p$ and set $z=1$. Again $F(t)$ is unchanged. This distinction between the two auxiliary systems matters because $\Z[1/5]$, for example, contains neither $1/2$ nor $1/3$.

\begin{corollary}\label{r:finite}
Under the stated finite-fold hypothesis for a computably enumerable complete set there is a fixed complex and a fixed associated closed six-manifold on which the full wedge counts and the projected manifold counts are finite, have no computable upper bound and have computably enumerable complete nonvanishing sets. Every instance admits prime-local extensions and extensions at every proper localization.
\end{corollary}

The localization assertion follows by taking the indicated degrees on the wedge in the localized sphere and composing the resulting map with the map from the manifold used in Theorem~\ref{g:real}. The same integral input $s=t$ works throughout. This argument uses two prescribed degrees. Theorem~\ref{r:fullfib} controls the extra representations and gives a single moving mark on the closed manifold.

\section{A transition obtained by shifting the marks}\label{r:marks}

Call an integer \emph{3-full} if it is nonzero and every prime dividing its absolute value occurs with exponent at least three. This includes both signs and the two units. In this section an admissible degree means a 3-full integer. The variable data consist of explicitly listed spheres, equations with signed binary coefficients, and signed binary shifts. The distinguished sphere still has degree one.

For a first-block variable $x_i$, evaluate the same map on a representative of the class dual to $x_i$ and on that class minus $h_i$ times the class dual to $x_0$. The two degrees are
\[
                            x_i,\quad x_i-h_i.
\]
On the wedge these tests use maps from a sphere given by pinching and degrees. On the six-manifold use embedded representatives. Even with $h_i$ large each class is primitive, and every finite set of representatives can be made disjoint. We measure binary length in the presentation by equations and marks. We do not assert any polynomial size bound for a triangulated surgery diagram.

\subsection{One test on every coordinate}

\begin{theorem}\label{r:one}
Deciding whether all the $x_i$, $1\le i\le n$, can be admissible at once is computably enumerable complete, for the doubled four-complex and for the projected problem on the associated six-manifold. This assertion is unconditional.
\end{theorem}
\begin{proof}
Every integer $u$ is the sum of exactly 81 nonzero signed cubes. Write $u=6q+s$ with $0\le s<6$ and use
\[
       6q=(q+1)^3+(q-1)^3+2(-q)^3.
\]
Append $s$ unit cubes and $5-s$ zeros, for nine entries altogether. Replace a nonzero cube by itself and four cancelling pairs of unit cubes. Replace each zero by eight ones and $(-2)^3$. This gives the required 81 entries, all admissible.

Start with an arbitrary integer polynomial equation, reduce to simultaneous quadratics by recording arithmetic gates, and replace each variable, including each gate output, by a sum of 81 fresh variables. Expand after substitution. The degree is at most two. Each integer solution lifts to an admissible solution by the identity above, and summing the blocks gives the converse. Homogenize by $x_0$, invoke Theorem~\ref{g:real} or Proposition~\ref{r:factor}, and use Diophantine representation. Enumerating degrees and testing their factorizations gives the upper bound.
\end{proof}

\subsection{Two tests and effective heights}

For one of the upper bounds we state exactly the input from the December preprints. Denote by $(\mathrm{A})$ the following effective special case of the $abc$ estimate \cite[Theorem~A]{r:abc}. There is a specified computable integer $T\ge 1$ such that for positive coprime $a+b=c$,
\[
        c\le\max\{T,\operatorname{rad}(abc)^{12/11}\}.
\]
Here $\operatorname{rad}$ multiplies distinct prime divisors. Everything using $(\mathrm{A})$ is conditional on this estimate. The finiteness argument uses only this single exponent. No numerical feasibility of the resulting searches is intended.

\begin{lemma}\label{r:heightabc}
Under $(\mathrm{A})$, for $h\ne0$ and both $x,x-h$ admissible,
\[
        \max(|x|,|x-h|)\le R(h):=\max\{T|h|, |h|^4\}.
\]
\end{lemma}
\begin{proof}
Set $H=\max(|x|,|x-h|,|h|)$ and $g=\gcd(|x|,|h|)$. After division by $g$ the three absolute values reorder into a coprime positive sum with largest entry $H/g$. Bound the radical of this triple by
\[
    \operatorname{rad}(|x|)\operatorname{rad}(|x-h|)\,|h|/g
         \le H^{2/3}|h|/g.
\]
We used fullness before dividing by $g$. If $H/g>T$, the estimate gives $H\le H^{8/11}|h|^{12/11}g^{-1/11}$. Thus $H^3\le |h|^{12}/g$. The other case gives the first term in $R(h)$.
\end{proof}

\begin{theorem}\label{r:paired}
Under $(\mathrm{A})$, requiring both admissible degrees for every coordinate with nonzero shifts gives an NP-complete decision problem. Counting full degree vectors is $\#\mathrm P$-complete by parsimonious reductions. Counting classes relative to the distinguished sphere on $X(2Q)$ belongs to $\#\mathrm P$ and is hard for it by polynomial-time metric reductions. All three hardness results hold with just one four-cell, all shifts equal to 7 and a single linear equation after $x_0=1$. With multiple cells the hardness reductions produce finite counts unconditionally. The upper bounds on arbitrary inputs use the stated hypothesis.
\end{theorem}

\begin{proof}
By Lemma~\ref{r:heightabc} the bit length of each entry is linear in the bit length of its shift plus an absolute constant. A certificate includes the ordered prime factorizations of both absolute values. Use strictly increasing primes, exponents at least three, exact products, an empty list for the unit, and one convention for signs, field lengths and zero padding. Reject exponents exceeding the bit length of the number before powering, and reject a product as soon as it exceeds the prescribed number. Deterministic polynomial-time primality testing \cite{r:aks} makes verification polynomial. Unique factorization gives one certificate per vector. For the relative count include one additional bit per cell, using Proposition~\ref{r:factor}. The geometric realizations use exactly the same vector test.

For hardness we recall the parsimonious reduction to positive subset sum. Given a Boolean circuit, introduce a variable per gate and impose its truth table by clauses of size at most three, for instance $(\neg u\vee\neg v\vee w),(u\vee\neg w),(v\vee\neg w)$ for the conjunction gate. Impose truth at the output. Gates have a unique extension of the input. A polynomial-time verifier with a fixed number of witness bits gives such circuits by unrolling its time steps. Thus counting assignments here captures all of $\#\mathrm P$.

Give each variable two labelled items for its possible values. Each has digit 1 in its own variable column and records in each clause column the number of literal occurrences made true by that choice. Include two slack items per clause with digits 1 and 2, respectively, in its column alone. Target 1 in every variable column and 4 in every clause column. There are no carries in base ten even if all items are chosen. A satisfied clause has exactly one slack completion and an unsatisfied clause none. This gives positive weights $p_i$ and target $U$, with positions labelled even when weights coincide.

Take all shifts equal to 7. The equations
\[
       (x_i+1)(x_i-8)=0,\qquad
       \sum_i p_i(x_i+1)=9U
\]
achieve the parsimonious reduction: the two degree pairs are $(-1,-8)$ and $(8,1)$. No arithmetic hypothesis was needed. For the one-cell version put $D=\{x:x,x-7\text{ admissible}\}$. Under $(\mathrm{A})$ this is an effectively finite fixed set with at least two members. Let $a<b$ be its two smallest members. Take two degrees per item and impose
\[
     x_i+y_i=a+b,\qquad \sum_i p_i(x_i-a)=(b-a)U.
\]
A sum $a+b$ in $D$ permits only the ordered pairs $(a,b),(b,a)$. The equations are parsimonious. For residuals $E_j=c_j+\sum_l d_{jl}v_l$ let
\[
   B=2+\max_j\left(|c_j|+\max_{v\in D}|v|\sum_l |d_{jl}|\right).
\]
Replace all equations by $\sum_{j=0}^{m-1} B^j E_j=0$. Successive reduction modulo $B$ and division by $B$ recovers each equation, since each absolute residual is less than $B$. The new coefficients have polynomial bit length. Homogenizing with $x_0$ gives just one four-cell. Division by $2^r$ recovers the degree count from the relative count in all these constructions.
\end{proof}

\subsection{Partial families of marks and effective stratification}

Let $A$ be an integral $m$ by $n$ matrix, $b,h\in\Z^m$, with every $h_i\ne0$. Impose the two tests on $(Ax+b)_i$ and $(Ax+b)_i-h_i$. Use the anchor of degree one for the translation. Repeated rows or nonprimitive classes present no issue for evaluation. For $Q_j(t,x)$ allow polynomial dependence on an integer tuple $t$, always retaining degree at most two in $x$.

\begin{proposition}\label{r:strata}
Assume $(\mathrm{A})$. If $A$ has column rank $n$, there is a computable finite set $E$ independent of $t$, and for each $u\in E$ a computable closed algebraic set $V_u$ in the parameter space over $\Q$, such that the permitted vectors at $t$ are exactly
\[
                     \{u\in E:t\in V_u\}.
\]
In one parameter every vector is either persistent or occurs at an effectively listable finite set of parameters. In any number of parameters the same holds if every $V_u$ other than the whole space is zero-dimensional or empty.
\end{proposition}
\begin{proof}
Bound each entry of $Ax+b$ by Lemma~\ref{r:heightabc}. Invert a nonsingular square row submatrix over $\Q$, or enumerate the finite list of right sides and solve by Smith normal form. Retain exactly the integral vectors passing all tests. These form $E$. Put $V_u$ equal to the common zero locus of the $Q_j(T,u)$. Membership is now the original equation test. In one parameter use any nonzero polynomial in that list to bound the possibilities by its integer roots. In higher dimension and dimension-zero fibers, eliminate to a nonzero univariate polynomial for each coordinate and test the resulting finite Cartesian product. Identically zero polynomials throughout give persistence.
\end{proof}

In particular, a change from the persistent set can be detected algebraically even where the new vectors have large representation cost. If $k$ parameters are nonnegative, let $E_\infty$ be the persistent vectors and $E_t$ the actual ones. Keeping all $r$ cells even at specializations where an attaching map vanishes, in the finite-exception case the relative counting series is
\[
 \frac{2^r |E_\infty|}{\prod_{i=1}^k(1-z_i)}
       +2^r\sum_{t:\ E_t\ne E_\infty}
          (|E_t|-|E_\infty|)\,z^t .
\]
The sum is finite and effective. With positive-dimensional exceptional loci it can be infinite. For instance take one degree, shift $7$, and equations $x_1=8$, $x_1(t_1-t_2)=0$. Its vector occurs precisely on the diagonal of a two-parameter plane.

\begin{proposition}\label{r:defect}
Under $(\mathrm{A})$ the paired problem is decidable uniformly for $\dim_\Q\ker A\le2$. There is an absolute, finite kernel dimension at which a fixed system with one varying prescribed degree is already computably enumerable complete, unconditionally.
\end{proposition}
\begin{proof}
Enumerate the candidate values of $Ax+b$ as above. On each surviving affine lattice use an integral particular solution and an integral basis of the kernel. This leaves simultaneous quadratics in at most two variables. For completeness, in two variables factor a nonzero nonconstant equation over $\Q$ and consider its irreducible factors separately. A common linear factor gives a linear Diophantine equation. On a common quadratic factor one solves a single integral quadratic equation by the Grunewald--Segal algorithm used in the low-dimensional case. For a factor failing to divide some other equation the intersection is zero-dimensional or empty: coprime plane polynomials over $\Q$ have no common geometric component, since the product of conjugate common factors would descend. Eliminate and test as before. Constant equations and one variable are immediate. The procedure covers the case of no equations also.

For the second claim take a fixed Diophantine representation of a complete set, with anchored input $t$, quadratize it, and add an independent tested coordinate forced to $8$ with shift $7$. All other coordinates can be left free of tests. This gives a fixed finite kernel dimension. One may add arbitrarily many independent tested coordinates without changing that dimension. This observation gives no sharp numerical cutoff for the free dimension.
\end{proof}

\section{Finite fibers on the closed manifold}\label{r:closedfib}

We now remove two restrictions in the projected counting result. The object to be counted is the full set of homotopy classes of retractions of a closed manifold onto \emph{one} embedded sphere. The algebraic issue is that extra cohomology coordinates could introduce infinitely many classes. The topological one is that passing from cohomology to maps need not have constant multiplicity. We handle the two issues separately. The structural lemmas below do not require any finite-fold hypothesis.

\subsection{Making the integral projection bijective}

Let $F_j(a,x)$ be arbitrary homogeneous integral quadratics with an anchor $a$. For each introduce two new variables $v_j,w_j$, and replace the equation by the pair
\begin{equation}\label{r:repair}
         a v_j-F_j(a,x)=0,\qquad
         2v_j^2+2w_j^2-a w_j=0 .
\end{equation}

\begin{lemma}\label{r:regular}
On the slice $a=1$ the replacement is bijective on integral solutions by projection, and the gradients of the new list are independent there over $\Q$ at every integral solution. In fact the indicated maximal minor has determinant $\pm1$. Every solution of the original system over any commutative ring lifts by taking $v=w=0$.
\end{lemma}
\begin{proof}
For integral $w$, $w(2w-1)$ is nonnegative and vanishes only at zero. Hence the second equation on this slice forces $v_j=w_j=0$, and the first is the required equation. In the columns $(v_j,w_j)$ the corresponding derivative block at such a solution is $\operatorname{diag}(1,-1)$, with all off-block entries zero. The zero lift is immediate.
\end{proof}

Thus the real or rational solution space can acquire new points. What is preserved is the integral set at the specified anchor. Full row rank at those points has a geometric use.

\begin{corollary}\label{r:noaux}
For the manifold realizing the modified equations, spherical classes with $a=1$ correspond bijectively to integral solutions of the original system at $a=1$.
\end{corollary}
\begin{proof}
Let $Q$ denote the list after replacement. A spherical class has square zero. Formula~\eqref{g:gradient} implies $Q=0$ and $J_Q^{\mathsf T}z=0$ for its complementary coordinates $z$. The minor in Lemma~\ref{r:regular} forces $z=0$. Conversely Theorem~\ref{g:real} realizes every solution with this complementary block. Only the necessity in the square calculation is used here, so the conclusion is independent of the marked classification theorem.
\end{proof}

\subsection{The multiplicity within a single cohomology class}

Write $G=\mathrm{SU}(2)=S^3$ and identify $S^2$ with $\mathbb{CP}^1$ with its usual $G$-action. Let $i:A=S^2\hookrightarrow M$ be an oriented sphere, a cofibration in a connected finite complex. Identify $A$ with the target by an orientation preserving parametrization. A retraction in this discussion is a map restricting to that identification, and all homotopies of retractions preserve it. We use based homotopy classes for maps into $G$, with the basepoint on $A$.

\begin{lemma}\label{r:torsor}
Suppose $H^1(M;\Z)=0$. For each spherical class evaluating to one on $A$, the relative homotopy classes of retractions in that class form a torsor for $[M/A,G]_*$. If the suspended inclusion admits a homotopy left inverse, the latter group maps isomorphically to $[M,G]_*$.
\end{lemma}
\begin{proof}
Choose one retraction $f$ in the class, using homotopy extension. For a second $g$ consider the bundle whose fiber at $x$ consists of the elements $h\in G$ such that $h f(x)=g(x)$. This is the circle bundle of isomorphisms between the pullbacks by $f,g$ of the Hopf circle bundle. Indeed over each point $h$ gives an equivariant map of the two Hopf fibers by left multiplication. Conversely any such map is determined by the image of one point, and the resulting left multiplier is independent of its choice. Local trivializations give continuity in both directions. Its first Chern class is the difference of the two pullbacks up to the sign of the Hopf generator, hence zero. There is a global section. On $A$ the identity is a preferred section. The ratio to the chosen one is a circle map on $A$, nullhomotopic since $H^1(A;\Z)=0$. Extend that correction over $M$ by homotopy extension starting with the constant map. Thus $g=h f$ with $h|_A=1$.

Two choices of $h$ for $g$ differ by a section of the stabilizer of $f$. This circle group bundle has a canonical trivialization by the right circle action on each Hopf fiber, independent of the chosen point since the circle is abelian. The difference is a map $(M,A)\to(S^1,1)$. It is relatively nullhomotopic because $H^1(M,A;\Z)=0$ by connectedness of $A,M$ and the hypothesis. The construction respects relative homotopies of $g$: over $M\times I$ the bundle of isomorphisms has a section with prescribed value on $M\times\{0\}\cup A\times I$, by the homotopy lifting property relative to the cofibration, or by the vanishing of the relative obstruction group for this deformation retract. These facts prove freeness and transitivity on components.

For the last assertion use the exact sequence of groups
\[
 [\Sigma M,G]_*\longrightarrow [\Sigma A,G]_*
 \longrightarrow [M/A,G]_*\longrightarrow [M,G]_*
 \longrightarrow [A,G]_* .
\]
The first arrow is surjective by the splitting, and $\pi_2(G)=0$ gives triviality of the last group. The sequence uses reduced suspension, with any chosen based representatives. A splitting produced by pinching suspensions may be taken based.
\end{proof}

\begin{lemma}\label{r:finitegroup}
If $M$ is a manifold of Theorem~\ref{g:real}, then
\[
          1\le \kappa_M:=|[M,S^3]_*|\le 12\cdot 2^{b_2(M)} .
\]
\end{lemma}
\begin{proof}
Use the Postnikov tower through dimension six. Maps from a six-dimensional complex to the sixth stage classify maps to $S^3$ because the homotopy fiber is six-connected, so lifts exist for maps and for homotopies relative to their ends. The third stage gives $H^3(M;\Z)=0$. At a subsequent principal stage with fiber $K(\pi_j,j)$, the number of choices above a fixed class is at most $|H^j(M;\pi_j)|$. Indeed, fix a representative of the lower map, transfer any lift to one over it by homotopy lifting, and compare nullhomotopies of the composite with the next invariant. If a nullhomotopy exists, their classes differ by maps into $K(\pi_j,j)$. Homotopies moving the lower representative may further identify classes. There is no twisting since the target is simply connected. The groups $\pi_4,\pi_5,\pi_6$ of $S^3$ have orders $2,2,12$, respectively \cite{r:homotopy}. By duality and torsion freeness the corresponding cohomology groups have orders $2^{b_2(M)},1,12$. The constant map supplies the lower bound.
\end{proof}

\subsection{A single affine family with finite multiplicity}

\begin{theorem}\label{r:fullfib}
Let $P(t,w)$ be an integral polynomial with $t$ and the components of $w$ nonnegative integers. Define $F(t)$ by~\eqref{r:sum}, allowing infinity. There exist a fixed simply connected closed stably parallelizable six-manifold $M$ with free $H_2$ and $H_3=0$ and an affine family of primitive homology classes $A_t$ such that for any smooth or piecewise linear embedded sphere representatives
\[
\begin{array}{rl}
 \#\{u\in\mathcal S(M):\langle u,A_t\rangle=1\}&=F(t),\\[2pt]
 \#\{\text{retractions onto }A_t\text{ up to relative homotopy}\}
     &=\kappa_M F(t).
\end{array}
\]
For every $t$ the inclusion splits after suspension and there is a degree-one restriction over each proper localization of $\Z$. Every prescribed map on the sphere whose class has torsion Whitehead square extends.
\end{theorem}

\begin{proof}
Use $a$ for the anchor and $s$ for the input. At $a=1$ use the eight-square modification of the representation of $P(s,w)=0$ from Section~\ref{r:count}. Its integral solution count at $s=t$ is $F(t)$, and at every proper localization there is a solution with the same $s=t$. Include a variable $\ell$ and the homogeneous relation $a\ell=s^2$. It contributes exactly one choice at $a=1$. Apply~\eqref{r:repair} to every equation, including this last one. Use Theorem~\ref{g:real} and choose the mark given by the functional
\[
                         (1+3t)a-3s .
\]
Its coefficients are coprime. Suppose a spherical class has degree one. Then $a\equiv1\bmod 3$ and $\gcd(a,s)=1$. The first equation in~\eqref{r:repair} for $a\ell-s^2$ gives $a\mid s^2$ even before $a=1$ is known. Thus $a=\pm1$, and the congruence forces $a=1$. It follows that $s=t$. Conversely that slice always gives degree one. Corollary~\ref{r:noaux} now proves the first count.

For a prime $p$ the solution over $\Z[1/p]$ lifts with all repair variables zero. It has $a=1$ and $s=t$. Realization over this ring gives the local assertion. Equivalently clear denominators by a power of $p$ in the homogeneous system to obtain an actual integral solution of degree $p^k$. Do this at 2 and 3. Their degrees are coprime, so an integral linear combination of the two suspended maps obtained by pinching the suspension has degree one on the suspended mark. This splits the inclusion. Lemmas~\ref{r:torsor} and~\ref{r:finitegroup} prove the second count.

For a class $\alpha$ with $N[\alpha,\alpha]=0$, $N\ge1$, choose a prime $p$ coprime to $N$ and scale the solution of degree $p^k$ by an integer so that its degree is $1\bmod N$. Change the vector by a multiple of $N$ to make the degree exactly one, using primitivity of the mark. Every quadratic is still zero modulo $N$. Formula~\eqref{g:whitehead} gives a map into the target whose restriction represents $\alpha$. Homotopy extension finishes the proof.
\end{proof}

\begin{corollary}\label{r:finitehard}
Assume a finite-fold representation over $\N$ of a computably enumerable complete set, as would follow from \cite{r:singlefold}. On a single closed six-manifold the relative counts for the affine family of Theorem~\ref{r:fullfib} are finite on every input. Their support is computably enumerable complete, and no total computable function bounds them.
\end{corollary}
\begin{proof}
The bounds on the witnesses after~\eqref{r:sum} apply to the first count, and $\kappa_M\ge1$. Hence any computable bound on the second count would decide membership in the complete set by direct substitution in a finite box.
\end{proof}

Theorem~\ref{r:fullfib} also applies to representations with infinite fibers. The coefficient $\kappa_M$ is an invariant of the one ambient manifold. The argument bounds it without assuming that choices in the upper stages of the Postnikov tower are independent.

\section{Canonical representatives on a single manifold}\label{r:canon}

The height in~\eqref{r:height} was a search parameter. It also makes sense to ask whether one can select a representative of a restriction degree efficiently when a representative is \emph{already given}. We use the idea behind the padding argument of \cite[Sections~2.2 and~3.1]{r:canonpaper}. In the present setting the long representatives must be forced by a fixed finite list of homogeneous quadratic equations. A Pell equation provides that control. The argument will also give a bounded version of retraction on one affine family.

Use a fixed integral basis on a manifold of Theorem~\ref{g:real}. All vectors are written in binary with a canonical encoding of signs and delimiters. For two distinguished basis spheres $A,S$, consider the domain
\[
          \mathcal U=\{u\in\mathcal S(M):\langle u,A\rangle=1\}.
\]
The equivalence relation on this domain identifies $u$ and $u'$ when $\langle u,S\rangle=\langle u',S\rangle$. In particular its complete invariant is a single coordinate. A canonical form is an algorithm outputting a member of the input's equivalence class and giving identical outputs on equivalent inputs. There is no requirement to minimize the size of the output.

\begin{theorem}\label{r:canonthm}
There are a fixed closed simply connected stably parallelizable smooth six-manifold $M$ and two disjoint basis spheres $A,S$ with the following properties.
\begin{enumerate}
\item Membership in $\mathcal U$ is decidable in polynomial time. The equivalence relation above has a polynomial-time canonical form if and only if $\mathsf P=\mathsf{NP}$.
\item Let $A_t=(1+3t)A-3S$ for $t\ge0$, writing the same letters for homology classes. With $t,H$ in binary, existence of a spherical class of sup norm at most $H$ giving degree one on $A_t$ is NP-complete.
\item On the same family, without a height bound, existence of a retraction onto the marked sphere is computably enumerable complete.
\end{enumerate}
All inputs in these statements refer to integral cohomology or to the two parameters. In particular the canonical form is a class. No encoding of a continuous map is needed.
\end{theorem}

\subsection{An arithmetic source of long representatives}

Use the NP-complete problem of Manders and Adleman \cite{r:ma}: given positive integers $\alpha,\beta,\gamma$, decide whether
\begin{equation}\label{r:maeq}
                    \alpha x^2+\beta y=\gamma
                    \qquad(x,y\in\N).
\end{equation}
Cases with zero coefficients or right side can be removed by direct tests and replaced by fixed positive yes or no instances. On positive inputs the two variables have bit length bounded by that of $\gamma$ up to an absolute additive constant. Use four squares for each nonnegative variable. Their summands can be chosen with the same bit bound.

Let $r=\alpha+\beta+\gamma+2$, and let $l$ be a positive integer with $2l<r-1$. Our second alternative to~\eqref{r:maeq} is
\begin{equation}\label{r:pell}
                 X^2-(r^2-1)Y^2=1,\qquad Y=l+(r-1)Z .
\end{equation}
Here $X,Y,Z$ are unrestricted integers. Every solution has $|Y|\ge r^{l-1}$, and a solution can be computed in time polynomial in $l$ and $\log r$.

To verify this put $D=r^2-1$ and $\rho=r+\sqrt D$. It has norm one. Every integral norm-one element of $\Z[\sqrt D]$ is $\pm\rho^m$ for an integer $m$. Indeed change the sign to make the first real embedding positive and divide by a power of $\rho$ to put that embedding in $[1,\rho)$. Both coefficients remain integral since $\rho^{-1}=r-\sqrt D$. The new $\sqrt D$ coefficient equals $(z-z^{-1})/(2\sqrt D)$ for $1\le z<\rho$, so is an integer in $[0,1)$, hence zero. This proves the assertion.

Write $\rho^m=X_m+Y_m\sqrt D$. Then $Y_0=0$, $Y_1=1$ and $Y_{m+2}=2rY_{m+1}-Y_m$, with $Y_{-m}=-Y_m$. Reduction modulo $r-1$ gives $Y_m\equiv m$ for every $m$. Thus a solution of~\eqref{r:pell} has $m$ or $-m$ congruent to $l$ modulo $r-1$. It follows that $|m|\ge l$. For $m\ge1$ the recurrence gives $Y_{m+1}\ge rY_m$ by positivity and monotonicity, proving the lower bound. Conversely compute the coefficients at $m=l$ by repeated multiplication by $\rho$. They have $O(1+l\log r)$ bits since $\rho<2r$, and division gives $Z$. This computation is polynomial in the indicated quantities, even though it need not be polynomial in $\log l$.

\subsection{Encoding the invariant without a choice of inverse}

For a single degree to serve as a complete invariant we need to prevent short false representations by changing the decoded parameters. Define
\[
       j(x)=2x^2+x,\qquad
       h(u,v)=(u+v)^2+u .
\]
The first polynomial is nonnegative and injective on $\Z$, by factoring $j(x)-j(y)=(x-y)(2x+2y+1)$. The second is injective on nonnegative pairs, since at $u+v=b$ its range lies between $b^2$ and $b^2+b$, below $(b+1)^2$. Nesting $h$ on the four $j$-values gives an injective nonnegative integer polynomial $J(\alpha,\beta,\gamma,l)$ on $\Z^4$. The number of operations and degree are fixed.

Use one anchor $a$ and a degree $s$. At $a=1$ impose the union of the following three alternatives, with distinct selector values $0,1,2$:
\begin{enumerate}
\item[$0$.] $s=2J(\alpha,\beta,\gamma,l)$ and~\eqref{r:maeq} with nonnegative $x,y$.
\item[$1$.] $s=2J(\alpha,\beta,\gamma,l)$ and~\eqref{r:pell} with $r=\alpha+\beta+\gamma+2$.
\item[$2$.] $s=2i+1$ and $i$ belongs to a fixed computably enumerable complete subset of $\N$, expressed by a Diophantine representation over the integers.
\end{enumerate}
Only the reductions to the first two alternatives require positive parameters and the stated range of $l$. We need no test for those inequalities in the equations. The equalities defining the common even input force exactly that parameter tuple by injectivity. The odd alternative is disjoint by parity. Require the selector to be a root of $z(z-1)(z-2)$ and multiply each residual for a branch by the product of the two linear factors vanishing at the other selectors. This enforces each equality exactly on its branch over $\Z$. Inactive variables may be set to zero. Use fixed deterministic gates for all polynomial expressions including inactive ones, and homogenize to degree two. Add $a\ell=s^2$ and apply the replacement~\eqref{r:repair} to the entire list.

Let $M$ realize these equations, with $A,S$ dual to $a,s$ respectively. By Corollary~\ref{r:noaux} all spherical classes at $a=1$ are exactly these integral solutions with zero complementary block. Thus membership is tested by a fixed number of quadratic evaluations and zero tests. The proof of Theorem~\ref{r:fullfib} using $a\mid s^2$ gives
\begin{equation}\label{r:ident}
    \langle u,A_t\rangle=1\quad\Longleftrightarrow\quad
    \langle u,A\rangle=1,\quad \langle u,S\rangle=t
    \qquad(u\in\mathcal S(M)).
\end{equation}
The odd inputs give hardness without a height bound. For the upper bound enumerate integral vectors and apply the polynomial-time membership test for $\mathcal U$ and the equation $s=t$. An integral solution yields an actual retraction by homotopy extension.

\subsection{Two length scales in the same class}

\begin{proof}[Proof of the remaining assertions of Theorem~\ref{r:canonthm}]
Let $n$ be the total binary length of the three positive coefficients. For any fixed integer $k\ge1$ use $l=n^k$ in the even input $t=2J(\alpha,\beta,\gamma,l)$. For all large $n$ the condition $2l<r-1$ holds since $\log_2 r\ge n/3-O(1)$. Everything below is uniform over inputs of length $n$. When necessary the finitely many smaller lengths can be decided directly.

If~\eqref{r:maeq} is soluble, there is a representative of total length at most $C(n+\log_2(l+1)+1)$ with an effective absolute $C$. Indeed each nonnegative witness and its four-square summands have linear bit length, unused inputs may be zero, and the number of gates is fixed. Addition increases the maximum bit length by at most a constant and multiplication at most doubles it. The coordinates for $\ell=s^2$ and for the replacement do not change this estimate. On the second branch every representative has length at least $(l-1)\log_2 r$ from $Y$ alone, and we can explicitly produce one in time polynomial in $n$ for fixed $k$. Set inactive inputs to zero, compute the Pell solution and evaluate the gates in order. No solution of the first problem is needed for this construction.

For bounded existence take $k=2$ and take $H$ a power of two with exponent the ceiling of the short bound above (or an integral upper estimate using binary lengths). This has polynomial binary length. The bound includes a first-branch representative whenever one exists, and excludes the second branch for large $n$ since $|Y|\ge r^{l-1}>H$. A fixed positive or negative instance handles the remaining finite cases, for example using the same distinctions at two preselected large inputs $(1,1,2^m)$ and $(2,2,2^m+1)$, respectively. This proves hardness. By~\eqref{r:ident} the polynomial-time class test and a bounded vector certificate give membership in NP.

Now suppose a polynomial-time canonical form exists, with output length at most $C'(1+m)^d$ on $m$-bit inputs. Take a fixed $k>d+1$. Construct the long representative for the second branch and run the canonical form. On a yes input its answer must be identical to its answer on the short representative, so for large $n$ the answer is too short to be on the second branch. It must be on the first branch, as the odd branch is excluded. On a no input no representative is on the first branch. Reading the selector decides~\eqref{r:maeq} in polynomial time. The choice of $k$ depends only on the putative algorithm; the manifold is the same for every $k$.

Conversely if $\mathsf P=\mathsf{NP}$, on input $u$ search for the shortest encoding of a valid class with the same invariant, and within that length the lexicographically least. Test each length up to the given input length, then each successive bit, by asking whether a valid completion exists with that prefix. These are NP questions with length in unary. The input itself guarantees existence and the least word depends only on the invariant. This proves the equivalence.
\end{proof}

Two fixed spheres suffice on a single manifold. The first normalizes the class and the second supplies its invariant. The proof needs no polynomial bound on a triangulation of an embedded representative of $A_t$.

\subsection{Counting distinct observable degrees in a box}

Several different classes may give the same degree on one further sphere. For a fixed $M$ and fixed classes $A,S,B$ define
\[
 \begin{split}
 D(t,H)=\{\,\langle u,B\rangle :\ &u\in\mathcal S(M),\
          \|u\|_\infty\le H,\\
       &\langle u,(1+3t)A-3S\rangle=1\,\}.
 \end{split}
\]
We count the members of this set once each. Define $\mathsf{SpanP}$ to consist of functions counting distinct outputs on accepting branches of nondeterministic polynomial-time machines. Equivalently one counts distinct binary words $y$ for which there exists a certificate $z$ with a specified polynomial-time predicate on $(x,y,z)$ and fixed polynomial bounds on the lengths. Recording the nondeterministic choices gives the predicate, and guessing $y,z$ gives the converse.

Use the following explicit additional input $(\mathrm D)$ from the verifier construction in \cite[proof of Corollary~1.2]{r:yu}. For a fixed polynomial-time predicate on binary numerical inputs we may choose an integral polynomial with auxiliary nonnegative integer variables such that true inputs have witnesses of polynomial bit length, and false inputs have no witnesses of any length. The second requirement is important. Equality of complexity classes defined by a particular certificate cutoff would not on its own justify increasing that cutoff after adding new variables. We keep this application separate from Theorem~\ref{r:canonthm}.

\begin{theorem}\label{r:span}
Under $(\mathrm D)$ there is one fixed manifold and triple $A,S,B$ of basis spheres for which $|D(t,H)|$ is $\mathsf{SpanP}$-complete under parsimonious polynomial-time reductions. The manifold can be taken to satisfy Theorem~\ref{r:canonthm} as well.
\end{theorem}
\begin{proof}
Use one universal predicate on tuples $(i,y,z)$ of nonnegative integers. Here $i$ encodes a Boolean circuit with two blocks of inputs listing every input wire explicitly, including unused ones, and $y,z$ encode words of those lengths by prepending a leading one. The predicate checks legality and acceptance of the circuit. This is a fixed polynomial-time predicate. Counting the possible $y$ for a given $i$ is complete for the stated class: a polynomial-time predicate with the original input hardwired is converted to a polynomial-size circuit. For variable lengths encode each word by its length and bits with a unique zero padding to a fixed width. This does not change the number of distinct first words. Conversely a machine guesses both words and outputs the first upon acceptance.

Use $(\mathrm D)$ on this predicate and four squares for each nonnegative variable, keeping $y$ itself as a degree coordinate. Introduce a fourth alternative in the preceding construction with $s=4i+3$, and change the old odd branch to $s=4i+1$. Use a fresh selector $\sigma$ with $\sigma(\sigma-1)(\sigma-2)(\sigma-3)=0$ and enforce the residuals as before, now multiplying by three linear factors. Keep $a\ell=s^2$ and perform the regular replacement on the resulting list. Take $B$ dual to the coordinate for $y$ on this new branch, using fresh variables for $i,y,z$ distinct from all earlier branch variables. Require nonnegativity by the four-square equations on these three inputs as well as on all natural witnesses, with those conditions active on the new branch. Inactive variables can again be set to zero. At $t=4i+3$ the other branches are impossible, since even inputs and the other odd congruence class are disjoint. Every feasible vector therefore gives an accepted word. Conversely, for each accepted first word a second input and all needed auxiliary variables exist with lengths polynomial in the circuit size. There are only finitely many fixed gates transforming them into quadratic coordinates. An upper bound of the form $H=2^{p(\operatorname{length}(i))}$ with a fixed polynomial $p$ thus includes one such class for every accepted first word. The reduction simply supplies this $H$ in binary. No choice of witnesses is required. The map from words to the displayed degrees is injective because of the leading one and unique padding. This proves the parsimonious lower bound.

For membership guess a vector in the box, test the equations as in~\eqref{r:ident} and output the canonical encoding of its degree on $B$. The length of this vector is polynomial in the input length since the manifold is fixed. Distinct outputs give precisely $D(t,H)$. The proof of Theorem~\ref{r:canonthm} is unchanged on the even inputs and the remaining odd branch. In particular the bounded and unbounded decision problems and the representative choice can all be tested on this one manifold.
\end{proof}

Counting full spherical vectors in the box lies in $\#\mathsf P$ by unique coordinate encodings. Projection to the degree on $B$ identifies multiple successful certificates.

\addtocontents{toc}{\protect\newpage}\typesection{IV}{Changing the coefficient field}
\section{Compressing all degree equations into one form}\label{r:rank}

A list of cup-product equations may be considered as a single equation with coefficients in a larger field. A naive linear combination generally has large rank. We show that rank three suffices, and give an algorithm at rank two. The distinction between the coordinates of a vector and the coefficients of a quadratic form is essential throughout. All unknowns here range over the ordinary integers, even when the coefficients are $p$-adic.

\begin{definition}
Let $F=\Q(T_1,\ldots,T_s)$ be a rational function field in a supplied finite number of independent variables, with $s=0$ allowed. An input consists of a homogeneous quadratic $q$ and a scalar $c$ over $F$, given by rational functions. Its rank is that of the symmetric matrix of $q$ over $F$. A solution is $X\in\Z^N$ satisfying $q(X)=c$ in $F$.
\end{definition}

\begin{theorem}\label{r:three}
The following hold without transcendence hypotheses.
\begin{enumerate}
\item There is a uniform decision procedure through rank two.
\item In rank three one variable $T$ in the coefficient field suffices for a fixed form and an affine right side in an integer parameter $t$ to have a computably enumerable complete set of soluble parameters.
\item The rank-three problem can encode the projected extension problem on a fixed six-manifold. The correspondence from solutions of the form to full projected degree vectors in the construction is exactly four to one. For every prime $p$, specializing $T$ to \emph{any} element of $p\Z_p$ gives a smooth solution scheme over $\Z_p$ with
\[
               (p^k-p^{k-1})p^{k(N-2)}
\]
points modulo $p^k$, for all $k\ge1$ and every parameter. The ordinary integer solution correspondence survives every transcendental specialization.
\end{enumerate}
\end{theorem}

The first assertion concerns a varying number of unknowns and a varying coefficient field. The last one does not require taking a transcendental specialization to count local points. A special value can create more ordinary integer points by introducing coefficient relations.

\subsection{Factor directions in a function field}

We need a finiteness observation about elements in two finite-dimensional spaces of functions. Its proof is included to make explicit where constants, as opposed to functions, enter the reduction.

\begin{lemma}\label{r:directions}
Let $k$ be algebraically closed, $E$ a field extending $k$, and $A,B$ finite-dimensional $k$-subspaces of $E$. For fixed $C\in E^\times$, there are only finitely many pairs of lines $k a\subset A$, $k b\subset B$ such that $ab\in k^\times C$.
\end{lemma}
\begin{proof}
In the projective space of $A\otimes_k B$ impose the rank-one minors and the linear equations saying that multiplication takes the tensor into $kC$. These are finite systems since all products lie in a finite-dimensional vector space. On this closed projective locus multiplication never vanishes, as the factors are nonzero elements of a field. A linear functional taking $C$ to one therefore gives a projective coordinate nowhere zero on the locus. The locus is closed in the corresponding affine chart as well. Each irreducible component is a point: the coordinate functions restrict to regular functions on a projective irreducible variety and hence are constant. Equivalently, each image in the projective line is closed and irreducible and misses infinity. There are finitely many components, and a rank-one tensor specifies both lines.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:three} in small rank]
If $c=0$, take $X=0$. A zero form cannot hit a nonzero value. Otherwise diagonalize over $F$ and divide by a pivot. We obtain
\[
       U(X)^2-\Delta V(X)^2=C,\quad C\in F^\times ,
\]
where $U,V$ are linear over $F$. In rank one use $V=0,\Delta=1$. In rank two take $\Delta\ne 0$. Set $k=\overline{\Q}$ and choose a square root in $E=k(T_1,\ldots,T_s)(\sqrt{\Delta})$. Write
\[
          f=U+\sqrt{\Delta}V,\qquad g=U-\sqrt{\Delta}V .
\]
Apply Lemma~\ref{r:directions} to the spans of their coefficients over $k$. This gives a finite list for the lines containing $f(X)$ and $g(X)$ at a solution.

Here are details of effectiveness. Factor numerator and denominator of $\Delta$ over $\Q$ and pull out the scalar. It becomes a square over $k(T_1,\ldots,T_s)$ precisely when all nonscalar exponents are even. Indeed, a square root in that field is a scalar times a quotient of relatively prime polynomials with normalized leading coefficients. Under any algebraic conjugation it changes by at most sign, so the normalized quotient is invariant and belongs to $F$. This proves the test and gives the root in the split case. In the nonsplit case use the basis $1,\sqrt{\Delta}$ over the rational function field over $k$. Clear denominators and compare monomials in the independent $T_i$. All the linear algebra in the lemma now involves a finite number of algebraic numbers. In the chart specified there, normalize the nonzero coordinate to one. The resulting polynomial equations are zero-dimensional or inconsistent. Elimination with a lexicographic order for each coordinate gives a nonzero univariate equation unless the scheme is empty, which is detected by the unit ideal. Enumerate algebraic roots and test combinations. This computes every pair of lines by exact operations. The procedure also covers $s=0$.

For a pair $ka,kb$ compute the integer lattice
\[
      \Lambda=\{X\in\Z^N:f(X)\in ka,\ g(X)\in kb\}.
\]
Indeed line membership is a finite linear system over algebraic numbers. Expand in a rational basis of a number field containing those numbers, clear denominators and use Smith normal form. Discard the case when either functional vanishes identically on this lattice. Otherwise choose $X_*$ in the lattice with both values nonzero: two proper rational linear subspaces cannot cover the rational span of a lattice. Enumeration in a lattice basis finds a suitable vector. On $\Lambda$ the linear functionals
\[
             u=f/f(X_*),\qquad v=g/g(X_*)
\]
have values in the constant field $K=F(\sqrt{\Delta})\cap k$. Their product must equal $D=C/(f(X_*)g(X_*))$. This element of $F$ is constant by the line condition, so $D\in\Q^\times$.

If $\Delta$ remains a nonsquare after extending constants, $K=\Q$. In fact a nonrational algebraic constant in an extension of degree two over $F$ would generate the extension, which would then split after extending constants. Here we use that an irreducible polynomial over $\Q$ stays irreducible over a purely transcendental extension, by the polynomial division lemma for primitive polynomials. In the split case write $\Delta=d R^2$ with $d$ a squarefree signed integer and $R\in F$. Then $K=\Q(\sqrt d)$, including the rational case $d=1$. These descriptions also compute the coefficients of $u,v$ in lattice coordinates by exact division.

For $K=\Q$ clear denominators in $uv=D$. The two integral linear forms must take values in a finite list of ordered signed factor pairs. For each pair the remaining problem is integral linear algebra. For quadratic $K$, conjugation interchanges $f,g$ and also their respective denominators, so $v=\overline u$. Multiplying $u$ by a common positive integer $h$ gives $hu=P+R'\sqrt d$ with $P,R'$ integral linear forms on $\Lambda$ and $h^2D$ integral. The single equation
\[
                     P^2-d(R')^2=h^2D
\]
in the lattice coordinates is decidable by \cite{g:gs}. One may first pass to the image lattice of $(P,R')$ to reduce to at most two variables. This handles indefinite as well as definite norms. Exhausting the finite list of directions proves the first assertion.
\end{proof}

\subsection{The integer matrix calculation}

Take a finite list of quadratic equations in $x_1,\ldots,x_m$, with the parameter appearing only in an affine right side. We need one such system whose solvable parameters form a complete set containing both 0 and 1. For example use $\{0,1\}\cup(2+K)$ for a fixed computably enumerable complete set $K\subset\N$. Use Diophantine representation and ordinary gates with an input $s$ and the extra linear equation $s=t$. Put
\[
       v=(1,x_1,\ldots,x_m)^{\mathsf T},\qquad P=vv^{\mathsf T}.
\]
All equations are integral linear conditions $\mathcal L(P)=d_0+td_1$ on the independent entries of a symmetric matrix. Include $P_{00}=1$. Use $P_{0i}$ for the variable $x_i$. Before imposing rank, compute integral particular symmetric matrices at $t=0,1$ by Smith normal form. They exist because the original system has solutions there. Affine interpolation gives $P_*(t)$ integral for every integer $t$, with the required right side. Find an integral basis $K_1,\ldots,K_l$ of the kernel of $\mathcal L$. This kernel is taken on \emph{all} integral symmetric matrices, including the equation on the anchor.

For a column $w$ put $\Phi(P)=w^{\mathsf T}Pw$. We require that $1$ and $w_iw_j$ for $0\le i\le j\le m$ be linearly independent over $\Q$. Independent indeterminates work. A single variable works too:
\[
                         w_i=T^{3^i}.
\]
The exponents $3^i+3^j$ have unique ternary expansions recording the unordered pair, with no carry even on the diagonal. These exponents need not be small. We use a fixed system for the hardness statement.

\begin{proof}[Proof of the remaining assertions of Theorem~\ref{r:three}]
Use integer variables $a\in\Z^{m+1},b,y\in\Z,z\in\Z^l$ and impose
\begin{equation}\label{r:compression}
       (w^{\mathsf T}a)^2+
       b\left(y+\sum_{\nu=1}^l z_\nu\Phi(K_\nu)\right)
                =1+\Phi(P_*(t)).
\end{equation}
The three forms $w^{\mathsf T}a,b,y+\sum z_\nu\Phi(K_\nu)$ are independent over the coefficient field, and a square plus a product in three independent variables has rank three. Comparing the constant and quadratic terms in $w$ yields
\[
     by=1,\qquad aa^{\mathsf T}+b\sum_\nu z_\nu K_\nu=P_*(t).
\]
For the off-diagonal entries both sides have the same factor two. Apply $\mathcal L$ to get $a_0^2=1$ and the original equations with $v=a_0a$. Conversely every such $v$ gives four solutions, by choosing $a=\pm v$ and $b=y=\pm1$ independently. The $z_\nu$ are uniquely determined by the kernel basis. This also proves computable enumerability by enumerating integer tuples and comparing polynomial coefficients.

The equations with anchor 1 can be kept fixed by assigning $s=t$ as a restriction degree. Theorem~\ref{g:real} therefore identifies the original vectors with the possible first blocks on one manifold. In particular the four-to-one count includes all circuit coordinates but no extra cohomology coordinates.

For a specialization with all $w_i\in p\Z_p$, reduction modulo $p$ gives $by=1$. Over $\Z/p^k$ choose $b$ a unit and all $a,z$ freely. There is then a unique $y$ with unit derivative in that variable. This proves the displayed count, with $N=m+1+2+l$. It proves smoothness along the special fiber, including at $p=2$. On the generic fiber the right side is nonzero since it is a unit, and Euler's identity for homogeneous quadratics in characteristic zero rules out singular points on a nonzero level. The hypersurface Jacobian criterion relative to the base proves smoothness. Transcendental specializations of $T$ preserve the required independence over $\Q$.
\end{proof}

\subsection{An explicit low-dimensional instance}

For the relation $x_1x_2=t$, the only fixed entries needed are $P_{00}=1$ and $P_{12}=t$. Use $w=(T,T^3,T^9)$ and the particular matrix with all other entries zero. Equation~\eqref{r:compression} becomes
\[
\begin{split}
 (Ta_0+T^3a_1+T^9a_2)^2
 &+b\big(y+2T^4z_1+2T^{10}z_2\\
 &\hspace{34mm} +T^6z_3+T^{18}z_4\big)
       =1+T^2+2tT^{12}.
\end{split}
\]
For $t\ne0$ there are $2\tau(|t|)$ ordered signed factor pairs, where $\tau$ counts positive divisors. There are therefore $8\tau(|t|)$ integral solutions of this displayed equation at a transcendental value of $T$. At $t=0$ there are infinitely many. All the local counts at $T\in p\Z_p$ are identical at each precision. No collapse of this distinction occurs when $p=2$: division by the off-diagonal factor two takes place in characteristic zero, never in the local point count.

\section{One equation at every prime}\label{r:primes}

The specializations of Theorem~\ref{r:three} can be made canonical at all primes at once. First we give an unconditional choice. Then we explain precisely how the recent conjectural inputs change the allowed coefficients.

\subsection{A single logarithm}

Use the $p$-adic logarithm on $\Q_p^\times$ normalized to vanish on $p$ and on roots of unity. For every prime $p$ put
\[
                   T(p)=\log_p 2-\log_p 3.
\]
This belongs to $p\Z_p$, and to $4\Z_2$ at 2. It is nonzero. Indeed after removing the $p$-power part from $2/3$ the remaining rational unit is not a root of unity. A suitable positive power lies in $1+p\Z_p$, or $1+4\Z_2$ at 2, where the logarithm is injective. The assertion holds just as well at 2 and 3.

Mahler's $p$-adic analogue of Lindemann's theorem \cite{r:mahler} says that the exponential of a nonzero algebraic number in its open disk of convergence is transcendental. If $T(p)$ were algebraic, so would be the logarithm of the power of the rational unit just constructed. Its exponential is rational, a contradiction. Thus Theorem~\ref{r:three} gives the following specialization.

\begin{corollary}\label{r:onelog}
A fixed rank-three equation with coefficients polynomial in $\log_p 2-\log_p 3$ has the same ordinary integral solution sets for every prime, with a computably enumerable complete nonemptiness problem. Its local point counts at every precision are independent of the input. For inputs given by rational functions of that single logarithm, the rank-at-most-two decision procedure is uniform in $p$.
\end{corollary}

The conclusion about low rank uses transcendence to test denominators and rank symbolically. There is no comparison of infinite $p$-adic expansions in the algorithm. Over the reals the same reasoning works with $T=\log(2/3)$ by the classical Lindemann theorem. The exponents $3^i$ in the proof pay for using only one transcendental generator.

\subsection{Quadratic coefficients in separate logarithms}

Consider the following independent inputs from the December manuscripts.
\begin{description}[leftmargin=3em,labelwidth=2.4em]
\item[$(\mathrm{P})$] For every $p$, the $\log_p\ell$ for distinct rational primes $\ell\ne p$ are algebraically independent over $\Q$. This is the prime specialization of \cite[Theorem~1.1]{r:leo}.
\item[$(\mathrm{S})$] The real logarithms of distinct rational primes are algebraically independent over $\Q$. This is a consequence of the Schanuel assertion in \cite[Theorem~1.1]{r:sch}: the logarithms are rationally linearly independent by unique factorization and their exponentials are algebraic.
\end{description}
The full $p$-adic Schanuel assertion \cite[Theorem~A]{r:psch} also implies $(\mathrm{P})$ directly. For any finite list avoid the prime $p$ and multiply all its logarithms by a common positive integer bringing the corresponding units into the domain of inverse power series. The scaled logarithms are rationally linearly independent since a relation would make a product of prime powers a root of unity. Their exponentials are algebraic. The asserted transcendence degree is therefore the length of the list.

\begin{proposition}\label{r:twolog}
Under $(\mathrm{P})$ one can take all coefficients in the rank-three construction to have total degree at most two in prime logarithms, using a common list of primes and the same polynomial expressions for all $p$. Under $(\mathrm{S})$ those expressions at the real logarithms have the identical ordinary integer solution sets. For arbitrary rational functions in finitely many such logarithms the rank-at-most-two algorithm holds at each place under the corresponding assumption.
\end{proposition}
\begin{proof}
Take distinct primes $\ell_*,\ell_0,\ldots,\ell_m$ and use
\[
                   w_i=\log_p\ell_i-\log_p\ell_*.
\]
If $p$ is outside the list, these are part of an invertible linear change of the independent logarithms. At $p=\ell_*$ they are the other logarithms. At $p=\ell_j$, the value $-w_j$ recovers $\log_p\ell_*$ and subtraction recovers all the remaining logarithms. Hence the needed polynomial independence holds. All $w_i$ are in $p\Z_p$, as required for the local count. The real case uses the first linear change. Equation~\eqref{r:compression} now has degree at most two in the logarithms. For the general algorithm first substitute $\log_p p=0$ if present, and reject undefined denominators. Evaluation at the remaining independent logarithms embeds a rational function field. Theorem~\ref{r:three} applies.
\end{proof}

The single logarithm conclusion in Corollary~\ref{r:onelog} and the bounded-degree conclusion here concern genuinely different representations of the input. In particular an independence hypothesis on many logarithms is unnecessary for the undecidability statement itself.

\subsection{The same count on both sides of the construction}

Apply the rank-three calculation to the system of Corollary~\ref{r:finite}. Take a complete set containing 0 and 1 by a computable recoding. Under a single-fold hypothesis for all enumerable sets we may apply it directly to that recoded set. Under a finite-fold hypothesis just for one complete set, adjoining two disjoint exceptional inputs preserves the finite-fold property: first replace $t$ by $t-2$ in the old representation with an extra nonnegative variable $u=t-2$, and add two branches $t=0,1$ with all old variables forced to zero. A selector in $\{0,1,2\}$ and products with the corresponding Lagrange interpolation polynomials impose these equations by clearing denominators and summing squares. Each new branch has exactly one choice of the selector and the unused variables. The construction again fits~\eqref{r:sum} with a polynomial for the recoded set.

For each $t$ the following three counts then occur:
\[
\begin{array}{ll}
\text{first blocks on the six-manifold}&F(t),\\
\text{relative homotopy classes on the four-complex}&2^rF(t),\\
\text{integer points of the rank-three equation}&4F(t).
\end{array}
\]
Here $r$ counts the four-cells of the final doubled system including the localization equations and their gates. The condition $s=t$ is a boundary prescription and contributes no additional cell to the relative factor. In the matrix calculation it is a row $P_{0s}=t$. Thus even the cardinalities agree up to fixed known factors, while the $p$-adic counts in Theorem~\ref{r:three} have no dependence on $F(t)$. This is a comparison of ordinary integer solutions in the logarithmic presentation with the solutions over $\Z_p$ of a single equation over that ring. The ring $\Z_{(p)}$ used for localized topological targets is a different object.

\section{Exact and approximate cup-product measurements}\label{r:observations}

On a six-manifold from Theorem~\ref{g:real}, testing $\langle u^2y_j,[M]\rangle$ amounts to testing a single quadratic. What happens if only one real linear combination of these integers is available? Even when exact vanishing is sufficient for the projected problem, some natural approximate tests can be satisfied with positive density on every congruence class.

\subsection{A fixed list of quadratics}

We work with an arbitrary fixed Diophantine representation of a complete set. Use the construction before Corollary~\ref{r:finite} with the eight squares and $z(z-1)=0$, omitting the finite-fold assumption. Put the anchor equal to one and $s=t$. Call the remaining variables $x\in\Z^n$. Add the terminal equation $b=0$ for a fresh variable $b$ used nowhere else, and regard $b$ as one of the $x_i$. One could equally take an existing terminal variable with two appearances, but the coefficient then involves the sum of two weights. In homogeneous form the extra equation is $x_0 b=0$. Denote the resulting list by $Q_1,\ldots,Q_r$, with this equation last. Write $u(x)$ for the degree-two class with this first block and complementary block zero. With the sign choices of Theorem~\ref{g:real},
\[
           P_j(t,x)=\langle u(x)^2y_j,[M]\rangle=2Q_j(1,t,x).
\]
Thus $P_r=2b$. All $P_j$ vanish precisely when this class is spherical. Indeed vanishing guarantees a lift with complementary block zero, which is exactly the class under consideration.

Take a countable array $\lambda_{kj}$ of real numbers for $k\ge1$ and $1\le j\le r$, and assume that
\begin{enumerate}
\item for each $k$, the numbers $1,\lambda_{k1},\ldots,\lambda_{kr}$ are linearly independent over $\Q$,
\item for each $h$, the numbers $1,\lambda_{1r},\ldots,\lambda_{hr}$ are linearly independent over $\Q$.
\end{enumerate}
An unconditional example is $\lambda_{kj}=\pi^{r(k-1)+j}$ by transcendence of $\pi$. Under the odd zeta independence assertion \cite[Theorem~1.1]{r:zeta}, a second example is
\[
                         \lambda_{kj}=\zeta(2j+1)^k .
\]
The reason in this case is independence of the indicated distinct monomials together with the constant monomial. Only the two displayed linear independence requirements are used.

\begin{theorem}\label{r:torus}
Define
\[
           \theta_{t,k}(x)=\sum_j \lambda_{kj}P_j(t,x)\pmod{1}.
\]
An exact zero of any single $\theta_{t,k}$ is equivalent to sphericality of $u(x)$. For fixed $h,M_0\ge1$, the first $h$ values are jointly uniformly distributed in $(\R/\Z)^h$ on each residue class modulo $M_0$ in growing rectangular boxes of integer vectors. Convergence as the shortest side tends to infinity is uniform in the box translations, residue classes and $t$.
\end{theorem}
\begin{proof}
An integer value of one sum forces all its integral coefficients $P_j$ to vanish by the first independence condition. Conversely, if all $P_j(t,x)$ vanish then every sum vanishes. For distribution fix $0\ne m\in\Z^h$. Along a line increasing $b$ by $M_0$ the character with frequency $m$ is multiplied at each step by
\[
               \xi=\exp\!\left(4\pi i M_0\sum_{k=1}^h m_k\lambda_{kr}\right).
\]
It differs from one by the second independence condition. The mean over $N$ consecutive steps has absolute value at most $2/(N|1-\xi|)$ by summing a geometric series. Averaging over every other coordinate leaves that bound unchanged. Thus each nonconstant character average tends uniformly to zero. Trigonometric polynomial approximation gives uniform convergence to Haar integrals for continuous functions. Approximate the indicator of a fixed box from above and below by continuous functions with arbitrarily close integrals. This proves the stated distribution.
\end{proof}

For example, requiring the distances of the first $h$ measurements to zero to be less than $0<\delta<1/2$ leaves relative density $(2\delta)^h$ in each residue class. One may first choose a class satisfying all the equations modulo any fixed integer using the coherent local solutions. Thus arbitrarily many finite congruence tests and arbitrarily accurate real tests can hold on the \emph{same} vectors even for a negative instance. The conclusion concerns approximate measurements of arbitrary candidate classes. It says nothing about the distribution of classes already known to be spherical. The extra terminal coordinate is part of the construction, so the statement does not imply distribution for every naturally occurring cup form.

\subsection{No computable precision bound independent of height}

There is also a converse on bounded boxes. Fix the unconditional array and an integer height $H$. Enumerate the finite list of candidate vectors of sup norm at most $H$ at fixed $t$, removing those with all $P_j=0$. For each remaining vector compute rational intervals enclosing the first real sum with widths tending to zero. Since the sum is not an integer, eventually the interval misses the integers. The minimum of the resulting positive rational separations is a computable tolerance at this height; use $1/2$ if the list is empty. The computation is uniform because $\pi$ is computable. For the zeta specialization, the integral bound on the tail of the series likewise makes every entry computable, with termination conditional on the stated independence.

Even for a single fixed negative parameter no positive tolerance works simultaneously at all heights, by Theorem~\ref{r:torus}. In addition there can be no computable height bound as a function of $t$ always including a successful vector in positive instances, by the original completeness. These are distinct obstructions. Precision can be inadequate in a family where no witness is sought, whereas search height already matters with exact integer arithmetic.

\typesection{V}{Quantitative and analytic consequences}
\section{Energy of restrictions and the cost of a common extension}
\label{s:energy}

Consider two parametrized spheres in the same six-manifold. Two
fixed maps can solve the two individual degree-one problems across
an entire family, yet the energy of a common solution can exceed
every computable bound on the feasible inputs. We make this
distinction quantitative. The argument records the output
of a computation in the degree on a \emph{fixed} auxiliary sphere. An
integral over the entire manifold controls this degree. An estimate
on the moving spheres alone would introduce constants depending on
the input.

\subsection{Two exponents}

Let $M$ be a closed smooth oriented Riemannian six-manifold. Use a unit
round target $S^2$ and write
\[
 {\cal E}_p(f)=\int_M |df|^p\,dV,\qquad 0<p<\infty ,
\]
where the norm is Hilbert--Schmidt and maps are smooth. The word
energy includes the case $p<1$ without any convexity convention.
For finitely many disjoint smooth embeddings $i_j:S^2\to M$ and
integers $h_j$, put
\[
 I_p(\mathbf i,\mathbf h)
   =\inf\{ {\cal E}_p(f): \deg(f i_j)=h_j\text{ for all }j\}.
\]
We take the empty infimum to be $+\infty$. We use $J_p(\mathbf i,\mathbf b)$
for the infimum with exact restrictions $f i_j=b_j$, where the $b_j$
are smooth of degrees $h_j$. In particular $b_j$ can be the identity
in the chosen coordinates. A map to $S^2$ with this restriction gives
a retraction onto a single marked sphere after composition with the
parametrization. The metric used in the functional stays the round
metric on the target.

\begin{proposition}[Degree, energy and exact values]\label{s:capacity}
Assume the degree prescriptions are feasible.
\begin{enumerate}
\item For $0<p<2$ the degree infimum vanishes. For $p\ge2$ and
any fixed finite nonempty family $\beta_j\in H_2(M;\Z)$, there is
$c_p>0$ such that every $f$ satisfies
\[
 {\cal E}_p(f)\ \ge\
 c_p\left(\max_j |\langle f^*u,\beta_j\rangle|\right)^{p/2},
\]
where $u$ is the positive generator of $H^2(S^2;\Z)$.
\item For $0<p\le4$ we have $J_p(\mathbf i,\mathbf b)=
 I_p(\mathbf i,\mathbf h)$. For $p>4$, even on one fixed embedded
sphere the exact infima for smooth restrictions of degree zero are
unbounded, although the degree infimum is zero.
\end{enumerate}
\end{proposition}

\begin{proof}
For each $\beta_j$ take a smooth closed four-form $\eta_j$ representing
its real Poincar\'e dual. Write $\omega$ for the area form on $S^2$
divided by $4\pi$. The pointwise bound on the pullback of a two-form
and H\"older's inequality give, when $p\ge2$,
\[
 \left|\int_M f^*\omega\wedge\eta_j\right|
 \le C_j\int_M |df|^2\,dV
 \le C_j\operatorname{vol}(M)^{1-2/p}{\cal E}_p(f)^{2/p}.
\]
The integral on the left before taking absolute values is the
evaluation in the statement. We can increase all $C_j$ to a common
positive constant.

For $0<p<2$ start with any feasible smooth $f$. Choose a smooth
degree-one map $q_\delta:S^2\to S^2$ constant off a geodesic disk
of radius $\delta$ and with derivative bounded by $C/\delta$.
One construction uses polar angles in the disk. Keep the azimuth,
and send the radius divided by $\delta$ to a polar angle which is
linear near zero, increasing up to $\pi$, and constant at $\pi$
near the boundary. A uniformly random rotation $R$ sends each
point into that disk with probability $O(\delta^2)$. Consequently
\[
 \int_{\mathrm{SO}(3)}{\cal E}_p(q_\delta Rf)\,dR
       \le C_p\delta^{2-p}{\cal E}_p(f)
\]
for normalized Haar measure. Some rotation achieves this bound.
All degrees have been preserved. This argument also works within a
prescribed homotopy class of $f$.

We next compare exact and degree restrictions. Continuous maps
to $S^2$ can be replaced by smooth maps in the same homotopy
class by smooth approximation in $\R^3$ and radial projection.
The analogous approximation on a cylinder gives smooth homotopies
between smooth homotopic maps, constant near the ends. To keep the ends,
first reparametrize the original homotopy to be constant there, then
blend the approximation with the original inside the end collars
before projecting. In particular, for each $j$ we have a smooth
homotopy from $f i_j$ to $b_j$.

Use disjoint normal disk bundles around the finitely many spheres.
Write $r$ for the normal radius and $z$ for the base point.
For a small $\rho>0$, change $f$ inside $r<2\rho$ by
precomposing with a smooth bundle map which is the zero-section
projection inside $r\le\rho$ and the identity near $r=2\rho$.
Multiplying the normal vector by a fixed smooth cutoff in $r/\rho$
gives a uniform derivative bound, since the factor $1/\rho$ is
multiplied by a vector of length at most $2\rho$. The energy on
this tube is now $O(\rho^4)$, with constants depending on the chosen
embedding and $f$.

On $r\le\rho$ introduce the homotopy as a function of $z$ and a
radial parameter increasing from zero to one as $r$ decreases.
The derivatives in base directions stay bounded. For $p<4$ a
transition on $[\rho/2,\rho]$ costs $O(\rho^{4-p})$ in the radial
derivative. For $p=4$ take a smooth transition in
\[
       \frac{\log(\rho/r)}{\log(1/\rho)}
      \quad\text{on }\rho^2\le r\le\rho .
\]
Making the transition constant near the two endpoints, the
fourth-power cost is at most
\[
 C(\log(1/\rho))^{-4}\int_{\rho^2}^{\rho}\frac{dr}{r}
         = C(\log(1/\rho))^{-3}.
\]
Extend the prescribed map constantly along the remaining normal
disks down to the zero section. These estimates use uniform comparison
of the volume element with $r^3\,dr$ times base and angular volume
in finitely many local charts. For each original map the new maps
therefore have limiting energy at most the original energy. Taking
the infimum proves equality. The construction still supplies exact
extensions of finite energy for $p>4$.

Here is a direct estimate showing what changes above four.
Take a fixed chart along the sphere, with coordinates
$(z,w)\in\R^2\times\R^4$ in which the sphere is $w=0$. In a unit
product cube $Q=Q_2\times Q_4$ centered at zero a scalar smooth
function $v$ satisfies
\begin{equation}\label{s:trace}
  \int_{Q_2}|v(z,0)-v_Q|^p\,dz\le C_p\int_Q |\nabla v|^p,\qquad p>4,
\end{equation}
where $v_Q$ is its mean. Indeed average the difference along the
rays from $0$ to $w$ in $Q_4$ and integrate first in the radial
endpoint. This bounds the difference from the slice mean at a
fixed $z$ by
\[
 C\int_{Q_4} |\nabla_w v(z,w)|\,|w|^{-3}\,dw .
\]
The kernel belongs to $L^{p/(p-1)}$ for $p>4$. After
H\"older and integration in $z$, the difference of the slice mean
from $v_Q$ is controlled by Jensen and the ordinary Poincar\'e
inequality on the cube. This proves \eqref{s:trace}.

Within the chart place at least $c\delta^{-2}$ disjoint product
cubes of side $\delta$ centered along the sphere. In each base
square prescribe a rescaled copy of the same smooth nonconstant
map into a short arc of $S^2$, constant near the edge of the
square. Use this same constant outside the squares. The boundary
map has degree zero. Choose a scalar coordinate nonconstant on its
image. On the unit base square the $p$-th power distance of this
coordinate from the best constant has a fixed positive integral.
Rescaling \eqref{s:trace} forces each product cube to cost at least
$c_p'\delta^{6-p}$ for any smooth extension. The chart distorts
the estimates by a bounded factor. Summing, the cost is at least
$c_p''\delta^{4-p}$, which tends to infinity. The constant map
meets the degree condition alone.
\end{proof}

The two thresholds measure different effects. The exponent two
comes from pulling back an area form. Four is the rank of the
normal bundle along which exact boundary values can be changed.
These are assertions about infima of smooth maps. No continuity
statement for traces under weak convergence is used.

\subsection{Recording a computation in a second degree}

\begin{theorem}[Energy bounds on a fixed manifold]\label{s:output}
There is a closed simply connected stably parallelizable smooth
six-manifold $M$, a fixed embedded sphere $B$ and a quadratic
family of primitive classes $A_{e,t}$, $e,t\ge0$, with the
following properties. Write $\varphi_e$ for a universal enumeration
of partial computable functions from $\N$ to $\N$.
\begin{enumerate}
\item A map $f:M\to S^2$ of degree one on $A_{e,t}$ exists exactly
when $\varphi_e(t)$ terminates. Every such map has degree
$\varphi_e(t)$ on $B$.
\item For each fixed integer $h\ne\pm1$ a single smooth map has
degree $h$ on all the $A_{e,t}$.
\item Fix any metric on $M$. For $p\ge2$ the infimum at degree
one, on halting inputs, is at least
\[
 c_p\max\{1,e,t,\varphi_e(t)\}^{p/2}
\]
with $c_p>0$ independent of the input. There is no total computable
integer upper bound in $(e,t)$ for this infimum on the halting
inputs. The same lower bound and impossibility hold for exact
identity restrictions on smooth representatives.
\end{enumerate}
\end{theorem}

\begin{proof}
Use the graph of the universal partial function in the construction
of Theorem~\ref{a:normalized}. More explicitly, at homogenizing
coordinate $a=1$ the circuit on inputs $b,c,y$ tests, with integer
witnesses, that $b,c,y$ are natural numbers and $\varphi_b(c)=y$.
Keep the input $y$ even if redundant in a particular choice of
circuit. Adjoin homogeneous equations
\[
 ar=b^2+c^2,\qquad a\ell=r^2,\qquad as=0,\qquad
 s^2=2\sum_{j=1}^4 U_j^2+3\sum_{j=1}^4 V_j^2 .
\]
Apply Theorem~\ref{g:real} to this whole system once. In its first
cohomology block, take $B$ dual to $y$ and take $A_{e,t}$ to
evaluate by
\[
          (1+e^2+t^2)a-2eb-2tc+r+s.
\]
The coefficient of $r$ proves primitivity. The unused cohomology
coordinates have coefficient zero.

If $a=0$, then $b=c=r=0$ and the restriction degree is $s$. This
cannot be $1$ or $-1$ since $1$ does not belong to
$2\N+3\N$. Every other $s$ occurs with all circuit coordinates
zero. For $|s|\ge2$ take $D=0$ for even $s$ and $D=1$ for odd
$s$. Write $s^2=2A+3D$ and represent $A,D$ by four squares each.
The zero solution covers $s=0$. These choices work at every mark at
once.

If $a\ne0$, then $s=0$. Multiplying a degree-one evaluation by $a$
gives
\[
               a=a^2+(b-ea)^2+(c-ta)^2.
\]
It follows that $a=1$, $b=e$, $c=t$. The circuit now forces $y$
to be the output. Conversely a halting computation supplies
witnesses, and setting $r=e^2+t^2$, $\ell=r^2$, $s=0$ with
$U=V=0$ completes a solution. The projection property in
Theorem~\ref{g:real} proves both directions for maps. Apply
Proposition~\ref{s:capacity} to the four fixed homology coordinates
dual to $a,b,c,y$.

For any total computable $g:\N\to\N$, choose an index $e$ of the
total function $t\mapsto(1+t)(1+g(t))$. All the degree-one
problems along this row are feasible. Their costs eventually exceed
$g(t)$ for each fixed $p\ge2$ and metric, regardless of the
positive constant in the estimate. Given a proposed total bound
$L(e,t)$ choose $g(t)=\max_{j\le t}L(j,t)$, and use $t\ge e$
in this row to contradict it. Exact restrictions can only increase
the infimum.
\end{proof}

Thus there are uniformly bounded degree-two and degree-three
competitors even along families on which the cost at degree one
exceeds a preassigned computable rate. For $2\le p\le4$ these
statements both hold with any specified smooth restrictions of
the relevant degrees. For $p>4$ the uniform upper bounds on the
other degrees refer only to degrees. The example in the proof of
Proposition~\ref{s:capacity} explains the need for this distinction.

\subsection{Individually bounded, jointly unbounded}

The next variant makes the individual problems uniform even at
degree one. It will also allow us to compare several minimization
problems on exactly the same inputs.

\begin{theorem}[Two affine families]\label{s:pair}
Let $R\subseteq\N^2\times\Z$ be computably enumerable. There
are two affine families $L_e,R_t'$ of primitive homology classes
on a fixed manifold as in Theorem~\ref{s:output}, and a fixed
sphere $B$, with these properties.
\begin{enumerate}
\item One smooth map has degree one on all left classes, and
another on all right classes. For each $h\ne\pm1$ one smooth map
has degree $h$ on both entire families.
\item The degrees on $B$ of maps of degree one on both $L_e$
and $R_t'$ form exactly the set $\{y:(e,t,y)\in R\}$.
\item For $R$ the graph of the universal partial function and
$p\ge2$, no total computable bound in $(e,t)$ suffices for the
joint degree-one energy infima on the feasible pairs, although
both individual infima are uniformly bounded.
\end{enumerate}
\end{theorem}

\begin{proof}
Modify the polynomial evaluation of Theorem~\ref{a:faces} by
using two linear polynomials with a common slope. At $a=1$
require the tuple $(x_0,x_1,x_2,y)$ to belong to
\[
 \{(0,1,0,0),(1,0,0,0)\}
   \ \cup\ \{(b,c,1,y):(b,c,y)\in R\}.
\]
This is a single computably enumerable condition, so the normalized
circuit applies. Adjoin $a\ell_i=x_i^2$ for $0\le i\le2$, $as=0$
and the equation for $s^2$ from Theorem~\ref{s:output}. Take the
marking functionals
\[
 L_e=a+s+3(x_0-e x_2),\qquad
 R_t'=a+s+3(x_1-t x_2).
\]
As before $B$ reads $y$ and all extra coordinates are ignored.
If $a=0$, all $x_i$ vanish and $s$ supplies every common degree
except $\pm1$. If $a\ne0$, then $s=0$ and any prime dividing $a$
divides every $x_i$. A unit evaluation therefore forces $|a|=1$.
A positive unit forces $a=1$ by reduction modulo three.

The two exceptional tuples give the promised maps for the two
sides. Neither can simultaneously give unit evaluations on the
two sides. A tuple with $x_2=1$ gives both prescribed degrees
one exactly when $b=e,c=t$. This proves the degree assertions,
including existence for each allowed output, by
Theorem~\ref{g:real}. The estimate for the fixed sphere $B$,
followed by the diagonal argument in Theorem~\ref{s:output},
proves the last assertion.
\end{proof}

For $2\le p\le4$ the separation also holds for exact
parametrizations on disjoint representatives. The two individual
maps in the theorem need not equal the parametrizations everywhere.
Proposition~\ref{s:capacity} allows them to be corrected separately
at arbitrarily small additional cost. Neither can be corrected
simultaneously on a negative pair.

\begin{corollary}[A weighted family of faces]\label{s:decorated}
Let $\mathcal K$ be as in Theorem~\ref{a:faces} and let
$W\subseteq\mathcal K\times\Z$ be computably enumerable, projecting
onto $\mathcal K$. There is a realization with one further sphere $B$
such that the degrees on $B$ available subject to evaluations equal to $+1$ on
a nonempty finite set $E$ are exactly
\[
    \{y:\text{some }F\supseteq E\text{ satisfies }(F,y)\in W\}.
\]
\end{corollary}
\begin{proof}
In the proof of Theorem~\ref{a:faces}, require the padded coefficient
tuple of $\prod_{v\in F}(T-v)$ together with a new coordinate $y$
to arise from $(F,y)\in W$. This is still a computably enumerable
condition. None of the added terms in the marking depends on $y$.
Nonemptiness of $E$ forces the normalization $a=1$, and the evaluations
equal to $+1$ occur precisely at the roots of that polynomial. Take $B$
dual to $y$. The converse follows by realizing the circuit witnesses
for the chosen pair. The restriction $E\ne\varnothing$ excludes the
zero solution, which could otherwise introduce an unprescribed
output.
\end{proof}

In particular if each maximal face of a pure complex carries one
integer, that integer is forced by simultaneous degree one on the
whole face. For $p\ge2$, if finitely many such maximal faces have
outputs $y_j$, the largest of their degree-constrained energy
infima is at least $c_p(\max_j |y_j|)^{p/2}$, by the area bound
for the fixed auxiliary sphere $B$ in Proposition~\ref{s:capacity}.
The constant depends on the metric and on $B$. The
output on a smaller face can vary as the containing face varies.

\section{Positive maps and a sharp multiplicativity bound}
\label{s:operators}

Let $X$ be a compact metric space, $A$ a nonempty closed subspace,
and $b:A\to S^2$ continuous. Put $q:C(X)\to C(A)$ for restriction,
and $b^*f=f\circ b$. All these function spaces are complex. A unital
positive linear map $T:C(S^2)\to C(X)$ can assign a probability
distribution on the target to each point of $X$. We ask how close
to multiplicative it can be while accurately representing $b$.

For an integer $m\ge1$ use the entrywise action $T_m$ on matrix
functions. Norms are suprema of operator norms. Define
\[
 \begin{split}
 E_m(T)&=\|q_m T_m-(b^*)_m\|,\\
 D_m(T)&=\sup_{\|F\|,\|G\|\le1}
             \|T_m(FG)-T_m(F)T_m(G)\|.
 \end{split}
\]
Thus $E_m$ tests the entire matrix unit ball. Uniform proximity
of two points of $S^2$ need not give proximity for this norm.

\begin{theorem}[Optimal restriction and product errors]\label{s:trade}
Each of $E_m(T)$ and $D_m(T)$ is independent of $m$. Denote them
by $E(T)$ and $D(T)$. For $0\le\epsilon\le2$, the minimum of
$D(T)$ subject to $E(T)\le\epsilon$ is zero when $b$ extends, and
otherwise equals
\[
 \begin{cases}
  1,&0\le\epsilon\le1,\\
  \epsilon(2-\epsilon),&1\le\epsilon\le2 .
 \end{cases}
\]
These assertions hold also when the two errors are tested at all
matrix sizes simultaneously.
\end{theorem}

\subsection{Defect of integration}

By the representation theorem for positive functionals
\cite[Theorem~17.3]{s:bass}, applied to real functions and then
complexified, there are probability measures $\mu_x$ on $S^2$ with
\[
                 Tf(x)=\int_{S^2} f\,d\mu_x .
\]
Continuity means precisely weak continuity of this family. Integrating
positive matrices preserves positivity at every size. At a boundary
point $a\in A$, cancellation of the common mass gives
\[
 \|\mu_a-\delta_{b(a)}\|_{\mathrm{var}}
                =2(1-\mu_a(\{b(a)\})).
\]
Here the variation is the full mass of the absolute measure. This
bounds the matrix test by the triangle inequality, and scalar tests
times the identity approach it. Indeed use the function equal to one
at $b(a)$ and minus one elsewhere, approximated by continuous
contractions using shrinking balls at $b(a)$. Hence
\begin{equation}\label{s:boundary}
 E_m(T)=2\sup_{a\in A}(1-\mu_a(\{b(a)\})).
\end{equation}

\begin{lemma}\label{s:atom}
For any probability $\mu$ on a compact metric space, put
$p=\sup_y\mu(\{y\})$. At every matrix size the defect of
integration against $\mu$ is
\[
                 d(\mu)=1-\max(0,2p-1)^2 .
\]
\end{lemma}

\begin{proof}
Write $\mathbb E$ for expectation. For matrix contractions $F,G$,
test the covariance
$\mathbb E(FG)-(\mathbb EF)(\mathbb EG)$ against unit vectors
$u,v$. The resulting absolute matrix coefficient is bounded by
Cauchy--Schwarz by the product of the standard deviations of
$F^*u$ and $Gv$. For a vector function $Z$ in the unit ball,
\[
  \mathbb E\|Z-\mathbb E Z\|^2
           =\min_c \mathbb E\|Z-c\|^2\le1.
\]
If $p>1/2$, there is a unique point $w$ of mass greater than
$1/2$, and its mass is $p$. Taking $c=(2p-1)Z(w)$ improves the
upper bound for either variance to
\[
             p(2-2p)^2+(1-p)(2p)^2=4p(1-p).
\]
This proves the required upper bound for the covariance.

For the lower bound take $F=fI$, $G=\bar f I$, so the defect tested
is the variance of a scalar contraction. When $p>1/2$ use the
function one at $w$ and minus one elsewhere. Its variance is
$4p(1-p)$. When $p\le1/2$, fix $\eta>0$. Each point has an open
neighborhood of mass at most $1/2+\eta$, by continuity of measure
for decreasing sequences of balls. Take a finite subcover and make
it disjoint by subtracting preceding members. The resulting Borel
partition has piece masses $l_1,\dots,l_r$ with maximum
$L\le1/2+\eta$.

Choose complex phases on the pieces so their mean has modulus
$\max(0,2L-1)$. To justify this choice, the attainable lengths of
a sum of planar vectors with given lengths form an interval by
connectedness. Appending a length $a$ to a list with attainable
interval $[l,h]$ changes that interval to
\[
            [\max(0,l-a,a-h),h+a].
\]
Induction gives minimum $\max(0,2L-\sum l_i)$ and maximum
$\sum l_i$. Thus our phase function has variance at least
$1-4\eta^2$.

All finite-valued test functions just used can be approximated in
$L^2(\mu)$ by continuous contractions. Retain compact subsets of
each piece losing arbitrarily little measure, give these compact
sets disjoint open neighborhoods, and sum continuous cutoffs
supported there multiplied by the prescribed values. The resulting
contractions have variances converging to the desired variance.
Taking $\eta$ down to zero completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{s:trade}]
We can interchange the supremum over $x$ with both function
suprema. Thus $D_m(T)=\sup_x d(\mu_x)$ at every $m$. Suppose
$D(T)<1$. The unique atom with mass greater than $1/2$ in each
$\mu_x$ gives a continuous map $r:X\to S^2$. In fact, for every
open neighborhood of $r(x)$ take a continuous cutoff supported
there, equal to one at $r(x)$ and between zero and one. Its integral
remains above $1/2$ nearby, forcing the nearby large atoms into
that neighborhood.

If $b$ has no extension there is some $a\in A$ with
$r(a)\ne b(a)$. The mass $p$ at $r(a)$ satisfies
\[
    1/2<p\le 1-\mu_a(\{b(a)\})\le\epsilon/2 .
\]
This is impossible for $\epsilon\le1$. For $\epsilon>1$ we have
$D(T)\ge4p(1-p)\ge\epsilon(2-\epsilon)$, since $4p(1-p)$ decreases
on $[1/2,1]$. If $D(T)=1$ the same lower bounds are immediate.

For attainment when $b$ has no extension, extend the three
coordinates of $b$ to continuous real functions on $X$ by Tietze's
theorem. Normalize the vector to get $b_0:U\to S^2$ on an open
neighborhood of $A$. Choose a continuous cutoff $0\le\chi\le1$
supported in $U$ and equal to one on $A$. For fixed $z\in S^2$
let
\[
 \nu_x=\chi(x)\delta_{b_0(x)}+(1-\chi(x))\delta_z,
\]
using $\delta_z$ off $U$. This weakly continuous family has zero
boundary error and defect at most one. For $1\le\epsilon\le2$ use
instead
\[
           \mu_x=(1-\epsilon/2)\nu_x+(\epsilon/2)\delta_z .
\]
Its boundary error is at most $\epsilon$ and the mass at $z$ is at
least $\epsilon/2$, yielding the required defect by
Lemma~\ref{s:atom}. When $b$ extends, point masses at an extension
give zero errors throughout.
\end{proof}

There is also a sharp direct stability estimate. If $D(T)<1$,
the map $r$ in the proof satisfies, at every matrix size,
\[
  \|T_m-(r^*)_m\|
          =1-\sqrt{1-D(T)} .
\]
Indeed the pointwise distance to a point mass is minimized by the
largest atom. Formula~\eqref{s:boundary} applied with $A=X$ and
$b=r$ gives the equality after solving $d=4p(1-p)$ for $p>1/2$.
No other continuous point selection can decrease this distance.
For a fixed positive number $\delta<1$ this turns a bound
$D(T)\le\delta$ into a quantitative bound on the closeness of $T$
to a homomorphism without making a choice of matrix size.

\subsection{Averages of finitely many evaluations}

For the rest of this section assume $A$ is a nonempty finite disjoint union
of marked spheres in $M$ and $b$ has degree one on each. The
inclusion is a cofibration. Suppose that for each integer $n\ge2$
there is a map $g_n:M\to S^2$ of common restriction degree $n$.
Use one mark at a time in Theorem~\ref{a:single}. In
Theorems~\ref{a:faces} and \ref{s:pair} we may take any finite
nonempty selection of distinct marks, since their common degree-$n$
solutions work at every mark.

\begin{proposition}\label{s:averaging}
For each $n\ge2$ there is an exact positive lifting of $b^*$
given by equally weighting $n$ continuously varying \emph{unordered}
points of the target, allowing repetitions. For $n=2$ and a
nonextendible $b$, every such lifting has an antipodal pair
somewhere.

In contrast, fix $n\ge1$ and positive constants $w_j$ summing
to one. Among operators of the form
\[
                Tf(x)=\sum_{j=1}^n w_j f(r_j(x))
\]
with each labelled location $r_j:M\to S^2$ continuous, the least
boundary error is zero if $b$ extends, and $2\max_j w_j$ otherwise.
\end{proposition}

\begin{proof}
Let $\operatorname{SP}^n(S^2)$ be the quotient of $(S^2)^n$ by
permutations. Fix $z\in S^2$ and write
$j(v)=[v,z,\ldots,z]$, $\Delta(v)=[v,\ldots,v]$. In $\pi_2$
the diagonal into the product is the sum of the coordinate
inclusions. After passage to the quotient, all these inclusions
become $j$. Thus $\Delta$ represents $n[j]$, also represented by
$j$ after precomposition with a based degree-$n$ map. On every
component of $A$, $j g_n$ is therefore homotopic to $\Delta b$,
by classification of sphere self-maps by degree.
Homotopy extension gives $H:M\to\operatorname{SP}^n(S^2)$ equal
to $\Delta b$ on $A$. Averaging $f$ on this tuple is continuous
by the quotient property. If $n=2$ and no pair were antipodal,
normalizing the vector sum of its two points would extend $b$.

For labelled locations in a negative instance, each $r_j$ fails
to equal $b$ at some point of $A$. There the error is at least
$2w_j$ by \eqref{s:boundary}. To attain this bound take disjoint
closed disks $D_j$ in the \emph{target} sphere. There exists
$\psi_j:S^2\to S^2$ which fixes the complement of the interior of
$D_j$ pointwise and maps $D_j$ into that complementary closed
disk. For instance extend the boundary map by coning in a
parametrization of the complementary disk. Thus $\psi_j b$ is
nullhomotopic on the entire union, and extends over $M$ by
homotopy extension from a constant map. Use such extensions as
$r_j$. At each $a\in A$ at most one location differs from $b(a)$.
This proves the matching upper bound. In a positive instance take
every $r_j$ equal to one extension.
\end{proof}

Thus increasing the number of labels drives the boundary error of
equal-weight averages down to zero, though no finite labelled
average attains zero when $b$ fails to extend. Two unlabelled points
already attain zero. This distinction uses the full unit ball of
continuous functions. For a fixed finite list of uniformly
continuous test functions the point-mass distance need not be two.

\section{Pure states, forced mixing and measurement visibility}
\label{s:quantum}

Use the same finite union of parametrized spheres and the prescribed
degree-one restrictions $b:A\to S^2$. Regard the unit sphere as
the pure states of a qubit. In this section a family of matrices
is continuous in the ordinary finite-dimensional norm topology.
The underlying manifold is a parameter space. The constructions
require neither an infinite system nor a locality assumption on
Hamiltonians.

\subsection{A filling estimate in the ball}

Write $\overline B^3$ for the closed Euclidean unit ball. To a
vector $v=(v_1,v_2,v_3)$ assign the matrix
\[
 \rho(v)=\frac12
 \begin{pmatrix}
  1+v_3&v_1-\mathrm i v_2\\
  v_1+\mathrm i v_2&1-v_3
 \end{pmatrix}.
\]
Every Hermitian matrix of trace one occurs uniquely, and its
eigenvalues are $(1\pm |v|)/2$. Positivity is equivalent to
$|v|\le1$. Rank one then means $|v|=1$. We use the full trace
norm, so $\|\rho(v)-\rho(w)\|_1=|v-w|$. Orient the model sphere
using its identification with the complex projective line of
rank-one projections. This convention fixes the sign of all
degrees below.

\begin{lemma}[Radial projection with boundary error]\label{s:ball}
Assume $A\subset X$ is a cofibration, $X$ is compact, and
$b:A\to S^2$ does not extend to $X$. For a continuous
$v:X\to\overline B^3$ satisfying
$\sup_A |v-b|\le\epsilon$ with $0\le\epsilon\le2$ we have
\[
                 \min_X |v|\le r_\epsilon:=\max(0,\epsilon-1).
\]
For $0\le\epsilon<1$ the image contains the closed ball of radius
$1-\epsilon$ about zero. For $\epsilon=0$ it is the entire unit ball.
\end{lemma}

\begin{proof}
If the minimum were greater than $r_\epsilon$, the normalized
map $v/|v|$ would exist and could never be antipodal to $b$ on $A$.
Indeed at an antipodal point $|v-b|=1+|v|>\epsilon$. Straight
interpolation followed by normalization gives a boundary homotopy
to $b$. The cofibration would give an extension.

For a point $w$ with $|w|<1-\epsilon$, each segment between
$v(a)$ and $b(a)$ lies at distance at most $\epsilon$ from
$b(a)$, and so avoids $w$. If $v$ omits $w$, project from $w$
along rays to $S^2$. Projecting the segments gives a homotopy
of the resulting boundary map to $b$, again impossible. Compactness
of the image includes the limiting sphere.
\end{proof}

For instance, the positive maps of Theorem~\ref{s:trade} give
$v(x)=\int s\,d\mu_x(s)$. They satisfy $|v(a)-b(a)|\le E(T)$.
An atom of mass $p>1/2$ forces $|v(x)|\ge2p-1$, so that
\[
          1-|v(x)|^2\le d(\mu_x).
\]
At exact boundary values a nonextendible $b$ forces \emph{every}
such family to have barycenters filling the ball. The central
barycenter forces defect one. This recovers the lower bound in
Theorem~\ref{s:trade} on cofibration pairs from three scalar
coordinate functions and Lemma~\ref{s:atom}. The full proof there
works even without the cofibration hypothesis.

\subsection{A constant spectral gap}

For a pure state of $\C^2\otimes\C^k$ write $P$ for the orthogonal
rank-one projection onto its ray. The Hamiltonian $I-2P$ has
simple ground state at $-1$ and spectral gap two. Write $\rho_P$
for its reduced state on the first factor, obtained by tracing over
$\C^k$. Define the entropy in bits by
\[
 S(\rho)=-\operatorname{tr}(\rho\log_2\rho),\qquad
 H_2(q)=-q\log_2 q-(1-q)\log_2(1-q),
\]
with $0\log_2 0=0$. Thus $S(\rho(v))=H_2((1+|v|)/2)$ decreases
as the radius increases.

\begin{theorem}[Entanglement with prescribed qubit values]\label{s:entropy}
For $M,A,b$ as in Proposition~\ref{s:averaging}, take any
$k\ge2$. Over continuous pure projectors $P$ on $M$ with
$\sup_{a\in A}\|\rho_{P(a)}-\rho(b(a))\|_1\le\epsilon$,
$0\le\epsilon\le2$, one has
\[
 \min_P\,\max_{x\in M} S(\rho_{P(x)}) =
 \begin{cases}
  0,& b\text{ extends},\\
  1,& b\text{ does not extend and }\epsilon\le1,\\
  H_2(\epsilon/2),& b\text{ does not extend and }\epsilon\ge1 .
 \end{cases}
\]
In the exact case every negative instance forces every qubit
density matrix to occur in every completion.
\end{theorem}

\begin{proof}
Lemma~\ref{s:ball} proves all lower bounds. For a positive instance
use the extended pure state tensored with a fixed ancillary ray.
For a negative instance and $\epsilon\ge1$ take a constant vector
$v$ of length $\epsilon-1$. The distance to every boundary pure
state is at most $\epsilon$. A purification in two ancillary
dimensions is obtained by taking a unit eigenbasis $u_1,u_2$ of
$\rho(v)$ with eigenvalues $\lambda_1,\lambda_2$ and the ray of
$\sqrt{\lambda_1}u_1\otimes e_1+\sqrt{\lambda_2}u_2\otimes e_2$.

For $\epsilon\le1$ it suffices to obtain some exact completion.
Use the map to unordered pairs given by Proposition~\ref{s:averaging}.
For a pair of rays represented by unit vectors $\xi,\zeta\in\C^2$
take the ray of
\[
           \xi\otimes\zeta+\zeta\otimes\xi
                     \ \in\ \C^2\otimes\C^2 .
\]
Its squared norm before normalization is
$2+2|\langle\xi,\zeta\rangle|^2$. Exchanging factors or changing
the two phases preserves the ray, so the map from the symmetric
product is continuous. Embed the second factor isometrically in
$\C^k$. On repeated rays the first reduced state is the given pure
state. This constructs the required completion without a global
choice of eigenvector.
\end{proof}

For this symmetric construction, put $c=|\langle\xi,\zeta\rangle|$.
The Bloch vector of the equally weighted average of the two original
pure states has length $c$, by computing its purity. After adjusting
phases to make the inner product real and nonnegative, take the
orthogonal directions of $\xi+\zeta$ and $\xi-\zeta$ as a basis.
The two nonzero candidates for Schmidt coefficients of the normalized
sum are proportional to $1+c$ and $1-c$. Thus the reduced state has
eigenvalues
\[
          \frac12\pm\frac{c}{1+c^2}.
\]
At $c=1$ the same formula follows by continuity. At $c=0$ the
original unordered pair is antipodal and the entanglement is exactly
one bit. The same pair which prevents a continuous choice of a
normalized vector sum therefore forces maximal mixing in this
construction.

\subsection{Prescribing the entire ground ray}

In Theorem~\ref{s:entropy} only the reduced state is tested. We
now strengthen the exact boundary condition to prescribe a fixed
ancillary vector. Assume the marks are from
Theorem~\ref{a:single}, Theorem~\ref{a:faces} or
Theorem~\ref{s:pair}. In each case there is a first-block
coordinate with coefficient one on every mark in the family.
For Theorem~\ref{a:single} take the coordinate $r$ of its quadratic
evaluation, and in the two other cases take $a$.

\begin{proposition}\label{s:three}
Under these marking hypotheses, the map $b$ into a specified
projective line extends to a map
$F:M\to\C P^2$. If $b$ does not extend to the line itself, then
every such $F$ is surjective, and for the hyperplane class $u$
one has $F^*(u^2)\ne0$.
\end{proposition}
\begin{proof}
Map the sphere of the indicated coordinate in the auxiliary
four-complex of Theorem~\ref{g:real} by degree one to the line
and send every other sphere to the base point. All four-cells
extend, since the fibration $S^1\to S^5\to\C P^2$ gives
$\pi_3(\C P^2)=0$. Pull back along the map from $M$ to the
complex. On each marked sphere this has the same class as the
prescribed map into the line, since $\pi_2(\C P^2)$ is detected by
$u$. Homotopy extension imposes the exact restrictions.

Conversely $x=F^*u$ evaluates to one on every mark. If $x^2=0$,
the pairing identities of Theorem~\ref{g:real} force its projected
first block to satisfy all homogeneous equations. There is then
an actual sphere map with this projected block, and its evaluations
are unchanged because the marks ignore the auxiliary block. It gives
the forbidden extension after homotopy extension. Finally the
complement of any point in $\C P^2$ retracts by linear projection
to a projective line, so the square of the hyperplane class
vanishes there. This proves surjectivity.
\end{proof}

In particular fix a unit $w\in\C^k$ and impose
$P(a)=\rho(b(a))\otimes ww^*$ on $A$. A three-dimensional
subspace containing $\C^2\otimes w$ gives a completion by
Proposition~\ref{s:three}. The entropy minimum at $\epsilon=0$
is unchanged. With only two levels a nonextendible $b$ instead
forces every continuous Hermitian completion of
$I-2\rho(b)$ to have a repeated eigenvalue somewhere. Otherwise
the lower spectral projection would extend $b$. In three levels,
for smooth completions in Proposition~\ref{s:three}, the inverse
image of every regular value in a negative instance is an oriented
closed surface representing the nonzero class dual to $F^*(u^2)$,
by naturality of the Thom class. Surjectivity alone would not have
given this homological conclusion.

\subsection{Families of measurements at fixed visibility}

We now use a different way to test a prescribed qubit ray. It will
control the strength of a fixed measurement. The following calculation
allows a tolerance in the visibility of the measurement and retains
an exact boundary condition on the control.

Let $D=(D_{a|j})$ be a tuple of $d$-outcome measurements on a
finite-dimensional Hilbert space $H$, with $j=1,\ldots,m$ indexing
settings. The effects $D_{a|j}$ are positive semidefinite and
$\sum_a D_{a|j}=I$ for each setting. A parent measurement is a family
of positive operators $G_{\mathbf a}$ summing to $I$, indexed by one
outcome for each setting. Define the generalized visibility $\eta(D)$
as the largest $\alpha\in[0,1]$ for which a parent has
\[
              \sum_{\mathbf a:\,a_j=a}G_{\mathbf a}
                         \ \ge\ \alpha D_{a|j}
                  \qquad\text{for all }a,j.
\]
Compactness gives attainment. A uniformly random outcome tuple
gives $\alpha=1/d$. At $\alpha=1$ each inequality is an equality
by summing over $a$, so visibility one means joint measurability.
These conventions agree with \cite{s:quant}.

Fix a tuple with $\alpha=\eta(D)<1$. For $0\le\lambda\le1$ and a
positive qubit contraction $C$ put
\[
 \begin{split}
 D(\lambda)_{a|j}&=\lambda D_{a|j}+(1-\lambda)I_H/d,\\
 D[C]_{a|j}&=D_{a|j}\otimes C+
                      (I_H/d)\otimes(I_2-C).
 \end{split}
\]
In an eigenbasis of $C$, the latter tuple acts as the direct sum of
the two noisy tuples with parameters given by its eigenvalues. The
unnormalized trace of $C$ is their sum, ranging from zero to two.
In particular $\operatorname{tr} C=1$ for a rank-one projection.
For $\alpha\le\tau<1$ define
\[
 \ell(\tau)=\min\{\lambda\in[0,1]:\eta(D(\lambda))\le\tau\}.
\]

\begin{lemma}\label{s:noise}
The visibility $\eta(D(\lambda))$ is continuous and nonincreasing.
For $\alpha\le\tau<1$,
\[
 \frac{\alpha(1-\tau)}{\tau(1-\alpha)}
    \le\ell(\tau)\le\frac{\alpha}{\tau},
 \qquad \ell(\alpha)=1.
\]
The condition $\eta(D[C])\le\tau$ is equivalent to
$\|C\|\ge\ell(\tau)$.
\end{lemma}
\begin{proof}
For $0\le\lambda<\mu\le1$, the tuple $D(\lambda)$ is a mixture
of $D(\mu)$ with weight $\lambda/\mu$ and the trivial uniform
tuple. Mix an optimal parent at $\mu$ and the uniform parent with
weights proportional to $(\lambda/\mu)/\eta(D(\mu))$ and
$1-\lambda/\mu$. Comparing marginals proves
\[
 \eta(D(\lambda))
    \ \ge\ \left(\frac{\lambda}{\mu\eta(D(\mu))}
                      +1-\frac{\lambda}{\mu}\right)^{-1}
    \ \ge\ \eta(D(\mu)).
\]
Conversely $D(\lambda)_{a|j}\ge(\lambda/\mu)D(\mu)_{a|j}$, giving
$\eta(D(\mu))\ge (\lambda/\mu)\eta(D(\lambda))$. These bounds
give continuity at every positive parameter. The first, with
$\mu=1$, gives continuity at zero. At $\mu=1$ the two bounds give
the asserted inequalities for $\ell(\tau)$ by solving for $\lambda$.
The visibility of a direct sum is the smaller visibility, by
compressing any feasible parent to each summand and conversely by
summing the two parents blockwise. Monotonicity now gives the
criterion on $C$.
\end{proof}

\begin{theorem}[Control of an incompatible tuple]\label{s:control}
For a compact metric cofibration pair $(X,A)$ with $A\ne\varnothing$
and $b:A\to S^2$, minimize $\max_{x\in X}\operatorname{tr} C(x)$
over continuous positive qubit contractions such that
\[
      C|_A=\rho\circ b,\qquad \eta(D[C(x)])\le\tau
                 \quad\text{for every }x\in X .
\]
The minimum is one if $b$ extends, and otherwise it is
$\max(1,2\ell(\tau))$. In particular at $\tau=\alpha$ the minimum
on negative instances is two, and every admissible family has
$C(x)=I_2$ somewhere.
\end{theorem}
\begin{proof}
The boundary trace gives the lower bound one. A sphere extension
supplies rank-one controls throughout. If the two eigenvalues of
$C(x)$ were everywhere distinct, its top spectral projection would
be continuous by the formula
\[
       \frac{C(x)-\lambda_{\min}(x)I_2}
            {\lambda_{\max}(x)-\lambda_{\min}(x)} .
\]
On $A$ it would give precisely the prescribed pure state. In a
negative instance the eigenvalues must therefore coincide somewhere.
Lemma~\ref{s:noise} forces both to be at least $\ell(\tau)$ there.

For attainment, write $l=\ell(\tau)$. Extend the boundary rank-one
projection to a rank-one projection $P(x)$ on a neighborhood $U$ of
$A$ by extending and normalizing the sphere coordinates as before.
Let $t:X\to[0,1]$ be one on $A$ and supported in $U$. Use
\[
 C(x)=
 \begin{cases}
  [l+(1-l)(2t-1)]P(x),& 1/2\le t\le1,\\
  lP(x)+l(1-2t)(I_2-P(x)),&0<t\le1/2,\\
  lI_2,&t=0 .
 \end{cases}
\]
This is continuous even at zero because the coefficient of $P$ in
the expanded second expression tends to zero. The operator norm is
at least $l$ throughout and the trace never exceeds $\max(1,2l)$.
\end{proof}

For the exact value $\alpha$, one can even choose a continuous
family of optimal parents. If $G$ is optimal for $D$ then
\[
        G_{\mathbf a}\otimes C(x)+
            d^{-m}I_H\otimes (I_2-C(x))
\]
is feasible at $\alpha$ for $D[C(x)]$ by comparing marginals. It
is optimal wherever $\eta(D[C(x)])=\alpha$. Thus the obstruction
can be detected in the control while a continuous optimal parent
exists everywhere.

\begin{corollary}[Triples with four outcomes]\label{s:triple}
Take the eight-dimensional projective triple attaining the
minimum from \cite[Theorems~1.2, 1.4 and 1.5]{s:quant}. Then the
controlled triples on $\C^{16}$ in Theorem~\ref{s:control} with
\[
              \tau=\alpha=(1+\cos(\pi/9))/3
\]
attain the universal minimum at every parameter. It is undecidable
whether the least worst trace is one or two on the single-sphere
family, and also on the two-sphere family of Theorem~\ref{s:pair}
with the universal halting graph. In the latter family both individual
boundary problems always have least worst trace one.
\end{corollary}
\begin{proof}
The cited result supplies the tuple and numerical minimum. The
boundary problem at this value is exactly the extension test by
Theorem~\ref{s:control}. Use Theorems~\ref{a:single} and
\ref{s:pair} respectively.
\end{proof}

Only the numerical specialization here uses the earlier sharp
measurement theorem. For example two noncommuting binary projective
measurements already give an incompatible tuple to which the control
theorem applies. Indeed a joint parent would have each effect
supported in the ranges of both corresponding projections, since
it is positive and dominated by each of them. Multiplying one
projection into the sum giving the other would pick out exactly
the common effect in either order, contradicting noncommutation.
The undecidability concerns continuous control within the specified
family. Testing one finite tuple at a fixed parameter is a different
problem.

\section{Common restrictions and continuous equilibrium selection}
\label{s:game}

A different consequence of simultaneous restriction is that the
obstruction can be read from a continuous choice of strategies in a
fixed-size game. This example separates three questions. Is there an
optimal equilibrium at each parameter? Can these equilibria be chosen
continuously? Can a continuous optimum be restored by one shared fair
bit? We give an exact regret formula, including a mechanism that deals
with the signs of degrees on disconnected boundary data.

\subsection{The parameter and the finite game}

Use a finite triangulation $K$ and a nonempty subcomplex $A$,
with a simplicial map $h:A\to\partial[-1,1]^3$. The cube boundary
is triangulated using its eight vertices. Radial projection identifies
it with our model sphere. Pass to one barycentric subdivision of
the pair so that $A$ is full, meaning that the vertices in $A$ of
each simplex, if any, span a face in $A$. Indeed a simplex of the
subdivision is a chain of faces, and its subchain in $A$ defines
a simplex of the subdivision of $A$.

At vertices $z$ in $A$ set $(t,b)=(1,h(z))$ and at all other
vertices set $(t,b)=(0,0)$. Extend both functions affinely on every
simplex. Here $b$ is a vector in the solid cube. Even after this
subdivision the vertex alphabet is finite in bounded dimension,
since the new $h(z)$ are averages of at most $\dim K+1$ original
cube vertices. For $t(x)>0$ normalize the barycentric coordinates
of $x$ belonging to $A$ by their sum $t(x)$ and discard the others.
This defines a point $\pi(x)$ of $A$, continuously on $t>0$ and
in the same closed simplex as $x$. Fullness and affinity give
\[
          b(x)=t(x)h(\pi(x)),\qquad \|b(x)\|_\infty=t(x).
\]
Define a positive semidefinite matrix
\[
       B(x)=2\left((1-t(x)^2)I_3+b(x)b(x)^{\mathsf T}\right).
\]
It has rank one on $A$ and is positive definite off $A$.
The following game therefore has rational piecewise quadratic
payoff entries in barycentric coordinates.

Two teammates each select an action $3d$, with
\[
          d\in{\cal D}=\{d\in\{-1,1\}^3:d_1d_2d_3=1\}.
\]
Their opponent chooses either the constant team score one or a
test giving the team score $a^{\mathsf T}B(x)c$ on actions $a,c$.
The teammates each receive half the score, the opponent its
negative. For any $v$ in the cube the probabilities
\[
                  \pi_d(v)=\frac{3+d\cdot v}{12}
\]
are nonnegative, sum to one, and give mean action $v$, since
$\sum d=0$ and $\sum dd^{\mathsf T}=4I_3$. Thus the action
simplex provides a continuous representation of every vector in
the cube.

A profile of independent mixed actions is a choice of three
probability vectors. Its regret is the largest gain available to a
player by unilaterally changing strategy. A correlated equilibrium
is a joint distribution of action recommendations under which no
player gains by changing action as a function of that player's own
recommendation. Continuity in either setting always refers to the
probabilities as functions of the parameter. A guaranteed score
$\delta$ means an expected team score at least $\delta$ at every
parameter.

\begin{theorem}[Exact regret and correlation]\label{s:game-thm}
Say that the boundary data admit a signed extension if $h$ extends
to $K$ after possibly replacing $h$ by $-h$ independently on each
connected component of $A$.
\begin{enumerate}
\item At every parameter there exists a pure Nash equilibrium of score one,
the maximum equilibrium score. A continuous equilibrium of score
zero exists on all of $K$.
\item For $0\le\delta\le1$, the minimum, over continuous independent
profiles guaranteeing $\delta$, of the largest regret on $K$ is
zero when there is a signed extension and exactly $\delta$ otherwise.
In the former case a continuous Nash equilibrium scores one
everywhere.
\item One fair bit shared by the teammates, hidden from the opponent,
together with private randomness gives a continuous correlated
equilibrium of score one. If there is no signed extension, every
continuous correlated equilibrium of score one has some parameter
where the joint teammate law has total variation distance at least
$1/324$ from the product of its marginals.
\end{enumerate}
\end{theorem}

\begin{proof}
At a fixed parameter the average test score over the four matching
pure pairs is $9\operatorname{tr} B\ge18$, since $\|b\|_2\ge t$.
Choose a matching pair with test score at least one and let the
opponent play the constant action. This is a pure Nash equilibrium.
No Nash equilibrium can score more than one by the opponent's
option of the constant action. A continuous equilibrium of score
zero uses uniform teammate strategies and the test. Neither
teammate can change the expected test score against a zero mean.

Write $v,w$ for the teammate means in a continuous independent
profile. Its expected test score is $F=v^{\mathsf T}Bw$.
If $F>0$ everywhere, $m=(v+w)/2$ satisfies
\[
 m^{\mathsf T}Bm=F+\tfrac14(v-w)^{\mathsf T}B(v-w)>0.
\]
In particular $m$ never vanishes, and $m\cdot h$ on $A$ never
vanishes by the rank-one formula. Its sign is constant on each
component. Normalize $m$ in the maximum norm. On $A$ this map
is homotopic to the correspondingly signed $h$ by straight
interpolation followed by normalization, since the two endpoints
have positive inner product. Homotopy extension proves the
signed extension condition.

Conversely let $r:K\to\partial[-1,1]^3$ extend the signed data.
Precompose it with the continuous map moving $x$ toward $\pi(x)$
within its simplex by fraction $\min(1,2t)$, fixing the points
with $t=0$. Continuity across this last locus follows from the
displacement bound $2t\operatorname{diam}(K)$ in any fixed
Euclidean realization. The new $r$ is $\pm h(\pi(x))$ where
$t\ge1/2$. Use both teammate means equal to $r(x)$, with the
explicit probabilities above. Writing $s=h(\pi(x))$ where
$t\ge1/2$ gives
\[
    F=2\big((1-t^2)\|s\|_2^2+t^2\|s\|_2^4\big)\ge2.
\]
Elsewhere $F\ge2(1-t^2)\|r\|_2^2\ge3/2$. Playing the constant
action for the opponent therefore gives the asserted equilibrium.

If no signed extension exists, every continuous independent profile
has $F\le0$ somewhere. At that parameter the best gain for the
opponent is $P-\min(1,F)$ where $P$ is the actual expected team
score. This is at least $\delta$ for a profile guaranteeing
$\delta$. Uniform teammates with the opponent playing the constant
action with probability $\delta$ attain this worst regret. The
teammates have no gain from deviating.

For the correlated construction choose between two branches with
equal probabilities. In the first branch both teammates privately
sample the distribution for the mean
\[
                         v=\frac{b}{\max(t,1/2)}.
\]
In the second they use one fixed matching pure pair. The opponent
always receives the constant recommendation. Both branches have
nonnegative expected test score. For $t\ge1/2$ the first branch
gives at least two. For $t\le1/2$ the second gives at least
$2(1-t^2)\cdot27\ge81/2$. The opponent therefore cannot gain by
testing, and the teammates cannot affect a constant score.

Finally consider any continuous correlated equilibrium of score one
throughout a negative instance. Apply the necessity argument to
the continuous teammate marginal means. At some point the product
of the marginals gives expected test score at most zero. The true
joint law gives at least one by the opponent's available deviation
to testing regardless of recommendation. Each pure test score has
absolute value at most $162$, since each action has Euclidean norm
$\sqrt{27}$ and $\|B\|\le2(1-t^2+3t^2)\le6$. The difference of
expectations is at most $324$ times the total variation distance,
with the latter defined as half the $\ell^1$ distance.
\end{proof}

\subsection{Why disconnected marks do not spoil the reduction}

For connected $A$, signed extension is extension, since any global
minus sign can be undone. For disconnected data this can fail.
For example the two slices at the ends of $S^2\times[0,1]$
can carry maps of opposite degrees, whose signs can be adjusted
to make them homotopic. The arithmetic in our construction prevents
precisely this loss of information.

\begin{corollary}\label{s:signed}
On disjoint sphere representatives of any finite nonempty selection
of the marks of Theorem~\ref{a:faces} or Theorem~\ref{s:pair}, with
degree one on each, the signed extension criterion is equivalent to
ordinary extension. In particular there is a fixed six-manifold
with two affine families such that each individual game admits a
continuous equilibrium of score one, and the two-mark game admits
such an equilibrium exactly on a computably enumerable complete
set of pairs.
\end{corollary}

\begin{proof}
The two constructions both force $a\ne0$ and $s=0$ whenever
one degree has absolute value one. All evaluations are then
congruent to $a$ modulo three. In Theorem~\ref{a:faces} this uses
the equations forcing the added binomial coefficients' multiplier
coordinates to vanish. Since $1$ and $-1$ differ modulo three, all
signs in a signed solution agree. One antipodal map on the target
removes a common minus sign. Take the graph of the universal partial
function in Theorem~\ref{s:pair}.
\end{proof}

For effectiveness use Proposition~\ref{g:mark} to obtain the
marked union as an embedded subpolyhedron
and find simplicial maps of degree one to the triangulated cube
boundary. Subdivide and enumerate vertex maps, computing each degree
by simplicial homology. Simplicial approximation to orientation
preserving parametrizations guarantees termination. Subdividing
the ambient complex as well makes the construction relative to an
actual subcomplex. The same procedure for disjoint representatives
uses simultaneous general position and the finite search for their
triangulations. All games are then specified by finite data.
Through dimension five, on the input class of Theorem~\ref{g:low}
with $\dim A\le2$, one can decide the continuous score-one question
for this construction by testing each of the finitely many sign
assignments.

\section{Joint costs for the same marked data}
\label{s:joint}

We return to a smooth closed six-manifold with disjoint marked
spheres, a fixed metric, and exact smooth restrictions $b$ to
the unit sphere. The preceding problems admit a common quantitative
refinement. For a smooth qubit field, bounding the entropy away from
one keeps the two eigenvalues apart. How much energy does this cost
if the gap is fixed? The answer below uses the same $J_p$ as in
Proposition~\ref{s:capacity}. It also identifies which energy is
actually measured when a tuple of measurements carries the field.

\subsection{A prescribed separation of the two eigenvalues}

Use the Hilbert--Schmidt norm, with the ordinary unnormalized matrix
trace, in the functional
\[
                 {\cal F}_p(B)=\int_M |dB|_{\rm HS}^p\,dV .
\]
The derivative norm sums squared matrix norms over an orthonormal
frame of tangent vectors before taking the square root. For a
Hermitian two-by-two matrix write $\operatorname{gap}(B)$ for its
larger eigenvalue minus its smaller one. Fix $0<\gamma\le1$.
We consider two classes of smooth fields with
$B|_A=\rho(b)$ and $\operatorname{gap}(B)\ge\gamma$ everywhere.
\begin{enumerate}
\item The values are positive matrices of trace one.
\item The values are positive contractions of operator norm one.
\end{enumerate}
In the first case the gap condition is equivalent to the entropy
bound $S(B)\le H_2((1+\gamma)/2)$. In the second case the spectral
constraint is equivalent to $\operatorname{tr}B\le2-\gamma$ once the
norm is fixed. By Lemma~\ref{s:noise} the norm condition in this
second class is precisely the requirement for the controlled tuple
to have the visibility of the incompatible base tuple.

\begin{theorem}[Exact energy at a prescribed gap]\label{s:gap}
For each class above, if $0<p\le4$, the infimum is
\[
  \inf_B {\cal F}_p(B)
       =2^{-p/2}\gamma^p J_p(\mathbf i,\mathbf b).
\]
Either class is nonempty exactly when the boundary maps extend
to a common sphere map. For $p>4$ the right hand side remains
a lower bound.
\end{theorem}

\begin{proof}
For a field in either class write $B=\mu I_2+rP$, where $r$ is the
gap, $\mu$ the smaller eigenvalue and $P$ the top spectral projection.
All three are smooth since $r>0$. Put $P=\rho(f)$ with $|f|=1$.
This gives a smooth extension of the prescribed data. Differentiation
of $P^2=P$ shows that $dP$ is off-diagonal relative to the two
eigenspaces. Thus $d\mu\, I_2+dr\,P$ is orthogonal to $dP$. The
explicit two-by-two formula for $\rho$ yields
\[
        |dB|_{\rm HS}^2\ge r^2|dP|_{\rm HS}^2
                  =\tfrac12 r^2|df|^2.
\]
This proves the lower bound with the stated constant. Conversely
$B=\rho(f)$ is admissible in either class for every smooth exact
extension. Existence of a continuous extension suffices for a
smooth one by the smoothing and correction argument in
Proposition~\ref{s:capacity}.

Fix such an $f$. For $0<p\le4$ choose smooth cutoffs $\chi_j$
equal to one on $A$ with values in $[0,1]$, supported in disjoint
normal tubes about the components whose total volume tends to
zero, and satisfying
\[
                        \int_M |d\chi_j|^p\,dV\longrightarrow0 .
\]
These are the same ordinary or logarithmic radial cutoffs used
in Proposition~\ref{s:capacity}. Set $r_j=\gamma+(1-\gamma)\chi_j$.
Use, respectively,
\[
    B_j=\tfrac{1-r_j}{2}I_2+r_jP,\qquad
    B_j=(1-r_j)I_2+r_jP .
\]
Both have gap $r_j$ and give $P$ on $A$. Off the tubes their
derivatives are $\gamma dP$. Inside the tubes the contribution
is bounded by a constant times the integral there of
$|dP|^p+|d\chi_j|^p$, tending to zero. The scalar estimate
$(x+y)^p\le\max(1,2^{p-1})(x^p+y^p)$ for $x,y\ge0$ suffices also
when $p<1$. Taking the limit and then the infimum over $f$
gives the reverse bound.
\end{proof}

The energy in the first class refers to the reduced density matrix.
Every continuous field of such matrices admits a continuous pure-state
realization with a two-dimensional ancilla. Regard its positive
square root, a continuous matrix by uniform polynomial approximation
to the scalar square root, as a vector in $\C^2\otimes\C^2$ using
its rows and columns. Its squared norm is the trace of the density
matrix, and its partial trace on the second factor recovers the
original matrix. This observation imposes no fixed ancillary ray on
the boundary. It makes no estimate for derivatives of a purification
at a zero eigenvalue.

In the second class one can measure the energy of the complete
tuple. Give the list of all effects the direct-sum Hilbert--Schmidt
metric, and put
\[
                 K_D^2=\sum_{a,j}\|D_{a|j}-I_H/d\|_{\rm HS}^2 .
\]
Differentiating each controlled effect and using multiplicativity
of the Hilbert--Schmidt norm on tensor products gives exactly
\[
         \int_M |d(D[B])|_{\rm HS}^p\,dV=K_D^p {\cal F}_p(B) .
\]
An incompatible tuple has $K_D>0$. The infimum for controlled
tuples at the original visibility with trace of the control at
most $2-\gamma$ is therefore $K_D^p$ times the value in
Theorem~\ref{s:gap}, throughout the stated range.

\begin{corollary}\label{s:jointcost}
On the two affine families in Theorem~\ref{s:pair} for the graph
of the universal partial function, fix $2\le p\le4$ and
$0<\gamma\le1$. The two individual minimization problems in either
class have uniformly bounded infima on each side separately. The
joint problem is feasible precisely on the halting pairs. On these
pairs its infima have no total computable upper bound. The same
is true for the energy of controlled effects at fixed visibility
for any incompatible base tuple.
\end{corollary}

\begin{proof}
Combine the positive constant in Theorem~\ref{s:gap} with
Proposition~\ref{s:capacity} and Theorem~\ref{s:pair}. Multiplication
by a fixed positive constant preserves the impossibility of a
computable bound, by enlarging a putative bound by some fixed
integer greater than the reciprocal.
\end{proof}

For these same boundary values there is always an exact positive
lifting of the restrictions, a pure-state Hamiltonian with gap two,
and a continuous optimal parent within the controlled measurement
construction. The extra conditions tested by extension are,
respectively, a strict defect bound below one, avoidance of maximal
qubit entropy, and avoidance of a scalar qubit control. The full
Hamiltonian gap and the eigenvalue separation of the reduced qubit
are distinct constraints. The first can remain fixed even at a
point where the second vanishes.

\subsection{Partial success on finite families}

The face realization permits a finite optimization question on
one manifold. Fix an enumerable complex $\mathcal K$ as in
Theorem~\ref{a:faces}, a finite nonempty set of indices $V$,
disjoint representatives there, and maps $b_i$ of degree one.
For each mark give a nonnegative rational weight $w_i$.
Consider a single unital positive map $T:C(S^2)\to C(M)$ of
defect $D(T)<1$. A mark is successful when the restriction error
on it is at most one. Then
\begin{equation}\label{s:weight}
 \max_T\ \sum_{i\ \mathrm{successful}} w_i
        =\max_{\substack{F\subseteq V\\F\in\mathcal K}}
                                    \ \sum_{i\in F}w_i .
\end{equation}
In fact the unique large atom from Theorem~\ref{s:trade} equals
$b_i$ on every successful mark, since the mass at the target is at
least $1/2$. All successes thus form a face. Conversely for any face
choose a common extension on it and the associated multiplicative
operator. It succeeds at every index of that face. Nonnegative
weights prove equality, including attainment.

The very same maximum is obtained with a continuous qubit density
field whose gap is everywhere positive, declaring success if its
trace-norm boundary error on that mark is at most one. A top
eigenprojection exists everywhere and gives a sphere map. On a
successful mark its direction cannot be antipodal to the prescribed
one by the calculation in Lemma~\ref{s:ball}. Thus a homotopy on
the disjoint union imposes the successful data simultaneously.
Pure extensions realize the reverse inequality.

For a concrete example, take all singletons and a computably
enumerable graph as the two-element faces. With two requested
vertices and weights one, both maxima in \eqref{s:weight} and its
qubit version are two on edges and one on nonedges. Every requested
vertex by itself admits a perfect solution. The graph may have
undecidable adjacency. With more vertices one can ask for the
least number of such fields whose success sets cover the requests.
For either notion of success this number equals the minimum number
of faces covering $V$, by the same two implications. In the graph
case it is $|V|-\nu$, where $\nu$ is the largest size of a matching
in the induced graph. Indeed after assigning each vertex to just
one covering face, the remaining pairs are disjoint, while a
maximum matching and the uncovered singletons give a cover.

\section{Signed degree sums and finite graph multicoloring}
\label{s:labels}

The last covering problem asked for a perfect degree-one solution
on each selected marking in at least one field. We now change the
rule. At each mark we allow contributions from several maps and
ask that they sum to one. On the original manifold, degrees three
and minus two alone would always suffice. We impose conflicts
between marks and compute the resulting cost exactly.

\subsection{A finite counting rule}

Take the boundary of the octahedron with vertices
$\pm e_1,\pm e_2,\pm e_3$ and orient it so $(e_1,e_2,e_3)$ is a
positive face. On a triangulated space $X$ call a vertex labelling
by $\{\pm1,\pm2,\pm3\}$ legal if no edge has opposite labels.
Equal labels are allowed. Such a labelling defines a simplicial
map to the octahedral sphere, since every simplex maps into one
face. Given integral simplicial two-cycles $z_i$, let $d_i$ be
the signed count on $z_i$ of triangles with labels $+1,+2,+3$
in some order, multiplying the permutation sign by the chain
coefficient. This is the evaluation of the pullback of the
positive generator on $z_i$. Indeed the image cycle is a multiple
of the fundamental chain, and its coefficient on the chosen face
is this count.

Allow an arbitrary common depth of barycentric subdivision of $X$,
subdividing all specified cycles as well. The cost $C$ is the least
number $q$ of legal labellings at some such depth for which
\[
                       \sum_{j=1}^q d_i^{(j)}=1
                          \quad\text{for every }i .
\]
If this is impossible take $C=+\infty$. By simplicial approximation
\cite[Section~2.C]{g:hat}, the same minimum results if we use
continuous maps to $S^2$ and their homology evaluations. A fixed
finite list of maps admits homotopic simplicial approximations
at every sufficiently large common depth. The conclusion holds
also with any restriction on the lists of integer evaluations.

For a finite nonempty simple graph $G=(V,E)$ and positive integer
demands $b_i$, the multicoloring number $\chi(G,b)$ is the least
number of colors needed to assign $b_i$ distinct colors to each
vertex $i$, with disjoint color sets on adjacent vertices.

\begin{theorem}\label{s:colors}
For each such $G$ there is a six-dimensional finite simplicial
complex $X_G$ with one cycle $z_i$ at each vertex depending
quadratically on integers $e_i,t_i\ge0$, such that
\[
       C=\chi(G,b),\qquad
       b_i=\begin{cases}
            1,&t_i\in W_{e_i},\\
            2,&t_i\notin W_{e_i}.
           \end{cases}
\]
Here $(W_e)$ is the universal enumeration from
Theorem~\ref{a:single}. The cost stays the same when each individual
contribution is required to belong to $\{0,1,3,-2\}$.
\end{theorem}

\begin{proof}
Fix a triangulation of the manifold $M$ from Theorem~\ref{a:single}
and let $K$ be its two-skeleton, with a chosen vertex as base point.
In $M^V$ take
\[
          X_G=\bigcup_{i\in V} M_i
                      \ \cup\
                \bigcup_{\{i,j\}\in E}(K_i\times K_j),
\]
where the subscripts indicate active coordinates and the others
stay at the base point. Ordered product triangulations restrict to
compatible triangulations of these blocks. The added products have
dimension four. Use the quadratic marking at $(e_i,t_i)$ on the
$i$-th axis, represented by the indicated linear combination of
fixed integral basis cycles. Only coefficients change when the
parameters vary.

For a single map $F:X_G\to S^2$ its nonzero contributions have
independent support in $G$. For an edge $\{i,j\}$ represent the
two homology marks by maps $s_i:S^2\to K_i$, $s_j:S^2\to K_j$
using cellular approximation on each manifold axis. Pull the
positive generator back along
\[
 S^2\times S^2\xrightarrow{s_i\times s_j}K_i\times K_j
                    \longrightarrow X_G\xrightarrow{F}S^2 .
\]
The result is $d_i u+d_j v$ for the two factor generators. To
check a coefficient, hold the other component fixed and move its
image to the base point along a path in its connected skeleton.
The square of the pullback is zero, so $2d_i d_j uv=0$. Since
$uv$ generates a copy of $\Z$ in degree four, $d_i d_j=0$.

Every vertex needs at least one nonzero contribution. On a negative
vertex, a single nonzero contribution would have to be one, excluded
on that axis. Hence at least two are needed there. Use the map
indices of nonzero contributions as colors, discarding surplus
colors at each vertex. This proves the lower bound.

Conversely, at a vertex with one assigned color use an axis map of
degree one on the marking. At a vertex with two assigned colors
use axis maps of degrees three and minus two, respectively. Rotate
their targets so the base vertex always maps to the same fixed
point. For each color apply its chosen maps on assigned axes and
constant maps on the others. On each edge piece at most one endpoint
uses this color, so extend by projection to that endpoint followed
by its map, or constantly if neither does. These definitions agree on
all overlaps. The resulting list of continuous maps gives the desired
labellings and uses only the four specified evaluations.
\end{proof}

\subsection{Replacing the complex by a manifold}

\begin{proposition}\label{s:colors-smooth}
For each fixed finite graph, Theorem~\ref{s:colors} holds on a
closed simply connected stably parallelizable smooth six-manifold
with free second homology and vanishing third homology.
\end{proposition}
\begin{proof}
Take one copy of the homogeneous system in
Theorem~\ref{a:single} per vertex. For every edge adjoin all
equations
\[
                         x_{i,r}x_{j,s}=0
\]
for every coordinate $r$ in the $i$-th block and every coordinate
$s$ in the $j$-th block. Realize the resulting finite list by
Theorem~\ref{g:real}. Place each quadratic marking entirely in the
dual of its own block. Since $\Z$ has no zero divisors, every
integral solution has nonzero blocks supported on an independent
set. Conversely any collection of block solutions supported on an
independent set gives a solution of the entire system by filling
other blocks with zeros. The evaluation spectrum projected to
each active block is thus unrestricted by the other active blocks.
The same multicoloring argument applies verbatim, and simplicial
approximation gives the counting formulation.
\end{proof}

For a fixed graph the cycles can again be chosen using fixed
homology representatives. For a sequence of growing graphs we use
the explicit product construction when a uniform combinatorial
input is needed. This avoids requiring a uniform procedure for
finding triangulations of the manifolds in
Proposition~\ref{s:colors-smooth}.

\subsection{Approximation and limiting costs}

On the explicit inputs, the predicate $C\le q$ is computably
enumerable by search over subdivision depths, using a finite search
at each depth. It is complete already for the one-vertex graph with
$q=1$. No total computable function of the input bounds the
subdivision depth needed by an optimal solution. Such a function
would permit finite minimization up to that depth and $2|V|$
labellings. Here one may use a fixed triangulation and cycle basis
on the one-vertex graph even for the lower bound.

The ordinary chromatic number $\chi(G)$ satisfies
\[
                   \chi(G)\le C\le2\chi(G).
\]
The lower bound discards extra colors and the upper bound duplicates
every color. Consequently there is a computable factor-two upper
estimate when $G$ is supplied. There is no computable estimate $B$
with $C\le B\le cC$ for any fixed $1\le c<2$, even if one uses
complete graphs and the same pair of parameters at every vertex.
For an $n$-vertex complete graph the costs are then $n$ or $2n$,
and comparison with $c'n$ for a fixed rational $c<c'<2$ would decide the input. No assertion
about polynomial running time is needed for either statement.

For comparison, in the product construction with manifold axes
as in Theorem~\ref{g:low}, marked embedded spheres and the restricted
rule $\{0,1,3,-2\}$, the optimum is computable. Test degrees one,
three and minus two separately on each axis. A degree-one solution
gives demand one. In its absence both degrees three and minus two
are required to sum to one, and one of each suffices. If either is
unavailable the problem is infeasible. The same independent-support
and projection arguments apply. This comparison concerns that
specified assembly of axes and products.

Finally take complete graphs on $0,\ldots,n-1$ and put the
parameters $(e,i)$ on axis $i$ for one fixed $e$. The demands add,
so
\[
       \frac{C_e(n)}{n}
          =2-\frac{|W_e\cap\{0,\ldots,n-1\}|}{n}.
\]
By the density characterization of Downey, Jockusch and Schupp
\cite[Theorem~5.13]{s:density}, as $e$ varies the set of existing
limits is exactly
\[
 \left\{2-r: 0\le r\le1,\
          \{q\in\Q:q<r\}\text{ is }\Pi^0_2\right\}.
\]
Here $\Pi^0_2$ refers to a universal followed by an existential
quantifier over a computable relation on integer codes. In particular
noncomputable limits occur. For example take a computably enumerable
noncomputable set $W$ and $r=\sum_{j\in W}4^{-j-1}$. Its strict
lower cut is computably enumerable and hence $\Pi^0_2$. If $r$
were computable one could recover each digit successively, since
the tail after digit $j$ is at most a third of $4^{-j-1}$. Thus
the limit can fail to be computable even though the graph sequence
is prescribed in advance and the marking coefficients are quadratic.

\typesection{VI}{What the constructions detect}
\section{Projective schemes in the cup product}\label{r:proj}

The arithmetic projection has a version which remembers more than a set of integer points. It records equations over the rationals, including their scheme structure. This gives another way of relating the present results to earlier constructions with lines on hypersurfaces.

\subsection{A scheme attached to a marked summand}

For a closed connected oriented six-manifold $M$ with torsion-free homology and a free direct summand $L\subset H^2(M;\Z)$ let $\mathcal V(M,L)$ denote the closed subscheme of $\mathbb P(L_\Q)$ defined by
\[
                \langle u^2v,[M]\rangle=0
                  \qquad(v\in H^2(M;\Z)).
\]
Here $u$ has variable coordinates in $L$; a basis of the testing lattice suffices. This construction is unchanged under an orientation change and is functorial under isomorphisms of integral cohomology rings carrying the summand to the summand. It need not be invariant under forgetting the summand. As a scheme it describes equations on cohomology. Its points over general coefficient algebras are not defined by mapping spaces.

\begin{theorem}\label{r:scheme}
Every projective scheme $W$ of finite type over $\Q$ occurs as $\mathcal V(M,L)$ on a simply connected closed stably parallelizable smooth six-manifold with $H_2$ free and $H_3=0$. One can arrange the following properties simultaneously.
\begin{enumerate}
\item Each rational point of $W$ corresponds to a line whose integral vectors in $L$ are all spherical. The primitive vectors on the line differ only by sign.
\item In the coordinates defining $L$, the projective directions of nonzero projections of integral spherical classes are precisely $W(\Q)$.
\item The equations of the full square-zero cone, given together with $L$, recover the scheme $W$ by taking the projective section on $L$. In particular the construction retains nilpotents in the defining scheme.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $W$ as a closed subscheme of projective space with homogeneous ideal generated by $f_j$ of degrees at most $d$, $d\ge1$. For the empty scheme take the ideal generated by all coordinates. In the degree-$d$ Veronese embedding, give a coordinate $X_\alpha$ to every monomial of degree $d$. The image of projective space is cut out by the quadratic binomials
\[
             X_\alpha X_\beta-X_\gamma X_\delta,\qquad
                       \alpha+\beta=\gamma+\delta.
\]
Indeed two products with the same total exponent can be transformed into one another by interchanging entries between blocks of $d$ letters. To obtain the desired first block, replace an excess letter by a missing one from a later block, and then proceed to the next block. Each interchange uses one of the displayed relations. Grouping a polynomial according to the total exponents of its monomials proves the kernel statement, so this proves equality of ideals.

The remaining relations in the Veronese ring are generated by the degree-$d$ multiples of the $f_j$. Each term of degree $kd$ in a homogeneous combination of the generators can be expanded into terms $f_j$ times monomials; split off $d-\deg f_j$ letters and group the rest into blocks of $d$. These degree-$d$ relations are linear in the $X_\alpha$. Replace each linear equation by its products with all coordinates. On every standard projective chart some coordinate is a unit in the corresponding trivialization, so the ideal sheaf is unchanged. The Veronese ring gives the same projective scheme as the original graded ring: on the opens of pure $d$th powers the degree-zero localizations coincide by multiplying numerator and denominator to adjust degrees. These opens cover both projective schemes. This also applies to the empty scheme.

Clear denominators in the quadratic list $Q$ and take $L$ to be the first block in Theorem~\ref{g:real}. For $u=(x,0)$ the pairings against the first block vanish, and those against the complementary block are $2Q_j(x)$. Over $\Q$ the factor two is a unit. Thus $\mathcal V(M,L)$ is exactly the embedded scheme just constructed. An integral representative of a rational point satisfies all the quadratics and yields a spherical class by that theorem. Conversely every spherical class projects to an integral solution. A rational line meets the lattice in a cyclic group generated by either primitive representative. This proves all assertions.
\end{proof}

\begin{example}\label{r:doublepoint}
Use $Q=x_1^2$ in two variables. The marked projective scheme is a double point supported at $[1:0]$. No integral degree vector sees the infinitesimal thickening. On the chart $x_0=1$ its coordinate ring is $\Q[t]/(t^2)$, and over the dual numbers a first-order displacement in $t$ satisfies the equation. Adding $x_0x_1=0$ gives the reduced point with the same rational points. The two examples illustrate the importance of retaining the equations rather than only their rational solutions.
\end{example}

\subsection{The full cone over a smooth section}

Suppose there are $n$ variables and $m$ equations. Let $\mathcal C$ be the projective square-zero scheme for the whole lattice of the constructed manifold. On the open $x\ne0$ projection to $[x]$ maps $\mathcal C$ to $W$. By~\eqref{g:gradient} the remaining equations are $J_Q(x)^{\mathsf T}z=0$. On each chart $x_i=1$ these are linear equations in $z$. If $W$ is nonempty and smooth of pure codimension $c$ in $\mathbb P^{n-1}$, the Jacobian has rank $c$ there. Indeed the derivative in the radial direction is zero on the affine cone by homogeneity, and the cotangent space on a projective chart has precisely the dimension of the smooth variety. Inverting a nonzero minor eliminates $c$ coordinates of $z$. The other rows impose no further relations, since the larger minors vanish on the reduced base. On chart intersections the changes of $z$ are linear, including the scalar for renormalizing $x$.

Consequently the open part is a vector bundle of rank $m-c$ on $W$, while $x=0$ has projective space $\mathbb P^{m-1}$ as its closed section, empty if $m=0$. For classes of reduced varieties in the Grothendieck ring and $\mathbb L=[\mathbb A^1]$ this gives
\begin{equation}\label{r:mot}
        [\mathcal C_{\rm red}]
           =[\mathbb P^{m-1}]+\mathbb L^{m-c}[W].
\end{equation}
For empty $W$ only the closed section remains. The same calculation on a finite partition by ranks, after reduction, applies to singular $W$. On each stratum use the actual Jacobian rank there. This is a computation of the square-zero equations, independent of the spin classification.

\begin{corollary}\label{r:nil}
Assume the example over $\Q$ of \cite{r:kzero}, namely smooth projective varieties $A,A'$ with $[A]-[A']$ nonzero of square zero. There are two marked manifolds of the same second Betti number and with equally ranked marked summands for which the two marked projective schemes have this difference. The differences of the full reduced projective square-zero schemes can be taken to have square zero as well.
\end{corollary}
\begin{proof}
The cited varieties are equidimensional with the same dimension. Use a common projective ambient dimension by adding linear coordinate equations, replaced by their quadratic products as before. Equalize the numbers of quadratics by repetitions or redundant zero equations; the latter merely add complementary coordinates, realized by $S^2\times S^4$ summands. The first difference is the prescribed one by Theorem~\ref{r:scheme}. Formula~\eqref{r:mot} makes the second difference $\mathbb L^{m-c}([A]-[A'])$, which has square zero. We do not cancel a power of $\mathbb L$ or infer nonvanishing of this second difference.
\end{proof}

\subsection{Lines and rational directions}

A smooth hypersurface $Y\subset\mathbb P^N_\Q$ gives a concrete example of Theorem~\ref{r:scheme}. The scheme $F_1(Y)$ of lines is projective: on a Grassmannian chart it is cut out by the coefficients of the defining form on a variable two-plane, and these equations glue as the zero scheme of the restriction of that form to the tautological bundle. All operations in the Veronese argument can be performed on this description by elimination in the Pl\"ucker coordinates. Thus the existence of a rational line is equivalent to the existence of a nonzero integral spherical vector in the designated summand $L$ of a six-manifold. It is equivalent also to nonzero projection of some spherical vector onto $L$ along the given complement. Without that designation, complementary vectors with $x=0$ supply an extraneous source of square-zero classes.

Conversely, applying the smooth hypersurface theorem of \cite{r:lines} to $\mathcal V(M,L)$ realizes that projective scheme as the entire scheme of lines on a smooth hypersurface, with universal line a product. This direction uses the stated earlier theorem. The reduction from a line problem to equations on a manifold just proved needs no universality assumption about lines. Neither direction identifies individual homotopy classes with lines.

\begin{proposition}\label{r:htpq}
In the presentation by integral quadratics and the designated summand, existence of a nonzero integral spherical class in that summand and rational polynomial solvability are computably many-one equivalent.
\end{proposition}
\begin{proof}
The easy reduction uses a finite disjunction of affine charts $x_i=1$ of the homogeneous equations. Each conjunction over $\Q$ can be combined by summing squares and the disjunction by multiplying the resulting polynomials on independent variables. For the opposite direction take the reduced affine zero locus $U$ of the input polynomial and a projective closure $X$ of $U$. By \cite[Theorem~1.3]{r:poonench} one can construct a projective variety $Y$ and a morphism $\pi:Y\to X$ with $\pi(Y(\Q))=U(\Q)$. Thus a single application of Theorem~\ref{r:scheme} to $Y$ yields the required presentation. This works also when $Y$ is disconnected. If $U$ is empty one may instead return the fixed equation $x^2=0$ in one homogeneous variable. An alternative route uses \cite[Theorem~26.1]{r:lines} and the Grassmannian construction above. Homogenization alone could introduce rational points at infinity.
\end{proof}

\subsection{An effective finite case from a curve inequality}

Consider a smooth geometrically integral plane curve $W/\Q$ of degree $d\ge4$ and the presentation of Theorem~\ref{r:scheme}. Make the additional assumption $(\mathrm V)$ of the effective truncated height inequality of \cite[Theorem~A]{r:vojta}, only for a smooth projective curve over $\Q$, empty divisor and rational points. Then the spherical classes in the specified summand admit an effective description as a finite union of cyclic subgroups, with the zero class included also in the empty case.

Indeed take the big line bundle $\mathcal O_W(1)$, with ordinary logarithmic projective height $h$. By adjunction $K_W=\mathcal O_W(d-3)$. Present its height by all degree-$(d-3)$ monomials in the same coordinates. Their maximum norm at every place is the corresponding power of the coordinate maximum, so the height is exactly $(d-3)h$. Use the empty divisor, degree bound one and tolerance $(d-3)/2$. The truncated term is zero, as is the logarithmic discriminant for a rational point over $\Q$. Thus $(\mathrm V)$ supplies a computable proper closed subset $Z$ and constant $C$ with
\[
                          h(P)\le 2C/(d-3)
                      \qquad(P\in W(\Q)\setminus Z).
\]
Compute the finite set of rational points of $Z$ by chart elimination. Outside $Z$ enumerate primitive integer triples in the resulting bounded box. Mapping the list by the Veronese embedding and taking primitive representatives gives all required generators. Their integer multiples and zero suffice by Theorem~\ref{r:scheme}. Linear prescriptions on the projections of spherical classes are consequently decidable here, by a finite list of tests on one integer. The argument uses the effectivity of both the exceptional set and the height constant. Abstract finiteness alone would not supply this uniform algorithm.

\section{One compatibility relation in several settings}\label{r:joint}

Two operations transfer the results without losing the identity of individual inputs. The first uses a common program enumerating the relation of interest. The second keeps information about the witnesses as additional degrees.

\subsection{Rational curves and extension on two spheres}

Take a fixed projective variety $V/\Q$ with a computable sequence of rational points $P_i$. For $i,j\in\N$, let $E(i,j)$ mean that the points can be joined by a chain of morphisms from $\mathbb P^1_\Q$ with both specified preimages on every component rational, allowing constant morphisms. One can enumerate $E$. In a fixed projective embedding enumerate tuples of homogeneous binary forms of common degree, with rational coefficients and no common geometric zero. This last condition is tested by univariate greatest common divisors on the two standard charts. Substitution in the equations of $V$ is an identity test. List finite chains and test the endpoints at zero and infinity, using reparametrization to put two distinct rational marks there. Equal endpoints require only a constant map. This enumerates exactly the relation defined through morphisms from the projective line.

\begin{corollary}\label{r:chains}
There exist two affine families of sphere classes on one closed simply connected six-manifold such that each family separately admits a common map of degree one on all its members. One member of each family admits a common map of degree one exactly when the corresponding points are joined by a rational chain. Moreover, on compatible pairs the possible degrees on a fixed third sphere may be taken to be precisely the positive lengths of the chains.
\end{corollary}
\begin{proof}
Enumerate triples $(i,j,y)$ as above, retaining the number $y\ge1$ of maps in the chain. Apply Theorem~\ref{s:pair}. This also covers $i=j$ by the convention on constant maps.
\end{proof}

For example use the marked rational points of \cite[Theorem~A]{r:curves} realizing a computably enumerable equivalence relation. Take the relation identifying $2n$ and $2n+1$ just for $n$ in a fixed computably enumerable complete set and making no other identifications. The joint extension problem on those pairs is complete. Equivalence on those particular points persists with the same answers over every characteristic-zero extension field by the cited theorem. The enumerations of lengths and certificate sizes here are over $\Q$ alone.

Use a fixed smooth closed four-form dual to the third sphere. The area estimate in Proposition~\ref{s:capacity} gives, for $p\ge 2$ and each jointly feasible pair,
\[
                \int_M |df|^p \ \ge\ c_p\,\ell(i,j)^{p/2},
\]
where $\ell(i,j)$ is the least positive chain length and $c_p>0$ depends on the fixed data and metric. This inequality needs no bound on the degrees or coefficient heights of the individual curves. Alternatively, instead of length take the binary description size of a witnessing chain with all coefficients in reduced form. The same argument on the corresponding manifold gives the bound with the least such size. On a family with undecidable existence the sizes have no total computable upper bound on feasible inputs: enumerate every binary string through the proposed bound and test the certificates. This last inference concerns description size. A bound for chain length alone need not bound the amount of data in a single map.

\section{Every compact piece can admit a retraction}\label{r:open}

The compactness of the source has entered the proofs in several ways. In particular, on a finite complex one can enumerate maps by simplicial approximation. For a fixed open manifold we now obtain a different answer even though all the markings lie in a single compact region. The construction repeats one compact six-dimensional piece. Two degrees pass from one copy to the next.

A related construction in \cite[Section~15]{r:curves} uses an infinite cyclic cover of a closed five-manifold with a compact marking and a varying map. Here the open source is one-ended and simply connected. The map on the marked sphere is always the identity, and the homology class varies on an affine line.

Recall that a set of natural numbers is lightface $\Sigma^1_1$ if membership can be written as the existence of a function $\N\to\N$ satisfying an arithmetical condition. Completeness below is under computable many-one reductions. We use ordinary continuous maps, with no properness condition. The open manifold is without boundary.

\begin{theorem}\label{r:openmain}
There exists a fixed one-ended simply connected smooth open six-manifold $U$ and an affine sequence of primitive classes $A_t$ represented by embedded oriented two-spheres in a fixed compact part, with the following properties.
\begin{enumerate}
\item The set of $t\in\N$ for which the indicated sphere is a retract of $U$ is $\Sigma^1_1$-complete.
\item For every $t$ the identity on the sphere extends over every compact subset containing it. In fact it extends over each of a fixed exhaustion by compact smooth submanifolds containing all the spheres.
\item The restriction degree spectrum on $A_t$ is $\Z$ if retraction is possible and $\Z\setminus\{-1,1\}$ otherwise. Every mark has a suspended homotopy splitting and admits a degree-one restriction after every proper localization.
\end{enumerate}
The input is the single integer $t$, or equivalently the two coefficients of the class in the indicated initial lattice. The ambient manifold and the exhaustion are independent of $t$.
\end{theorem}

\subsection{A transition relation with arbitrarily long finite paths}

We need a fixed computably enumerable relation $R\subset\N^2$ such that every input state in a specified affine list starts arbitrarily long finite paths, whereas the existence of an infinite path from it is $\Sigma^1_1$-complete. Here a path may revisit vertices. We give the normal form to specify which effectivity is being used.

Begin with a universal family of tests of the form
\[
                  \exists f:\N\to\N\quad
                  \forall n\ \exists s\quad
                  P_e^f(n)\text{ accepts within }s\text{ steps}.
\]
Programs have oracle access to $f$. The set of such $e$ is $\Sigma^1_1$ because a bounded run uses only finitely many oracle values. For completeness, put the arithmetic part of any $\Sigma^1_1$ formula in prenex form. Encode in the function witness also the choices of all existential number quantifiers as functions of the preceding universal choices. Such choices exist on true instances by taking least witnesses successively with the remaining quantified condition still true. The tuple of universal choices is coded by $n$. The quantifier-free test can be evaluated by a program with finitely many oracle queries on each input. Absorb the input of the original set as a constant in the program. This constructs the reduction to the displayed form, including formulas with no universal number quantifiers.

Code initial states by $2e$. Among the odd states, using disjoint tags and a computable tuple coding, allow the following two kinds of successors of an initial state.
\begin{itemize}
\item A finite countdown can start at any natural number, decrease by one at each step, and stop at zero. This branch cannot return to an initial state.
\item A verification state stores $e$, an integer $k\ge1$ and a finite string $\sigma$ of length at least $k$ such that the first $k$ tests, at $0,\ldots,k-1$, have accepted using only oracle queries answered by $\sigma$. The first such state has $k=1$. Its successors have $k$ increased by one, the same program and an extending string. Require both endpoint verifications wherever applicable.
\end{itemize}
These edges can be enumerated by simulating the finitely many required runs, discarding any run that queries an unavailable position. All other edges are forbidden. An infinite path from $2e$ yields a total function by union of the extending strings, and the accepted runs remain valid. Conversely, take longer initial segments of a successful oracle including all the finitely many queries so far. The countdown ensures finite paths of every length. Write $I$ for the complete set of $e$ admitting an infinite path.

\subsection{A block with two incoming and two outgoing values}

Use a Diophantine representation over the integers of $R$, with nonnegativity of the two states incorporated into the represented set. Homogenize its gates with anchor $a$, keep the incoming state $s$, outgoing state $q$ and circuit output $v$, and omit the terminal condition $v=0$. Introduce an outgoing anchor $a'$ and the following equations:
\begin{equation}\label{r:opengates}
 \begin{split}
      (a'-a)^2&=0,\qquad a\ell=s^2,\\
      ad&=2\|u\|^2+3\|w\|^2-a^2,\qquad dv=0,
 \end{split}
\end{equation}
with $u,w$ lists of four coordinates each. At $a=1$ the first anchor is propagated to the next one. The integer $d$ cannot vanish, so the state pair must be an edge. Conversely every edge is possible using $d=-1$ and $u=w=0$. A second useful property is that for $|h|\ge2$ a degree list
\[
                     (a,s,a',q)=(h,hb,h,hc)
\]
is possible for \emph{every} two integers $b,c$. Evaluate the circuit at $1,b,c$ with arbitrary witnesses and scale all coordinates by $h$. Set $\ell=hb^2$ and $d=0$, and represent $h^2$ as $2\|u\|^2+3\|w\|^2$ as in Theorem~\ref{a:single}. The output $v$ records the scaled circuit evaluation, but $dv=0$ imposes no condition on this value.

Apply Theorem~\ref{g:real} to this one system and call the closed manifold $M$. Realize the four coordinate classes dual to $a,s,a',q$ by disjoint oriented spheres. Their normal bundles are trivial since $M$ is spin. Join the first pair by a smooth arc and the last pair by another, with interiors disjoint from each other and from the spheres. Take disjoint smooth closed regular neighborhoods $N_-,N_+$, using a product tube $S^2\times D^4$ about each sphere and one connecting one-handle for each pair. Each neighborhood retracts up to homotopy onto two spheres joined by an interval, and its boundary is the connected sum of two copies of $S^2\times S^3$. In particular each boundary is connected and simply connected. Inclusion of the boundary induces an isomorphism on $H_2$ by the exact sequence and Poincar\'e--Lefschetz duality, since the neighborhood has no cohomology in degrees three and four.

Identify both neighborhoods with the same model $N$, respecting the ordered oriented cores. Glue by the identity in the two model coordinates. Orient successive copies of the block recursively so that the induced boundary identifications reverse boundary orientation. The orientations of the core spheres are fixed independently of these choices. Thus the two degrees pass across each joint without a sign change, and maps prescribed in the model coordinates agree pointwise on the two sides.

\begin{lemma}\label{r:cut}
Remove the interiors of either or both of the indicated neighborhoods and call the remainder $P$. For any map $f:P\to S^2$, the class $f^*\omega$ lifts to a unique element of $H^2(M)$. The first block of this class satisfies the original quadratic equations, and the degrees recorded on each removed boundary are the corresponding core degrees. Conversely every integral solution of the equations is realized on $P$, with any prescribed boundary maps that factor through the model neighborhood and have the required two degrees on each removed side.
\end{lemma}
\begin{proof}
By excision the relative cohomology of $(M,P)$ is the sum over removed neighborhoods of $H^j(N,\partial N)\cong H_{6-j}(N)$. It vanishes for $j=2,3$, giving the unique lift in degree two. The kernel of restriction in degree four is spanned by the Poincar\'e duals of the removed core spheres, by naturality of the same duality isomorphism. The square of the lift belongs to this kernel, since the square on $P$ is zero. Every complementary testing class $y_j$ evaluates to zero on those core spheres. Pairing the square with $y_j$ therefore still gives zero on $M$. By~\eqref{g:square} this forces all the equations. The boundary degrees follow from the isomorphism on $H_2$ just proved.

Conversely take a realizing map on $M$. On each removed neighborhood its homotopy class is determined by the two degrees, since that neighborhood has the homotopy type of a wedge of two-spheres. Prescribe the map on the entire neighborhood, using the given extension of the boundary values. The prescribed map is homotopic there to the existing one. Homotopy extension on the disjoint closed neighborhoods gives the required restriction to $P$.
\end{proof}

Removing the interiors preserves simple connectivity. For example put back each connected simply connected neighborhood along its connected simply connected boundary and apply van Kampen, using collars. The remainder is connected since any path through a removed neighborhood can be diverted along its connected boundary; one may start with a path transverse to the boundaries. Joining the two cores by a single handle is useful here. Gluing successive blocks along two disconnected boundary components would introduce extra loops in the result.

\subsection{Gluing the ray}

Take as initial piece $P_0$ the manifold with only the outgoing neighborhood removed. Follow it by a sequence $P_1,P_2,\ldots$ of copies with both neighborhoods removed, identifying each outgoing boundary with the next incoming one as above. Use collars at the joins. The resulting $U$ is a smooth open manifold without boundary. Each finite prefix $U_j=P_0\cup\cdots\cup P_j$ is compact with one boundary and lies in the interior of the next. Hence every compact set lies in a finite prefix, and $U$ has one end because the complementary tails are connected and noncompact. Van Kampen on finite prefixes gives simple connectivity of $U$.

In the uncut incoming neighborhood of $P_0$ let the mark $A_t$ have degree functional
\begin{equation}\label{r:openmark}
                      (1+6t)a-3s .
\end{equation}
This is an affine list of primitive vectors on the two core spheres. Smooth embedded representatives exist in the interior of the neighborhood by Hurewicz and general position. Primitivity persists in $U$. To see this, choose an integral homomorphism on the incoming two-dimensional lattice taking the displayed vector to one, using coprimality. Extend to $H_2(M)$ by setting every other coordinate to zero. Its cohomology class restricts to zero on the outgoing boundary, so by the relative exact sequence it lifts to a class on $(P_0,\partial P_0)$, which extends by zero to $U$. Its value on the marked sphere is one. Thus the mark cannot be divisible in $H_2(U)$.

\begin{proof}[Proof of Theorem~\ref{r:openmain}]
A degree-one restriction implies $\gcd(a,s)=1$ and $a\equiv1\bmod 3$. Lemma~\ref{r:cut} and~\eqref{r:opengates} give $a\mid s^2$, so $a=1$ and $s=2t$. Across each boundary the two degrees agree by the chosen identification. Since $a'=a$, every piece has anchor one and its state pair is an edge of $R$. We have recovered an infinite path starting at $2t$.

Conversely fix, for every pair of integer degrees, one map $N\to S^2$ with those degrees. An infinite path gives a solution on each piece, and the converse of Lemma~\ref{r:cut} allows the common maps just fixed to be imposed on both sides of every join. They agree pointwise in the model identification. The union is continuous by local finiteness. The restriction to $A_t$ has degree one. Homotopy extension on this embedded sphere makes it the identity. Hence the global decision set is exactly $I$. For $U_j$ use a finite path of length $j+1$, which always exists. The same argument imposes the identity on the mark. Restriction of that retraction handles every compact subset containing the sphere.

At $|h|\ge2$ choose anchor $h$ and state $2th$ at every boundary and at the initial core. The second property of~\eqref{r:opengates} gives all these choices. Gluing again gives degree $h$ on the mark. The constant map gives zero and reflection interchanges the two unit degrees. As before the difference of the suspended maps of degrees three and two gives a splitting. For a proper localization invert a prime $p$ there and follow the degree-$p$ map by a representative of $1/p$ in the second homotopy group of the localized sphere. This gives the claimed local extension after homotopy extension.
\end{proof}

\subsection{Where compactness fails}

No step of the finite-prefix argument chooses compatible retractions on all prefixes. A degree-one map on a longer prefix fixes all previous state values at once. An incompatible sequence of finite solutions can use arbitrarily large initial countdowns. More precisely, on any negative instance, given \emph{any} list of finite sets $D_i\subset\Z$ of allowed states at the successive boundaries, some finite prefix has no realizing retraction respecting those sets. Otherwise the finite paths satisfying the restrictions would form a finitely branching tree with vertices at arbitrarily great depths. Starting at the root, repeatedly select a child with arbitrarily long continuations. The resulting path contradicts the negative answer. Conversely a positive instance supplies singleton sets by recording its realizing map. This explains precisely which projection of a compactness argument suffices here. There is no need to bound all the other degree coordinates.

A global retraction exists if and only if there is a sequence of finite bounds $L_i$ for which arbitrarily long prefixes admit retractions meeting every earlier bound in the intrinsic prefix metrics. Suppose for each compact prefix $U_i$ one fixes a finite Lipschitz bound $L_i$ for maps on that prefix, using a smooth metric on $U$. If retractions on arbitrarily long prefixes meet every earlier bound, diagonal uniform convergence on the nested compact prefixes gives a global retraction. Conversely any continuous retraction can be smoothed keeping its smooth restriction on the sphere, by first arranging it on a smaller tube and then using relative smooth approximation. The resulting map has finite Lipschitz constant on each compact prefix with its intrinsic metric. Thus failure on the open manifold persists even though all finite problems are feasible, and it forces loss of any fixed list of local bounds.

This construction and the function-ring results of \cite{r:hierarchy} use the same type of existential choice of an infinite object. In the present proof the object is a sequence of restriction degrees. In particular the comparison of decision problems at the level of computable reductions does not require an identification of continuous maps on $U$ with analytic functions.

\subsection{Why infinitely many degree directions matter}

One can ask whether the stronger complexity in Theorem~\ref{r:openmain} requires infinitely many independent degrees, or merely a noncompact manifold. We give a sharp distinction. The following assertions about fixed spaces are nonuniform: finitely many invariant integers of the given space and markings may be built into the algorithm. No effectiveness of a presentation of the end is assumed.

\begin{theorem}\label{r:endrank}
Let $U$ be a connected simply connected smooth open manifold without boundary having one end, and let $P,Q\in H_2(U;\Z)$ be fixed. Consider the set of $t\in\N$ for which some map $U\to S^2$ has degree one on $P+tQ$.
\begin{enumerate}
\item In dimensions at most four this set is decidable. It is also decidable in dimension five if $H_3(U;\Z)$ is free abelian.
\item In dimensions five and six an integral degree-two class $u$ is spherical if and only if $u^2=0$. If $H^2(U;\Z)$ is finitely generated, the set of parameters is computably enumerable. This includes the case of finite rational second Betti number.
\item The second upper bound is attained by a punctured closed manifold with finite homology ranks. The set can be computably enumerable complete even when every proper localization admits an extension and every restriction degree other than $\pm1$ occurs at every mark.
\end{enumerate}
These statements concern degree evaluations, so apply to retraction whenever the individual classes are represented by embedded spheres with the cofibration property.
\end{theorem}

\begin{proof}
For a field $k$ we first show that $H^1_c(U;k)=0$. In the exact sequence for cohomology with compact support the relevant segment is
\[
 H^0(U;k)\longrightarrow\varinjlim_{K}H^0(U\setminus K;k)
         \longrightarrow H^1_c(U;k)\longrightarrow H^1(U;k).
\]
Take an exhaustion by compact connected codimension-zero smooth submanifolds with boundary. Each complement has finitely many components: each component meets a collar of one of the finitely many boundary components. Only one of the complementary components has noncompact closure, by the one-end condition. To justify the latter assertion, two such components would each admit nested continuations with noncompact closure through the exhaustion, by finite branching, giving two different ends. After enlarging a compact set to swallow the relatively compact components, every locally constant function on its original complement becomes constant on the smaller complement. Thus the first arrow surjects. The last group vanishes by simple connectivity. Also $H^0_c(U;k)=0$ since $U$ is connected and noncompact.

Taking $k=\Z/2$ and writing $n=\dim U$, duality with compact supports and the universal coefficient theorem over the field give
\[
                  H^{n-1}(U;k)=H^n(U;k)=0.
\]

For a line bundle $L$ with first Chern class $u$ the section problem for $L\oplus L$ has primary obstruction $u^2$ in degree four as in Lemma~\ref{g:four}. The only possible higher obstructions through dimension six lie in degrees five and six with coefficients $\pi_4(S^3)$ and $\pi_5(S^3)$, both $\Z/2$. They vanish by the preceding calculation in dimensions five and six. Ordinary cellular obstruction theory applies also to the infinite triangulation: there are at most six skeletal extension steps and compatibility on the cells defines a continuous map in the CW topology. Thus the square criterion holds.

In dimension five, applying the same compact support argument with $\Z$ and using orientability gives $H_4(U;\Z)=0$. When $H_3(U;\Z)$ is free, universal coefficients give $H^4(U;\Z)=0$. This extra hypothesis avoids discarding an integral extension term on the basis of vanishing over fields. In dimension four $H_4(U;\Z)=0$ by duality with $H_c^0$, and the one-end argument gives $H_3(U;\Z)=0$, again giving $H^4(U;\Z)=0$. Below dimension four no obstruction occurs. Hence under the hypotheses of the first assertion every integral class is spherical.

The evaluations on $(P,Q)$ of all integral classes form a subgroup of $\Z^2$, and thus have a finite list of generators $(p_i,q_i)$, whether or not the full cohomology group is finitely generated. A degree-one value occurs exactly when the integers $p_i+tq_i$ generate $\Z$. With the list fixed, use the Euclidean algorithm, with an empty list always giving a negative answer.

Now assume $H^2(U;\Z)$ finitely generated, in dimension five or six. Choose generators $u_i$. All cup squares belong to the finitely generated subgroup of $H^4(U;\Z)$ generated by the finitely many products $u_i u_j$. Choose invariant factor coordinates in that subgroup. Its orders and the coordinates of the products, together with the evaluations on $P,Q$, are finite data. In particular we need no computable description of the rest of $H^4(U;\Z)$. Enumerate all integer combinations of the $u_i$ and test the square and degree equations in these coordinates. This is the required semidecision. If $H_2(U;\Q)$ has finite dimension $b$, choose $b$ integral classes giving a rational basis. Restricting homomorphisms $H_2(U;\Z)\to\Z$ to these classes is injective, since a homomorphism vanishing there vanishes rationally and has torsion-free target. By simple connectivity and universal coefficients, $H^2(U;\Z)$ thus embeds in $\Z^b$ and is finitely generated.

Finally remove a point from the closed manifold of Corollary~\ref{a:affineret}. This gives a one-ended simply connected manifold by a punctured ball and general position. Excision at the point shows that cohomology in degrees two and four, and all cup squares in question, are unchanged. On the closed manifold the square condition suffices by stable parallelizability and Theorem~\ref{g:spin}. On the open manifold it suffices by the preceding argument. Spherical classes therefore correspond exactly, preserving the spectrum on every mark, which may be chosen away from the puncture. The maps realizing each $h\ne\pm1$ restrict from the closed manifold. Inverting a prime available in the coefficient ring gives the local assertion. This proves sharpness of the enumerability bound in dimension six.
\end{proof}

Consequently the example of Theorem~\ref{r:openmain} necessarily has infinite rational second Betti number. In the punctured example a single compact submanifold already detects the negative answer. Indeed removing an open ball has the same homotopy effect as removing its center and we may use marks in the complement of the ball. For the infinite sequence of pieces no compact stage does this.

\section{Questions suggested by the constructions}\label{r:questions}

The proofs leave several concrete distinctions unresolved. The questions here specify the information that would have to be added to the present constructions. We make no assertion that all formulations are new.

\begin{question}[Small second Betti number]
What is the least $b$ for which one closed simply connected smooth six-manifold with $b_2=b$ has an undecidable sphere retraction problem on primitive classes? Does requiring stable parallelizability and $H_3=0$ change this least number?
\end{question}

For a fixed manifold the characteristic-class data in Section~\ref{g:small} are finite constants. Thus Theorem~\ref{g:direct} gives the lower bound five. For $b=5$ a single degree condition leaves four independent translation directions when the class is primitive. One would need to control the simultaneous zero set of the derivatives of a cubic on an affine four-space. The secant argument of Lemma~\ref{g:secants} is particularly sensitive to dimension: in four-space the secants of a curve can fill a hypersurface without filling the ambient space. The proof in three variables cannot simply be repeated.

\begin{question}[Restriction spectra without a divisor bound]
For fixed $d$, which sets closed under integer multiples occur as $\mathcal D_M(A)$ if infinitely many vectors with unbounded greatest common divisor may be missing? Does the answer change if $M$ ranges over all closed simply connected six-manifolds instead of the stably parallelizable ones?
\end{question}

The proof of Theorem~\ref{a:tail} uses the bound twice. It puts a finite length on the chain of equations forcing division of witnesses, and it makes all larger contents accessible by a finite list of linear substitutions. Removing just one use would leave the other. For $d=1$ a nonzero attainable degree already forces all its multiples. For $d\ge2$ the set of primitive directions itself can be as complicated as an arbitrary computably enumerable set up to sign.

\begin{question}[The cost of realizing one class]
Can the function $U$ in Proposition~\ref{r:comparison} be replaced for these particular manifolds by an explicit uniform power of the height? In which cases is the exponent $1/2$ from the area lower bound attainable up to a constant?
\end{question}

This asks for representatives of bounded height solutions, with no claim of a bound on the first successful height. For example, when there is a fixed map of degree one on a single mark, composition with degree-$h$ self-maps gives restrictions of all degrees. A self-map of degree $h$ can be taken with Lipschitz constant $O(\sqrt{|h|})$: place $|h|$ disjoint disks of radius a constant times $|h|^{-1/2}$ in a coordinate square, map each by a rescaled degree-one disk collapse, and use a constant on the remainder. Reflect for negative $h$. This argument controls multiples of one direction. It need not produce representatives uniformly as the primitive direction varies.

\begin{question}[Relative multiplicity]
For a given quadratic presentation, can the factor $\kappa_M$ in Theorem~\ref{r:fullfib} be computed directly from the cubic and the framings, without constructing a triangulation of $M$? Which values occur on the manifolds produced by~\eqref{r:repair}?
\end{question}

The factor is independent of the marked parameter. The upper bound of Lemma~\ref{r:finitegroup} counts possible lifts at successive stages before taking account of homotopies of the lower stages. An exact formula would have to measure precisely these identifications.

\begin{question}[Geometry at infinity]
In a fixed one-ended simply connected smooth open five-manifold, how complicated can retraction onto an affine family of two-spheres be when $H_3$ is not free?
\end{question}

Theorem~\ref{r:endrank} identifies the remaining obstruction. In this dimension $H_4=0$, so universal coefficients place the integral cup square in $\operatorname{Ext}^1_{\Z}(H_3,\Z)$. Vanishing of all its restrictions to compact pieces does not by itself justify discarding that group. The open six-dimensional example uses ordinary quadratic tests on individual compact pieces and requires an infinite choice of compatible inputs. In dimension five even the location of the cup-square obstruction is different. Determining which such products can occur would clarify how far the sharp closed-manifold cutoff survives passage to open sources.

\clearpage\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\linespread{1.0}\small\raggedright\endgroup
\end{document}